\documentclass[11pt]{amsart}
\usepackage[hyphens]{url}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb R}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb Z}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2097}{\ensuremath{_l}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\textstyle\sum}}
\DeclareUnicodeCharacter{22C0}{\ensuremath{\textstyle\bigwedge}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{03B3}{\ensuremath{\gamma}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{1D4DD}{\ensuremath{\mathcal N}}
\DeclareUnicodeCharacter{00B2}{\ensuremath{^2}}
\newcommand{\R}{\mathbb R}
\newcommand{\K}{\mathbb K}
\newcommand{\eps}{\varepsilon}
\newcommand{\LOW}{(LOW$^*$)}
\newcommand{\UP}{(UP)}
\newcommand{\SEP}{(SEP)}
\newcommand{\Cut}{(Cut)}
\newcommand{\Seg}{(Seg)}
\newcommand{\cV}{\mathcal V}
\newcommand{\gf}{\mathfrak p}
\newcommand{\ub}{\bar u}
\newcommand{\La}{\Lambda}
\newcommand{\Tr}{\mathrm{Tr}}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\st}{st}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\df}{def}

\newcommand{\orcidid}{0009-0000-5554-3174}

\title[The maximal degree of vertex maps]{The maximal degree of vertex maps\\ of simplicial $4$-polytopes, and edge-disjoint triangular faces}
\author{Laughing Bear}
\address{Independent researcher. ORCID: \href{https://orcid.org/\orcidid}{\orcidid}}
\date{December 27, 2026}

\begin{document}
\emergencystretch=2em

\begin{abstract}
Send every vertex of a simplicial $4$-polytope with $V$ vertices to a vector of $\R^4$ and extend linearly over the boundary. If the image misses the origin, this vertex map has a degree $d$. We show that the largest possible $|d|$ is $(\frac18+o(1))V^2$; before, it was only known that the constant lies between $\frac18$ and $\frac16$. This answers, asymptotically and for four variables, a question of F.~Bihan on the topological degree of systems of real polynomials with few monomials. As a consequence, a $4$-polytope with $n$ vertices, simplicial or not, has only $o(n^2)$ facets that are not simplices; this was conjectured by J.~Erickson in 1999.

By an earlier paper it is enough that such a polytope has only $o(V^2)$ triangular faces of which no two have a common edge, and this is what we prove. Convexity in dimension $4$ gives the triangles of a separated situation an order in time. This order can be cut into few pieces in which every vertex is used rarely; every dense order with this property contains one pattern of sixteen triangles on four and four vertices; and this pattern is impossible, by a finite computation. A limit argument with the triangle removal lemma removes the separation.

The proofs were found, written and checked by AI. A formal version of the main theorem, including the finite computation, has been checked in Lean without any open assumption; that it says what is meant rests on definitions and two textbook facts, which are written out in the paper. The statement on facets that are not simplices has been checked in Lean as well. No human has checked the proofs or the definitions of the Lean files.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
Let $F\colon\R^n_{>0}\to\R^n$ be a system of $n$ real polynomials (real exponents are allowed) with $N$ monomials in total.
Bihan \cite{D,B} showed that under a genericity condition $F$ has a well-defined topological degree, and that this is the degree of a piecewise linear map on the boundary of the Newton polytope, which sends every vertex to its column of coefficients. He left open how large this degree can be for $n\ge3$ and $N\ge n+4$.

For $n=4$ the question is about simplicial $4$-polytopes. Send every vertex of such a polytope $P$ to a vector of $\R^4$ and extend linearly over the boundary. If the image misses the origin, this \emph{vertex map} has a degree $d$. Let $c^*$ be the upper limit, for $V\to\infty$, of the largest $|d|/V^2$ over all simplicial $4$-polytopes with $V$ vertices and all their vertex maps. What is $c^*$?

\subsection{History}\label{sub:history}
\emph{The degree.} Bihan's bound \cite[Theorem~2]{B} gives $c^*\le\frac14$. Our first paper \cite{P1} settled $n=3$ (the upper bound for $n=3$ is also in a preprint of Levinstein \cite{Lev}) and showed $\frac18\le c^*\le\frac3{16}$; the lower bound comes from cyclic polytopes. The second paper \cite{P2} showed that on cyclic polytopes the constant is exactly $\frac18$. The third paper \cite{P3} gave $c^*\le\frac16$ for all simplicial $4$-polytopes, a constant below $\frac16$ if every two vertices are joined by an edge, and the constant $\frac18$ for the class of totally sewn polytopes. It also contains the link that is the starting point here: if a simplicial $4$-polytope with $n$ vertices never has more than $o(n^2)$ triangular faces of which no two have a common edge, then $c^*=\frac18$ \cite[Theorem~12.2]{P3} (Theorem~\ref{thm:cond} below). For more than four variables see \cite{P5}.

\emph{The triangles.} Let $L(n)$ be the largest number of triangular faces of a simplicial $4$-polytope with at most $n$ vertices, no two of them with a common edge. Counting pairs of vertices gives $L(n)\le n(n-1)/6$. Seen in a Schlegel diagram, two such triangles are disjoint or meet in one common vertex. The largest number of such \emph{almost disjoint} triangles on $n$ points of $\R^3$ was asked for by Kalai and, independently, by Ziegler. K\'arolyi and Solymosi \cite{KS} found order $n^{3/2}$ of them; see also Solymosi and Wong \cite{SW}. It was conjectured that their number is $o(n^2)$, which would have implied $L(n)=o(n^2)$ at once. Pak \cite{Pak} has recently disproved this (preprint of December 23, 2026): there are $\lfloor(n^2+3)/12\rfloor$ of them for suitable points. So convexity in $\R^4$ has to be used. It is not even enough that the triangles belong to a complete simplicial fan in $\R^4$: there are such fans on $n=3m$ rays with $\lfloor n^2/18\rfloor$ pairwise edge-disjoint triangles \cite{SS}.

For convex $4$-polytopes the largest known order is $n^{3/2}$; it follows from a construction of Nevo, Santos and Wilson \cite[Corollary~4.9]{NSW}, as explained in \cite{SS}. 

\emph{Facets that are not simplices.} Erickson \cite[Section~8]{Eri} asked in 1999 whether a $4$-polytope with $n$ vertices can have order $n^2$ facets that are not simplices, and conjectured that neither $4$-polytopes nor polyhedral $3$-spheres can. Nevo, Santos and Wilson \cite{NSW} showed that $3$-spheres can, gave $4$-polytopes with order $n^{3/2}$ such facets, and left the question open for $4$-polytopes. Section~\ref{sec:eri} derives Erickson's conjecture for $4$-polytopes from the main theorem.

\emph{The dimension.} For pairwise edge-disjoint triangles the dimension $4$ matters too. In dimension $5$ there are convex polytopes with $n$ vertices and order $n^2$ triangular faces of which no two have a common edge; a short proof is in Remark~\ref{rem:dim}.

\subsection{Results of this paper}
\begin{theorem}[see Theorem~\ref{thm:main}]\label{thm:intro}
\begin{enumerate}
\item[(a)] $L(n)=o(n^2)$.
\item[(b)] $c^*=\frac18$, and the largest $|d|/V^2$ over all simplicial $4$-polytopes with $V$ vertices tends to $\frac18$.
\end{enumerate}
\end{theorem}
By \cite{D,B} it follows that for systems of four polynomials in four variables with $N$ monomials, generic in Bihan's sense, the largest topological degree is $(\frac18+o(1))N^2$ (Corollary~\ref{cor:bihan}); this corollary has been read by one reader only, and it rests on the results of \cite{D,B}. The theorem has no rate.

Part (b) follows from part (a) by \cite{P3}. The proof of (a) has these steps; precise definitions are in Section~\ref{sec:setting}.

(1) \emph{Three groups} (Section~\ref{sec:main}). Project the vertices to a line and cut them into $K$ blocks. Nearly all triangles have their corners in three different blocks. In the language of vectors of $\R^5$ this gives three groups $A$, $B$, $X$ in a special position (setting S, Section~\ref{sub:three}). We must bound families of edge-disjoint faces with one corner in each group; such faces are called members.

(2) \emph{Removing the uphill direction} (Theorem~\ref{thm:26}). A linear form that is positive on $A\cup B$ and negative on $X$ is called an \emph{uphill direction}. If families have only $o(n^2)$ members whenever there is an uphill direction, then this is so in all cases.

(3) \emph{Time and the cut lemma} (Theorem~\ref{thm:cut}). If there is an uphill direction, the members fall into two halves, and in each half they are ordered by a parameter that we call time. This order can be cut into at most $C/\delta^2$ consecutive pieces such that every vertex is in at most $\delta n+1$ members of each piece.

(4) \emph{An impossible table} (Theorem~\ref{thm:Z}, a finite computation). If there is an uphill direction, there are no four vectors of $A$ and four of $B$ whose sixteen pairs belong to members of one half in the order that we call $Z$, also not with $A$ and $B$ exchanged.

(5) \emph{Every dense order that can be cut contains $Z$}, possibly after $A$ and $B$ are exchanged (Theorem~\ref{thm:order}). This is a statement on orders of the edges of a bipartite graph. With (3) and (4) it gives $o(n^2)$ members if there is an uphill direction (Theorem~\ref{thm:UP}), and with (2) and (1) it gives part (a).

\emph{A consequence} (Section~\ref{sec:eri}). From $L(n)=o(n^2)$ it follows that a $4$-polytope with $n$ vertices, simplicial or not, has only $o(n^2)$ facets that are not simplices (Theorem~\ref{thm:eri}). This was conjectured by Erickson. It also follows that a simple $4$-polytope with $n$ facets has only $o(n^2)$ two-dimensional faces that are not quadrilaterals (Corollary~\ref{cor:quad}). The first statement has been checked in Lean for all $4$-polytopes, by another proof than the one printed here; the second one only in its dual form and for vertices in general position (Section~\ref{sec:status}).

A result that the main theorem does not need is in Section~\ref{sec:red}: $L(n)=o(n^2)$ is equivalent to the same statement for triangles with two corners in a small ball and the third corner in another small ball.

\subsection{How the results were obtained}\label{sub:how}
The statements and proofs of this paper were found and written by the AI system Claude (Anthropic), in many separate sessions. The author directed the work and decided what to publish. Section~\ref{sec:status} says for every piece who has read it and whether it has been checked in Lean~4. A formal version of the main theorem has been checked in Lean~4: it speaks of configurations of vectors in place of polytopes, of a signed count in place of the degree, and of $c^*$ as an upper limit. Appendix~\ref{app:lean} prints this version and proves that it means the same. Theorem~\ref{thm:eri} has been checked in Lean~4 as far as it says $N(n)=o(n^2)$. Not in Lean are Lemma~\ref{lem:LL}, the inequality of Theorem~\ref{thm:eri} with its constants and the facts listed in Section~\ref{sec:status}; for some steps the Lean proof takes another way than the text. Every step of the proof of the main theorem that is printed here has been read by at least two further sessions of the AI system that had not found it; Appendix~\ref{app:prov} says what they derived again and what they only read. The proof of Theorem~\ref{thm:eri} has had two such readers, Corollary~\ref{cor:quad} one. No human has checked the proofs, and no human has checked the definitions in the Lean files.

\subsection{Related work}\label{sub:related}
The passage from edge-disjoint triangles to counting triangles is the triangle removal lemma of Ruzsa and Szemer\'edi \cite{RS}; Solymosi and Wong \cite{SW} use it for almost disjoint hexagons in $\R^3$. An ordered version of the theorem of Ruzsa and Szemer\'edi, for hypergraphs whose \emph{vertices} are ordered, is in \cite{FJKMV}; here the \emph{triangles} are ordered. Tur\'an problems for graphs with ordered \emph{edges} are studied in \cite{GMNPTV}; see Remark~\ref{rem:edgeorder}. In the setting with an uphill direction the faces are lower faces of points of the plane whose heights change linearly with time, that is, a triangulation that changes by flips. Such moving triangulations are studied in computational geometry; see for example Rubin \cite{Rub}. Our count uses the sampling method of Clarkson and Shor \cite{CS}.

In a search of arXiv, alphaXiv, OpenAlex, zbMATH Open, Consensus and the general web (December 2026) we found no bound $o(n^2)$ for $L(n)$, no value or bound of $c^*$ besides those in Table~\ref{tab:known}, no statement like Theorems~\ref{thm:twoc}, \ref{thm:26}, \ref{thm:cut}, \ref{thm:Z} or~\ref{thm:order}, and no answer to Erickson's question for $4$-polytopes. Appendix~\ref{app:prov} says what was searched and what was not. ``We found none'' means no more than that.

\section{Setting and definitions}\label{sec:setting}

\subsection{Configurations, faces, families}
A \emph{configuration} is a finite set $Y$ of vectors in $\R^5$ in general position (any five of them are linearly independent; if there are fewer than five, all are) that lies in an open half-space. A \emph{face} of $Y$ is a triple $\{a,b,c\}\subset Y$ such that some linear form is $0$ at $a,b,c$ and positive on the rest of $Y$. An \emph{edge-disjoint family} is a set of faces of which no two have two common vectors. We use the following two facts all the time.
\begin{itemize}
\item[(F1)] An invertible linear map of $\R^5$, and the multiplication of single vectors by positive numbers, keep configurations, faces and edge-disjoint families.
\item[(F2)] If vectors are deleted, the rest is a configuration, and every face whose three vectors are left is still a face.
\end{itemize}
If $P\subset\R^4$ is a simplicial $4$-polytope with vertices in general position, then the vectors $(v,1)$, $v$ a vertex, form a configuration, and its faces are the triangular faces of $P$.

Let $L^*(n)$ be the largest size of an edge-disjoint family in a configuration of at most $n$ vectors.
\begin{quote}
\LOW{}: \quad $L^*(n)=o(n^2)$.
\end{quote}

\begin{lemma}\label{lem:LL}
$L^*(n)=L(n)$ for $n\ge5$. So \LOW{} says that a simplicial $4$-polytope with $n$ vertices has only $o(n^2)$ triangular faces of which no two have a common edge.
\end{lemma}
\begin{proof}
Both numbers do not decrease with $n$, and $L(5)\ge1$. Let $P$ be a simplicial $4$-polytope with at most $n$ vertices. A small movement of its vertices into general position does not change its boundary complex; so $L\le L^*$. Conversely let $\mathcal T$ be an edge-disjoint family in a configuration $Y$ of at most $n$ vectors. Let $f$ be a linear form that is positive on $Y$; replace $y$ by $y/f(y)$, so that $Y$ lies in the affine $4$-space $f=1$. The corners of a face of $Y$ are the only points of $Y$ on a supporting hyperplane and are independent, so they are vertices of $\conv Y$. Delete all points of $Y$ that are not vertices of $\conv Y$; by (F2) $\mathcal T$ is still an edge-disjoint family of faces. If at most four points are left, then $|\mathcal T|\le1$, as two different triples of four points have a common pair. Otherwise, by general position, the points left are the vertices of a simplicial $4$-polytope, and $|\mathcal T|\le L(n)$.
\end{proof}

\subsection{Two clusters}
For open balls $O_1$ around $e_1$ and $O_2$ around $e_2$ in $\R^5$ let $\lambda_O(n)$ be the largest size of an edge-disjoint family of faces $\{a,a',b\}$ with $a,a'\in A$, $b\in B$, over all configurations $A\cup B$ of at most $n$ vectors with $A\subset O_1$ and $B\subset O_2$.
\begin{quote}
(2C): \quad $\lambda_O(n)=o(n^2)$ for \emph{some} such balls $O_1$, $O_2$.
\end{quote}
Clearly $\lambda_O(n)\le L^*(n)$, and $\lambda_O$ does not decrease with $n$.

\subsection{Three groups}\label{sub:three}
Now let $A$, $B$, $X$ be three finite sets of vectors of $\R^5$,
\[
a=(1,a_2,p),\qquad b=(b_1,1,q),\qquad x=(c_1,c_2,w),\qquad p,q,w\in\R^3,
\]
such that for all $a\in A$, $b\in B$, $x\in X$
\begin{equation}\label{eq:S}
1-a_2b_1>0,\qquad c_2-a_2c_1>0,\qquad c_1-b_1c_2>0 .
\end{equation}
We call this \emph{setting S}. No general position is asked. We write $z_1,z_2$ for the first two coordinates. The three numbers in \eqref{eq:S} are the $2\times2$ determinants of the $(z_1,z_2)$-parts of $(a,b)$, $(a,x)$ and $(x,b)$. The vectors of $X$ are also called \emph{hubs}.

A \emph{member} is an independent triple $(a,b,x)\in A\times B\times X$ for which some linear form is $0$ at $a$, $b$, $x$ and positive on all other vectors of $A\cup B\cup X$. Such a form is called a \emph{form of the member}. A \emph{family} is a set of members of which no two have two common corners. So any two corners of a member of a family determine the third. If vectors are deleted, the members whose corners are left stay members. A set of three groups that comes from setting S by an invertible linear map and by multiplying single vectors by positive numbers will be called \emph{admissible}; members and families are defined in the same way. Deleting vectors keeps admissible sets admissible.

An \emph{uphill direction} is a linear form $v$ on $\R^5$ with $v>0$ on $A\cup B$ and $v<0$ on $X$; in other words, a hyperplane through $0$ separates $X$ strictly from $A\cup B$.
\begin{quote}
\UP{}: \quad There is a function $f(n)=o(n^2)$ such that in setting S with at most $n$ vectors in each group, every family has at most $f(n)$ members whenever an uphill direction exists.
\end{quote}
\UP{} is proved in Section~\ref{sec:UP}. In Theorem~\ref{thm:26} and its proof it is a hypothesis.

\begin{remark}[one dimension higher]\label{rem:dim}
In $\R^6$ in place of $\R^5$ the analogues of \LOW{} and \UP{} are false. Let $s\ge2$, $1\le k,l\le s$ and $2\le m\le2s$, and
\[
a_k=(k^2,-2k,0,1,0,0),\qquad b_l=(l^2,0,-2l,0,1,0),\qquad x_m=(m^2,-2m,-2m,0,0,1).
\]
For $1\le i,j\le s$ the linear form with coefficients $(1,i,j,i^2,j^2,(i+j)^2)$ has the values $(k-i)^2$, $(l-j)^2$ and $(m-i-j)^2$ on these vectors. So it is $0$ exactly at $a_i$, $b_j$, $x_{i+j}$ and positive elsewhere. This gives $s^2$ triples on $4s-1$ vectors, no two with a common pair. The values elsewhere are strictly positive and the corners of each triple are independent, so a small movement into general position keeps all of them. All vectors lie in the half-space where the sum of the last three coordinates is positive; so after scaling they are vertices of a convex polytope of dimension $5$ with $s^2$ pairwise edge-disjoint triangular faces. With $z_1=c_4+c_6$, $z_2=c_5+c_6$ and $v=c_4+c_5-c_6$, where $c_1,\dots,c_6$ are the coordinates, the $(z_1,z_2)$-parts are $(1,0)$, $(0,1)$, $(1,1)$, and $v$ is an uphill direction. So every proof of \UP{} must use the dimension.
\end{remark}

\section{Known bounds}\label{sec:known}

Let $P$ be a simplicial $4$-polytope with $V$ vertices and $F$ facets, and $d$ the degree of a vertex map of $P$.
Table~\ref{tab:known} lists what was known about $|d|$ before this paper.

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.30\textwidth}p{0.36\textwidth}p{0.24\textwidth}}\toprule
class & bound & source\\\midrule
all, upper bound & $|d|<F/2\le V(V-3)/4$ & Bihan \cite[Theorem~2]{B}\\
all, upper bound & $16|d|<3V^2-11V$ & \cite{P1}\\
all, upper bound & $12|d|\le2V^2-7V-M$, $V\ge7$, $M$ = number of pairs of vertices that are not joined by an edge & \cite[Theorem~1.1]{P3}, in Lean\\
every two vertices joined & $|d|\le(\frac16-3.11\cdot10^{-5})V^2$ & \cite[Theorem~1.5]{P3}, computer-assisted; in Lean for $V\ge7$\\
totally sewn & $|d|\le V^2/8+42V^{5/3}$ & \cite[Theorem~1.7]{P3}\\
cyclic & $|d|\le V^2/8$ & \cite{P2}, in Lean\\\midrule
cyclic, example & $|d|=\binom{\lfloor(V-1)/2\rfloor}2$ occurs & \cite{P1,P2}\\\bottomrule
\end{tabular}
\medskip
\caption{Bounds known before this paper. ``In Lean'' is meant as explained in Section~\ref{sec:status}.}
\label{tab:known}
\end{table}

So $\frac18\le c^*\le\frac16$. The results of \cite{P1,P2,P3} were found and checked by AI, like the ones here. The bounds $\frac3{16}$ and $\frac16$ start from relations between the degree and the winding numbers at the vertices. These relations are not ours: they are equation (3.1) and Corollary~3.2 of Hattori and Masuda \cite{HM}, applied to the multi-fan given by the vertex map. The present paper does not use them.

The link with edge-disjoint triangles is the following.

\begin{theorem}[{\cite[Theorem~12.2]{P3}}]\label{thm:cond}
For every simplicial $4$-polytope with $V$ vertices and $F$ facets, every vertex map and all integers $m\ge1$, $D\ge4$,
\[
|d|\le\frac F4+\frac{3V^2}m+9m^2V+126\,m^2\Bigl(27\,(3D-5)\,L(V)+\frac{495\,V^2}D\Bigr).
\]
In particular, if $L(n)=o(n^2)$, then $c^*=\frac18$.
\end{theorem}

The proof is in \cite[Section~12 and Appendix~B]{P3} and is not repeated. In words: if only few triangles have three edges of small degree, then almost all edges lie in exactly four facets; the boundary then looks almost everywhere like a square grid, and there the theorem of \cite{P2} on two polygons gives the factor $\frac14$ of $F\le V^2/2$. Whether $L(n)=o(n^2)$ was left open in \cite{P3}.

\section{Reduction to two clusters}\label{sec:red}

This section shows that the general statement \LOW{} is no stronger than its special case (2C). It was our first step towards Theorem~\ref{thm:main}. The final proof does not use it.

\begin{theorem}\label{thm:twoc}
\textup{(2C)} holds if and only if \LOW{} holds. More exactly, for balls $O_1$, $O_2$ as in \textup{(2C)} there is a constant $C_0$, which depends only on the balls, such that for all $n,K\ge1$
\[
L^*(n)\ \le\ \tfrac12K\Bigl(\frac nK+1\Bigr)^2+2K\Bigl(\frac nK+1\Bigr)^2+K^3\,C_0\,\lambda_O(n).
\]
\end{theorem}
The proof takes the rest of this section. With Theorem~\ref{thm:cond} and Lemma~\ref{lem:LL} we get:

\begin{corollary}\label{cor:chain}
\textup{(2C)} implies $c^*=\frac18$.
\end{corollary}

(2C) is proved in Section~\ref{sec:main}.

Fix the balls and a number $\rho\in(0,1)$ such that the balls of radius $\rho$ around $e_1$, $e_2$ lie in $O_1$, $O_2$. We write a vector of $\R^5$ as $(z_1,z_2,w)$ with $w\in\R^3$.

\begin{lemma}\label{lem:r1}
Let $0<k_0<1$. There is a number $M=M(k_0,\rho)$ such that the following holds. Let $A\cup B$ be a configuration of at most $n$ vectors, $a=(1,a_2,p_a)$ for $a\in A$ and $b=(b_1,1,q_b)$ for $b\in B$, with $\max|a_2|\cdot\max|b_1|\le k_0$. Then every edge-disjoint family contains at most $M\lambda_O(n)$ faces $\{a,a',b\}$ with $a,a'\in A$, $b\in B$.
\end{lemma}
\begin{proof}
Let $\alpha=\max|a_2|$, $\beta=\max|b_1|$. For $t>0$ the map $z_1\mapsto tz_1$, followed by division of every $a$ by $t$, changes $a_2$ to $a_2/t$ and $b_1$ to $tb_1$. Take $t=k_0/\beta$ if $\beta>0$ and $t=\max(\alpha,1)$ if $\beta=0$. Then $|b_1|\le k_0$ and $|a_2|\le1$.

Cut $[-k_0,k_0]$ into $M$ intervals of length $2k_0/M$, and $B$ into classes $B_1,\dots,B_M$ by the value of $b_1$. Fix one class, let $c$ be the centre of its interval, and for $s,\delta>0$ put $G(z_1,z_2,w)=(z_1-cz_2,\,sz_2,\,\delta w)$. This map is invertible.
We have $Ga=(1-ca_2,\,sa_2,\,\delta p_a)$ with $1-ca_2\ge1-k_0>0$. After division by this number the first coordinate is $1$ and the second has absolute value at most $s/(1-k_0)$.
For $b$ in the class, $Gb=(b_1-c,\,s,\,\delta q_b)$. After division by $s$ the second coordinate is $1$ and the first has absolute value at most $k_0/(Ms)$.
Take $s=(1-k_0)\rho/2$ and $M\ge2k_0/(s\rho)$; then both numbers are at most $\rho/2$, and $M$ depends only on $k_0$ and $\rho$. Then take $\delta$ so small (it may depend on the configuration) that the last three coordinates have length at most $\rho/4$. So $A$ goes into $O_1$ and the class into $O_2$. By (F1) and (F2) the family has at most $\lambda_O(n)$ faces with $b$ in this class. Sum over the $M$ classes.
\end{proof}

\begin{lemma}[blocks]\label{lem:r2}
Cut $n$ different real numbers into $K$ consecutive blocks $I_1<\dots<I_K$ of at most $n/K+1$ numbers each (empty ones are dropped). Let $l_i$ be the length of the hull of $I_i$ and $D_{ij}>0$ the distance of the hulls of $I_i$ and $I_j$. Call a pair $\{i,j\}$ \emph{bad} if $\min(l_i,l_j)>D_{ij}$, otherwise \emph{good}.
\begin{enumerate}
\item[(a)] There are at most $2K$ bad pairs.
\item[(b)] Let $i<j<k$ with all three pairs good. Then $\min(l_i,\,l(I_j\cup I_k))\le5D_{ij}$ or $\min(l_k,\,l(I_i\cup I_j))\le5D_{jk}$, where $l(\cdot)$ is the length of the hull.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Charge a bad pair to its shorter block (in a tie to any of the two). If $\{i,j\}$ and $\{i,j'\}$ with $i<j<j'$ were both charged to $i$, then $D_{ij'}>l_j\ge l_i>D_{ij'}$, a contradiction. So $i$ is charged at most once from the right, and in the same way at most once from the left.

(b) If $l_i\le D_{ij}$ or $l_k\le D_{jk}$, we are done. Otherwise, as $\{i,j\}$ and $\{j,k\}$ are good, $l_j\le D_{ij}$ and $l_j\le D_{jk}$. As $\{i,k\}$ is good, we may assume by reflection that $l_i\le D_{ik}=D_{ij}+l_j+D_{jk}$. If $D_{ij}>D_{jk}$, then $l_i\le3D_{ij}$, the first alternative. If $D_{ij}\le D_{jk}$, then $l_i\le3D_{jk}$ and $l(I_i\cup I_j)=l_i+D_{ij}+l_j\le5D_{jk}$, the second alternative.
\end{proof}

\begin{lemma}\label{lem:r3}
Let $S\cup Y$ be a configuration of vectors $(t,1,w)$ with $t\le y_1$ on $Y$, $t\ge x_0$ on $S$, $g=x_0-y_1>0$, and $\min(l(Y),l(S))\le5g$, where $l$ is the length of the hull of the $t$-values. Then a linear map and multiplications by positive numbers bring it to the form of Lemma~\ref{lem:r1} with $A=S$, $B=Y$, $k_0=\frac57$. The same holds with $S$ on the left of $Y$.
\end{lemma}
\begin{proof}
The last sentence follows by $z_1\mapsto-z_1$.
Let $l(Y)\le5g$. Use $z_1\mapsto z_1-mz_2$ with $m$ the midpoint of the hull of the $t$-values of $Y$. Now $|t|\le l(Y)/2$ on $Y$, so $b=(t,1,w)$. On $S$ we have $t\ge g+l(Y)/2>0$; divide by $t$: $a=(1,1/t,w/t)$. The product of the maxima is at most $\dfrac{l(Y)/2}{g+l(Y)/2}=\dfrac{l(Y)}{2g+l(Y)}\le\frac57$.

Let $l(S)\le5g$. Use $z_1\mapsto z_1-mz_2$ with $m$ the midpoint for $S$. Now $|t|\le l(S)/2$ on $S$ and $t\le-(g+l(S)/2)<0$ on $Y$. Apply $(z_1,z_2,w)\mapsto(z_2,-z_1,w)$. Then $S$ becomes $a=(1,-t,w)$, and $Y$ becomes $(1,|t|,w)$, after division by $|t|$: $b=(1/|t|,1,w/|t|)$. The product is again at most $\frac57$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twoc}]
\LOW{} implies (2C), as $\lambda_O\le L^*$. For the inequality let $Y$ be a configuration of at most $n$ vectors and $\mathcal T$ an edge-disjoint family. Let $f$ be a linear form that is positive on $Y$, and divide each vector by its value of $f$. No two vectors of $Y$ are parallel, so for a generic linear form $z$ the values $t=z(y)$ are different, and $z,f$ are independent. In coordinates $(z,f,w)$ the vectors are $(t,1,w)$.

Cut $Y$ by $t$ into $K$ blocks as in Lemma~\ref{lem:r2}. A pair of vectors lies in at most one member of $\mathcal T$. So at most $K(n/K+1)^2/2$ members have two corners in one block, and by Lemma~\ref{lem:r2}(a) at most $2K(n/K+1)^2$ members have two corners in the two blocks of a bad pair.
Every other member has its corners in three different blocks $i<j<k$ with all pairs good. There are at most $K^3$ such triples of blocks; fix one. By Lemma~\ref{lem:r2}(b) one of the two end blocks, call its set of vectors $Y'$, and the union $S$ of the other two satisfy the hypothesis of Lemma~\ref{lem:r3}. The members with one corner in each of the three blocks have two corners in $S$ and one in $Y'$, and by (F2) they are faces of $S\cup Y'$. By Lemma~\ref{lem:r3}, (F1) and Lemma~\ref{lem:r1} with $k_0=\frac57$ there are at most $C_0\lambda_O(n)$ of them, $C_0=M(\frac57,\rho)$. This proves the inequality.

If $\lambda_O(n)=o(n^2)$, fix $K$ and let $n\to\infty$: $\limsup L^*(n)/n^2\le5/(2K)$. Then let $K\to\infty$.
\end{proof}
So ``some balls'' and ``all balls'' in (2C) say the same.

\section{Removing the uphill direction}\label{sec:nodir}

\begin{theorem}\label{thm:26}
If \UP{} holds, then in setting S, with or without an uphill direction, families have only $o(n^2)$ members: for every $\eps>0$ there is $n_0$ such that for $n\ge n_0$ and at most $n$ vectors in each group every family has at most $\eps n^2$ members. The number $n_0$ depends only on $\eps$ and on the function $f$ of \UP{}.
\end{theorem}

No condition is needed on $a_2$, $b_1$, $c_1$, $c_2$ or on how close the corners are to each other. The theorem gives no rate.

The full proof is in Appendix~\ref{app:26}. We describe its three steps. The only way in which \UP{} enters is this. Let $v$ be \emph{any} linear form. Keep only the $a,b$ with $v>0$ and the $x$ with $v<0$. The members with $v(a),v(b)>0>v(x)$ stay members, and now $v$ is an uphill direction. So by \UP{}
\begin{equation}\label{eq:cutidea}
\text{at most $f(n)=o(n^2)$ members have $v(a),v(b)>0>v(x)$, for each linear form $v$.}
\end{equation}

\emph{Step 1 (Section~\ref{app:s1}).} Suppose that in some linear picture the three corners of every member of a large family are clearly apart. By \eqref{eq:cutidea} for finitely many forms $v$, the hub of almost every member lies very near the cone of $a$ and $b$. For the members at one hub this forces all $a$ and $b$ to lie near one $3$-dimensional subspace, and the triangle removal lemma gives one such subspace for a fixed share of all members.

\emph{Step 2 (Section~\ref{app:s2}).} Repeating Step 1 at all scales leads to a pattern of the kind $\mathrm{II}+\mathrm{JJ}=\mathrm{SS}$ in which any two of the three random real numbers are almost independent. This contradicts the order of the real numbers. So a family of order $n^2$ has no picture in which the corners of its members are clearly apart.

\emph{Step 3 (Section~\ref{app:s3}).} So the scales are infinitely far apart. Then for every linear form the members at one hub hang around one centre, and by the triangle removal lemma one centre serves enough pairs at the same time. Two linear relations between determinants of four vectors of $B$ and one of $A$ then give a contradiction.

\section{Time, and the cut lemma}\label{sec:cut}

In this section we are in setting S, and there is an uphill direction $v$. We show that members are then lower faces of points of a plane whose heights change linearly with time.

\subsection{The plane picture}\label{sub:plane}
\begin{lemma}\label{lem:P}
\begin{enumerate}
\item[(1)] $z_1,z_2,v$ are linearly independent; so $\mathcal K=\{z_1=z_2=v=0\}$ is a $2$-dimensional subspace of $\R^5$.
\item[(2)] The vectors $(z_1,z_2,v)(a)$, $(z_1,z_2,v)(b)$, $(z_1,z_2,v)(x)$ are independent for all $a\in A$, $b\in B$, $x\in X$. A form of a member is not $0$ on $\mathcal K$, if there is at least one vector besides the corners of the member.
\item[(3)] Some combination $\varrho$ of $z_1$ and $z_2$ is positive on all vectors. Let $\pi(c)$ be the point of the affine plane with coordinates $(z_1/\varrho,z_2/\varrho,v/\varrho)(c)$. Then
\begin{quote}
\SEP{}: \quad $\conv\pi(Y)\cap\conv\pi(U\cup W)=\emptyset$ for each of the three groups $Y$ and the other two $U,W$.
\end{quote}
\end{enumerate}
\end{lemma}
\begin{proof}
For all $a$, $b$, $x$ we have $z(x)=\lambda z(a)+\mu z(b)$ with $\lambda=\frac{c_1-b_1c_2}{1-a_2b_1}>0$ and $\mu=\frac{c_2-a_2c_1}{1-a_2b_1}>0$, where $z=(z_1,z_2)$.

(1) $z_1$ and $z_2$ are independent. If $v$ were a combination of $z_1,z_2$, then $v(x)=\lambda v(a)+\mu v(b)>0$, but $v(x)<0$.
(2) The vector $x-\lambda a-\mu b$ has $z=0$ and $v<0$, and $z(a)$, $z(b)$ are independent. This gives the first claim. If a form of the member is $0$ on $\mathcal K$, it is a combination of $z_1,z_2,v$; being $0$ at $a$, $b$, $x$ it is the form $0$. But it is positive on the other vectors.
(3) The directions $z(a)$ have angles in $(-90^\circ,90^\circ)$, the $z(b)$ in $(0^\circ,180^\circ)$, and by $\det(z(a),z(b))>0$ the angle from each $z(a)$ to each $z(b)$ is between $0^\circ$ and $180^\circ$. The $z(x)$ lie strictly between. So all lie in one open half-plane, in the angular order first all $a$, then all $x$, then all $b$. Hence some combination $\varrho$ of $z_1,z_2$ is positive on all vectors. Some combination of $z_1$ and $z_2$ is positive on $A$ and negative on $X\cup B$; divided by $\varrho$ it is an affine function on the plane that separates $\pi(A)$ from $\pi(X\cup B)$. The same for $B$. For $X$ use $v/\varrho$.
\end{proof}

\subsection{Time}\label{sub:time}
Choose a basis $e,e'$ of $\mathcal K$ such that $\phi(e)\ne0$ for one chosen form $\phi$ of each of the finitely many members considered. The members with $\phi(e)>0$ form one \emph{half}, those with $\phi(e)<0$ the other; in the second half replace $e,e'$ by $-e,-e'$. In one half scale the forms so that $\phi(e)=1$ and call $t=\phi(e')$ the \emph{time} of the member. Every vector $c$ is the sum of a part that depends linearly on $(z_1,z_2,v)(c)$ and of $\alpha_ce+\beta_ce'$. So
\[
\frac{\phi(c)}{\varrho(c)}=(\text{an affine function of }\pi(c))+h_c(t),\qquad h_c(t)=\frac{\alpha_c+t\beta_c}{\varrho(c)} .
\]
Hence a triple is a member in this half with time $t$ if and only if, at time $t$, some non-vertical plane of $\R^3$ passes through the three lifted points $(\pi(c),h_c(t))$, $c=a,b,x$, and lies strictly below all other lifted points. We say that the triple is a \emph{lower face} at time $t$.

\emph{From here on} we consider one half, that is, three finite sets $A$, $X$, $B$ of points of the plane with \SEP{} and heights $h_c(t)=s_c+td_c$, $t\in\R$. A triple with one point in each group is called \emph{transversal}.

\emph{General position.} Members survive small movements of all vectors: keep the numbers $\phi(e)=1$ and $\phi(e')=t$ and determine the rest of $\phi$ from $\phi=0$ at the three corners, which is possible by Lemma~\ref{lem:P}(2). So not even the times change. \SEP{} is an open condition. So we may assume: no three points of the plane are on a line; every set of four points is \emph{flat} (its lifted points lie in one plane) for at most one time, no two sets of four points at the same time, and none at the time of a member. (Two members of one half have different times already before the movement; see after \eqref{F1} below.) For a set $R$ of points and a time that is not flat, the lower faces of the lifted points of $R$ form a triangulation $D_R(t)$ of $\conv R$ (points above the lower surface are not used).

\subsection{Four facts}
\begin{lemma}\label{lem:O}
\begin{enumerate}
\item[(a)] Any two transversal triangles have common interior points.
\item[(b)] For $a\in A$ and $b\in B$ all points of $X$ lie strictly on one side of the line $ab$. The same holds for the other groups.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Transversal triangles are not degenerate, by Lemma~\ref{lem:P}(2). If two of them, $T$ and $T'$, have no common interior point, some line $\ell$ has $T$ on one closed side and $T'$ on the other. For each group $Y$ the segment from the $Y$-corner of $T$ to that of $T'$ (possibly one point) meets $\ell$ in a point $p_Y\in\conv Y$. Of the three points $p_A,p_X,p_B$ on a line one lies on the segment between the other two. So some $\conv Y$ meets the hull of the other two groups, against \SEP{}.
(b) If $x,x'$ are not strictly on one side, the segment $xx'$ meets the line $ab$ in a point of $\conv X$. Of the three points $a$, $b$ and this one, one lies between the other two (or two coincide), against \SEP{}.
\end{proof}

\begin{equation}\tag{E1}\label{F1}
\parbox{0.84\textwidth}{\emph{If $R$ meets all three groups, then at every time that is not flat $D_R(t)$ has exactly one transversal triangle. We call it $T_R(t)$.}}
\end{equation}
\begin{proof}
There is at most one, by Lemma~\ref{lem:O}(a). By \SEP{} the points of each group on the border of $\conv R$ are consecutive, since a line cuts the border of a convex region into two arcs; and there is at least one point of each group, since the point of $Y$ farthest beyond the separating line is not in the hull of the others. So exactly one border edge joins $A$ to $B$. Walk through the triangulation, starting there and always crossing edges that join $A$ to $B$. A triangle with such an edge has exactly one more of them, or its third corner is in $X$. No triangle is entered twice, and there is no second way out. So the walk ends in a transversal triangle.
\end{proof}
So a member with time $t$ is the transversal triangle $T(t)$ of all points at time $t$, and \emph{different members of one half have different times}. This is also true before the movement into general position: suppose that $T$ and $T'$ are strict lower faces at one time, with supporting affine functions $g$ and $g'$, and let $o$ be a common interior point. The lifted corners of $T'$ are on or above $g$, so $g(o)\le g'(o)$, and in the same way $g'(o)\le g(o)$. So the corners of $T'$ lie on $g$, and $T'=T$.

\begin{equation}\tag{E2}\label{F2}
\parbox{0.84\textwidth}{\emph{For fixed $u,w\in R$ the times at which $uw$ is an edge of $D_R(t)$ form an interval, without the flat times in it.}}
\end{equation}
\begin{proof}
The set of pairs $(t,g)$, where $g$ is an affine function on the plane with $g(u)=h_u(t)$, $g(w)=h_w(t)$ and $g(c)\le h_c(t)$ for all $c\in R$, is convex, since all $h_c$ are affine in $t$. Project it to $t$. At a time that is not flat such a $g$ exists if and only if $uw$ is an edge.
\end{proof}

From now on let $S$ be a subset of $A\cup B$ that meets $A$ and $B$, let $R=S\cup X$ with \emph{all} of $X$, and $T_R(t)=(a',x',b')$.

\begin{lemma}\label{lem:A}
If $T(t)=(a,x,b)\ne T_R(t)$, then $a$ or $b$ lies strictly below the plane of $T_R(t)$ (with their heights at time $t$).
\end{lemma}
\begin{proof}
Let $o$ be inside both triangles, $g$ the affine function of the plane of $T(t)$ and $g'$ that of $T_R(t)$. All lifted points are on or above $g$, so $g(o)\le g'(o)$. If neither $a$ nor $b$ is below $g'$, then, as $x\in R$, also $g(o)\ge g'(o)$. So we have equality; $o$ is a combination with positive weights of the corners of $T_R(t)$, so these corners lie on $g$. Only the corners of $T(t)$ do. So $T_R(t)=T(t)$.
\end{proof}

\begin{lemma}\label{lem:B}
While $t$ runs through $\R$, the pair $(a',b')$ of $T_R(t)$ changes at most $2|S\cap A||S\cap B|$ times.
\end{lemma}
\begin{proof}
Let $T_R$ change at a flat time from $T$ to $T^*$. Exactly one set $Q$ of four points is flat then, and only triangles with corners in $Q$ come or go. So $T,T^*\subset Q$, and they differ in one corner. If this is the $X$-corner, the pair does not change. Let $a'$ be replaced by $a''$, so $Q=\{a',a'',x',b'\}$. The four points have one affine dependence; let $P$ and $N$ be the sets of the points with positive and with negative weight (no weight is $0$). On one side of the flat time the triangles of $D_R$ in $Q$ are the sets $Q$ minus one point of $P$, on the other side $Q$ minus one point of $N$; name $P$, $N$ so that the first holds before. Then $T=Q\setminus\{a''\}$ and $T^*=Q\setminus\{a'\}$ give $a''\in P$, $a'\in N$.

If $x'\in P$, then $N\subset\{a',b'\}$. The sets $\conv N$ and $\conv P$ meet in a point; after the flat time the lifted $\conv N$ lies strictly above the lifted $\conv P$ there. So $a'b'$, which was an edge of $T$, is no edge afterwards: it dies.
If $x'\in N$, then $P\subset\{a'',b'\}$, and in the same way $a''b'$, an edge of $T^*$, was no edge before: it is born.
The same holds if $b'$ is replaced. By \eqref{F2} each pair in $(S\cap A)\times(S\cap B)$ is born at most once and dies at most once.
\end{proof}

\begin{lemma}\label{lem:C}
Let $a'\in A$, $b'\in B$, and let $P_t$ be the affine function of the plane of the transversal triangle of $\{a',b'\}\cup X$ at time $t$; it depends only on $a',b',X$. For $c\in(A\cup B)\setminus\{a',b'\}$ put $H_c(t)=h_c(t)-P_t(c)$. Then $H_c$ is continuous, piecewise linear, and concave or convex on $\R$. For $a',b'\in S$ and every time that is not flat, $(a',b')$ is the pair of $T_R(t)$ if and only if $H_c(t)>0$ for all $c\in S\setminus\{a',b'\}$.
\end{lemma}
\begin{proof}
Let $g_t$ be affine on the plane and affine in $t$ with $g_t(a')=h_{a'}(t)$ and $g_t(b')=h_{b'}(t)$, and let $u$ be the distance to the line $a'b'$, counted positive on the side of $X$ (Lemma~\ref{lem:O}(b)). Then $P_t=g_t+\mu(t)u$ with $\mu(t)=\min_{x\in X}(h_x(t)-g_t(x))/u(x)$, a concave piecewise linear function. So $H_c$ is an affine function of $t$ minus $\mu(t)u(c)$: concave if $u(c)<0$, convex if $u(c)>0$. If all $H_c(t)>0$, the transversal triangle of $\{a',b'\}\cup X$ is a lower face of $R$, so it is $T_R(t)$ by \eqref{F1}. The other direction is clear.
\end{proof}

\subsection{The count and the cuts}
\begin{theorem}\label{thm:runs}
Let $\mathcal F$ be a family whose members lie in one half and whose $X$-corners, in order of time, form $G$ runs (maximal sets of consecutive members with the same $X$-corner). Then
\[
|\mathcal F|\le180\,\bigl(\sqrt{|A||B|G}+|A|+|B|+|X|\bigr).
\]
The same holds with $A$ or $B$ in the part of $X$.
\end{theorem}
\begin{proof}
Let $\alpha=|A|$, $\beta=|B|$. If $G>\alpha\beta$, then $|\mathcal F|\le\alpha\beta\le\sqrt{\alpha\beta G}$. Otherwise let $p=\sqrt{G/(4\alpha\beta)}\le\frac12$. Fix $a_0\in A$ and $b_0\in B$. At most $2|X|$ members contain $a_0$ or $b_0$; let $\mathcal F'$ be the others. Let $S$ contain $a_0$, $b_0$ and every other point of $A\cup B$ independently with probability $p$, and $R=S\cup X$.

\emph{Cells.} A cell of $S$ is a maximal open interval $J$ of $\R$ on which the pair $(a',b')$ of $T_R$ is constant (flat times at which it does not change are not counted as ends), together with this pair. By Lemma~\ref{lem:B} there are at most $2|S\cap A||S\cap B|+1$ cells. A finite end $t^*$ of $J$ is a zero of some $H_c$, $c\in S$, by Lemma~\ref{lem:C}. By general position the minimum $\mu(t^*)$ is attained at one $x$ only, so $H_c$ is linear near $t^*$ and not $0$ on an interval; so it changes sign there. No other $H_{c'}$ of this pair is $0$ at $t^*$, and $t^*$ is not the time of a member. So $t^*$ has exactly one $c$. Inside $J$ all $H_c$, $c\in S\setminus\{a',b'\}$, are $\ge0$, and a zero inside $J$ would by the same argument be a change of sign; so they are positive inside $J$.
Let $\df(D)$ be the set of the at most four points $a',b'$ and those of the ends, without $a_0,b_0$, and $I(D)$ the set of the points $c$ of $A\cup B$, other than $a',b'$ and those of the ends, with $H_c<0$ somewhere in $J$. A possible cell $D$ (a pair and an interval whose finite ends are zeros of functions $H_c$ of this pair that are positive inside $J$ and change sign there) is a cell of $S$ if and only if $\df(D)\subset S$ and $S\cap I(D)=\emptyset$. So its probability is $p^{|\df(D)|}(1-p)^{|I(D)|}$, or $0$ if $a_0$ or $b_0$ is in $I(D)$.

\emph{Sampling} (Clarkson and Shor \cite{CS}). Let $S'$ be chosen like $S$ with $p/2$ in place of $p$. As $|\df(D)|\le4$, the quotient of the two probabilities is at most $16\,e^{-p|I(D)|/2}$, and $|I|e^{-p|I|/2}<1/p$. So for fixed weights $\omega(D)\ge0$
\begin{equation}\label{eq:samp}
\mathbf E\sum_{D\text{ cell of }S}|I(D)|\,\omega(D)\ \le\ \frac{16}p\;\mathbf E\sum_{D\text{ cell of }S'}\omega(D).
\end{equation}

\emph{Count.} Let $(a,x,b)\in\mathcal F'$ have its time $t$ in the cell $D$ of $S$. If $T_R(t)=(a,x,b)$, then $a,b\in S$; this has probability $p^2\le\frac14$. If not, then by Lemma~\ref{lem:A} some $c\in\{a,b\}$ has $H_c(t)<0$. So $c\notin S$ and $c\in I(D)$; call this a member of the second kind. A \emph{block} is a maximal set of consecutive members of $\mathcal F'$ in one run and one cell. In a block $x$ is fixed, and $(x,c)$ determines the member. So a block has at most $|I(D)|$ members of the second kind. A block begins with the first member of a run (at times $t_1,\dots,t_G$, which do not depend on $S$) or is the first block of a cell. By \eqref{eq:samp}, once with $\omega(D)$ the number of $j$ with $t_j\in J$ and once with $\omega=1$,
\[
\tfrac34|\mathcal F'|\le\frac{16}p\Bigl(G+\mathbf E\bigl(2|S'\cap A||S'\cap B|+1\bigr)\Bigr)\le\frac{16}p\Bigl(G+3+p(\alpha+\beta)+\tfrac12p^2\alpha\beta\Bigr).
\]
With this $p$ we get $|\mathcal F'|\le176\sqrt{\alpha\beta G}+22(\alpha+\beta)$. By \SEP{} the three groups play the same part, so $A$ or $B$ may take the place of $X$.
\end{proof}

\begin{theorem}[Cut Lemma]\label{thm:cut}
There is an absolute constant $C$ such that the following holds. Consider setting S with at most $n$ vectors in each group and an uphill direction, and a family $\mathcal F$ whose members lie in one half. Let $0<\delta\le1$ and $n\ge1/\delta$.
\begin{enumerate}
\item[(a)] If $I_1,\dots,I_K$ are disjoint intervals of time and for each $k$ some vector is a corner of at least $\delta n$ members with time in $I_k$, then $K\le C/\delta^2$.
\item[(b)] The members, in order of time, can be cut into at most $C/\delta^2$ sets of consecutive members such that every vector of $A\cup B\cup X$ is a corner of at most $\delta n+1$ members of each set.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) For at least a third of the $k$ the vector $c_k$ lies in one group, say $X$ (the other cases are the same by the last sentence of Theorem~\ref{thm:runs}). Let $K'\ge K/3$ be the number of these $k$ and $\mathcal F'$ the set of the members with time in such an $I_k$ and $X$-corner $c_k$. It has at most $K'$ runs and at least $K'\delta n$ members. By Theorem~\ref{thm:runs}, $K'\delta n\le180(n\sqrt{K'}+3n)$. So $\sqrt{K'}\le360/\delta$ or $K'\le1080/\delta$, and $K\le C'/\delta^2$ as $\delta\le1$.

(b) Go through time and cut just after each member with which some vector reaches at least $\delta n$ members since the last cut. All sets but the last contain a vector with at least $\delta n$ members, so there are at most $C'/\delta^2+1$ sets, by (a) with intervals of time that contain exactly these sets. Every vector is in at most $\delta n+1$ members of a set.
\end{proof}

\begin{remark}
Where dimension $4$ is used: in $\R^6$ the space $\mathcal K$ has dimension $3$, and the forms of the members depend on two parameters in place of one time. In the example of Remark~\ref{rem:dim} this is the first step of this section that fails.
The convexity of the hull is used through the heights: all members are lower faces of the \emph{same} moving points. For the fans of \cite{SS} there are no such heights.
\end{remark}

\begin{remark}
If $\pi(A\cup B\cup X)$ is the set of corners of a convex polygon that is cut into three arcs, \SEP{} holds. This is the case of polytopes with an edge that is joined to all other vertices, and it was the first case in which we proved Theorems~\ref{thm:runs} and \ref{thm:cut}.
\end{remark}

\section{The table \texorpdfstring{$Z$}{Z}}\label{sec:Z}

\subsection{Statement}
We write $ij$ for a pair $(a_i,b_j)$. The \emph{regular $Z$ order} of the sixteen pairs $ij$, $0\le i,j\le3$, is
\begin{equation}\label{eq:Zorder}
00\ 01\ 10\ 11\quad 02\ 03\ 12\ 13\quad 20\ 21\ 30\ 31\quad 22\ 23\ 32\ 33 .
\end{equation}
In other words: write $i=(i_1,i_2)$ and $j=(j_1,j_2)$ with binary digits and compare first $(i_1,j_1)$ and then $(i_2,j_2)$, each time in the order $00,01,10,11$.

\begin{theorem}[computer-assisted]\label{thm:Z}
Consider setting S with an uphill direction. There are no four different vectors $a_0,\dots,a_3\in A$, four different vectors $b_0,\dots,b_3\in B$ and vectors $x_{ij}\in X$ (not necessarily different) such that all sixteen triples $(a_i,b_j,x_{ij})$ are members, lie in one half, and have times in the order \eqref{eq:Zorder}. The same holds with $A$ and $B$ exchanged.
\end{theorem}

The second statement follows from the first: exchange $A$ with $B$ and $z_1$ with $z_2$; the conditions \eqref{eq:S}, the uphill direction, members and times stay.

\subsection{Reduction to a finite problem}
Suppose that such sixteen members exist.

\emph{Private hubs.} Delete all vectors that are not corners of these members. If $x\in X$ is a corner of several of them, replace it by the vectors
\[
x_m=x+\eps(a_i+b_j),\qquad\text{one for each member $m=(a_i,b_j,x)$ at $x$},
\]
with one small $\eps>0$. The conditions \eqref{eq:S} and $v(x_m)<0$ are strict inequalities, so they hold for small $\eps$. Let $\phi_m$ be the form of the member $m$. Then $\phi_m(x_m)=0$. If $m'=(a_{i'},b_{j'},x)$ is another member at $x$, then $\phi_m(x_{m'})=\eps(\phi_m(a_{i'})+\phi_m(b_{j'}))>0$, because $(i',j')\ne(i,j)$. If $m$ is not at $x$, then $\phi_m(x_{m'})\ge\phi_m(x)>0$. And $a_i,b_j,x_m$ are independent. So we get sixteen members with sixteen different hubs, with the same forms and the same times.

\emph{The plane.} By Section~\ref{sub:plane} we get $24$ points of the plane with \SEP{}: $a_0,\dots,a_3$, $b_0,\dots,b_3$ and $x_1,\dots,x_{16}$, where $x_m$ belongs to the $m$-th pair of \eqref{eq:Zorder}, with heights $h_c(t)=s_c+td_c$, and times $t_1<\dots<t_{16}$ such that at time $t_m$ the $m$-th member is a strict lower face. After a small movement (Section~\ref{sub:time}) no determinant that occurs below is $0$, and the times are unchanged.

\emph{Unknowns.} For three of the points let $O(p,q,r)=\pm1$ be the orientation of the triangle $pqr$ in the plane. For four of them let
\[
L_m(p,q,r,s)=\sign\det\bigl((1,\pi(c),h_c(t_m))\bigr)_{c=p,q,r,s}
\]
be the orientation of the four lifted points at the time $t_m$. We only use sets with at most two hubs. If such a set of four points contains two hubs $x_i,x_j$, we use $L_m$ only for $m\in\{i,j\}$; otherwise for all sixteen $m$. This gives $1464+22{,}176=23{,}640$ unknown signs.

\emph{Rules.} The following is true.
\begin{itemize}
\item[(R1)] $O(a,b,x)$ has the same value for all $a,b,x$. By Lemma~\ref{lem:O}(b) the value does not change if one corner is replaced by another point of its group. After a reflection of the plane the value is $+1$.
\item[(R2)] Let $p_0,\dots,p_3$ be four of the points. Their affine dependence has the weights $(-1)^i\,D_i$ with $D_i$ the determinant whose sign is $O$ of the other three. The points of positive weight and the points of negative weight have hulls that meet. So by \SEP{} it is impossible that, for one of the three groups, the points of this group among the $p_i$ all have one sign and the others, of which there is at least one, all have the other sign.
\item[(R3)] For vectors of $\R^4$ and any six of them, $p,q,r_1,\dots,r_4$,
\[
[pqr_1r_2][pqr_3r_4]-[pqr_1r_3][pqr_2r_4]+[pqr_1r_4][pqr_2r_3]=0,
\]
where $[\cdot]$ is the determinant. So the three products with their signs do not all have the same sign. Apply this to the lifted points $(1,\pi(c),h_c(t_m))$ of five of our points and the vertical vector $(0,0,0,1)$. A determinant with the vertical vector is an orientation $O$ in the plane.
\item[(R4)] The determinant in $L_m(p,q,r,s)$ is an affine function of the time. So for four fixed points $L_m$ changes its value at most once when $m$ runs from $1$ to $16$.
\item[(R5)] At the time $t_m$ every other point $c$ lies above the plane through the lifted $a_i,b_j,x_m$ of the $m$-th member. So $L_m(a_i,b_j,x_m,c)=O(a_i,b_j,x_m)=+1$.
\end{itemize}

\begin{proposition}[computer]\label{prop:sat}
There is no choice of the $23{,}640$ signs that satisfies all instances of \textup{(R1)} to \textup{(R5)} for the order \eqref{eq:Zorder}.
\end{proposition}
The instances form a propositional formula with $6{,}897{,}824$ clauses, of which $6{,}894{,}552$ are different. The solver CaDiCaL \cite{Cad} finds that it is not satisfiable and writes a proof, which the separate program drat-trim \cite{Drat} has checked. With this, Theorem~\ref{thm:Z} is proved. Leaving out rules or instances of rules can only create solutions, so it does no harm that we use only part of what is true.

\subsection{How to run the proof again}\label{sub:rerun}
There are two independent ways: the Lean files (Section~\ref{sec:status}), and the solver, which we describe now.
Everything needed is in the subfolder \texttt{ztable} of the folder \texttt{n4-one-eighth} in the public repository \cite{Work}:
\begin{center}\small
\begin{tabular}{lp{0.68\textwidth}}\toprule
\texttt{ztable.py} & writes the formula; Python standard library only; under 80 lines, written from the text above\\
\texttt{plane.cpp} & the program of a reader (B635) for the same rules, written before and separately\\
\texttt{determinants.cpp} & the program of another reader (B634) for the second formula, see Section~\ref{sub:second}\\
\texttt{check\_tables.py} & checks the real tables named below in rational arithmetic; the coordinates are in \texttt{regular\_tables\_private\_hubs.json}\\
\texttt{README.md} & the commands below, versions and checksums\\\bottomrule
\end{tabular}
\end{center}
Tools: Python~3, a C\texttt{++} compiler, CaDiCaL (version 3.1.1, \url{https://github.com/arminbiere/cadical}) and drat-trim (\url{https://github.com/marijnheule/drat-trim}).
\begin{verbatim}
Z="00 01 10 11 02 03 12 13 20 21 30 31 22 23 32 33"
python3 ztable.py Z.cnf $Z         # variables 23640 clauses 6897824
cadical -q Z.cnf Z.drat            # s UNSATISFIABLE
drat-trim Z.cnf Z.drat -t 100000   # s VERIFIED
\end{verbatim}
On two cores of an ordinary server the three steps took about 15, 4 and 20 seconds. The file \texttt{Z.cnf} has about 215 megabytes.

\emph{Controls.} A formula that is contradictory for a wrong reason would also be contradictory for harmless orders. In the following two cases the solver must answer \texttt{s SATISFIABLE}:
\begin{verbatim}
python3 ztable.py c1.cnf 00 10 11 02 03 12 13 20 21 30 31 22 23 32 33
cadical -q c1.cnf
python3 ztable.py c2.cnf 00 01 11 10 02 03 13 12 22 23 33 32 20 21 31 30
cadical -q c2.cnf
\end{verbatim}
The first is \eqref{eq:Zorder} without the member $01$, the second another order of all sixteen pairs. Both tables also exist in reality: the folder contains exact coordinates of $23$ and of $24$ points of the plane with \SEP{}, with heights and speeds, for which the members are strict lower faces at times in the given order. The call \texttt{python3 check\_tables.py} checks this in rational arithmetic, and also that all members of \eqref{eq:Zorder} except $32$ exist. (It prints one line for each table; the fourth table is not used in this paper.)
So Theorem~\ref{thm:Z} is close to the border of what exists.

\emph{What was run for this paper} (December 27, 2026): the calls above with \texttt{ztable.py} and with \texttt{plane.cpp}. The two programs write the same set of clauses, up to the names of the unknowns. Proof files were written and verified for both; for \texttt{ztable.py} the checker used 900 of the clauses, for \texttt{plane.cpp} 1277. Both controls are satisfiable.

\subsection{A second formula}\label{sub:second}
The session that found Theorem~\ref{thm:Z} and the readers B616, B633 and B634 worked with other unknowns: the signs of the $5\times5$ determinants of the $24$ vectors together with $e$ and $e'$. The rules, in the form used by B634, are the three-term relations for these determinants, (R1), and three rules that follow from the forms $\phi_m$, scaled by $\phi_m(e)=1$, in this way: six vectors of $\R^5$ have a linear relation whose coefficients are determinants, and a linear form whose signs on the six vectors are known cannot make all nonzero terms of the relation have one sign.
\begin{itemize}
\item \emph{Face rule:} $\phi_m$ is $0$ at the three corners of $m$ and positive at $e$ and at all other vectors.
\item \emph{Pair rule:} if $m$ is before $m'$, then $\phi_{m'}-\phi_m$ is $0$ at $e$ and at common corners, positive at $e'$ and at the corners of $m$ that are not corners of $m'$, and negative at the corners of $m'$ that are not corners of $m$.
\item \emph{Chord rule:} if $m<m'<m''$ and $c$ is a common corner of $m$ and $m''$ but not of $m'$, then some combination $\lambda\phi_m+(1-\lambda)\phi_{m''}-\phi_{m'}$ with $0<\lambda<1$ is $0$ at $e$ and $e'$, negative at $c$ and positive at the corners of $m'$.
\end{itemize}
This formula is not satisfiable either; it was run again for this paper with \texttt{determinants.cpp} (arguments: output file, \texttt{2 0 0 0}, then the sixteen pairs), and the proof was verified. This reader also checked the proof with a proof checker of its own, and derived each of the $498$ clauses that the proof really uses again from the rules by a separate program.

\begin{remark}\label{rem:twelve}
Twelve of the sixteen members are already impossible: 
\[01\ 10\ 11\ 03\ 12\ 13\ 20\ 21\ 30\ 22\ 23\ 32.\]
This was found by reader B634 with the second formula. For this paper it was run again: both formulas have no solution, with verified proof files. The proof in Lean uses these twelve members. It contains a list of $439$ clauses of the second kind and a refutation of them in $272$ steps, which the Lean kernel checks itself; so with Lean no solver and no other program has to be trusted. We do not know whether twelve is the smallest number.
\end{remark}

\section{Every dense order that can be cut contains \texorpdfstring{$Z$}{Z}}\label{sec:order}

This section is about orders only; there is no geometry in it.

\subsection{Statement}
Let $A$ and $B$ be finite sets with at most $n$ elements each, $F\subset A\times B$, and $<$ a strict linear order on $F$. We call $(A,B,F,<)$, together with the number $n$, an \emph{order family}. Let $M\colon(0,1]\to\mathbb N$ be a function. The order family \emph{has cuts bounded by $M$} if for every $d\in(0,1]$ with $dn\ge1$ the set $F$ can be cut into at most $M(d)$ sets of consecutive elements, called \emph{pieces}, such that every $a\in A$ and every $b\in B$ is in at most $dn+1$ elements of each piece.

An order family \emph{contains $Z$} if there are four different elements $a_0,\dots,a_3$ of $A$ and four different elements $b_0,\dots,b_3$ of $B$ such that all sixteen pairs $(a_i,b_j)$ are in $F$, in the order \eqref{eq:Zorder}.

\begin{theorem}\label{thm:order}
For every $\delta>0$ and every function $M\colon(0,1]\to\mathbb N$ there is $n_0$ such that every order family with $n\ge n_0$, $|F|\ge\delta n^2$ and cuts bounded by $M$ contains $Z$, or does so after $A$ and $B$ are exchanged.
\end{theorem}

The condition on the cuts is needed. The order in which first all pairs of one $a$ come, then all pairs of the next, and so on, is as dense as possible and does not contain $Z$, also not after the exchange: in \eqref{eq:Zorder} the pairs of $a_0$ are not consecutive, and those of $b_0$ are not either.

\begin{remark}\label{rem:edgeorder}
An order family is a bipartite graph whose \emph{edges} are ordered. Tur\'an problems for such graphs were studied by Gerbner, Methuku, Nagy, P\'alv\"olgyi, Tardos and Vizer \cite{GMNPTV}. By their Theorem~2.3 and Corollary~2.5 an ordered graph is unavoidable in all dense ordered graphs exactly if it is contained in a complete bipartite graph with a lexicographic order of its edges. $Z$ is not, by the example above. So Theorem~\ref{thm:order} is a statement of this kind under an additional condition.
\end{remark}

\subsection{Three levels}
For a natural number $k$ let $[k]=\{1,\dots,k\}$. For $k_1,k_2,k_3$ let $\mathbf K=[k_1]\times[k_2]\times[k_3]$. For different pairs $(u,v),(u',v')\in\mathbf K\times\mathbf K$ their \emph{level} is the smallest $l$ with $(u_l,v_l)\ne(u'_l,v'_l)$.

\begin{lemma}\label{lem:levels}
Let $\delta$, $M$ and $k_1,k_2,k_3$ be given. There is $n_0$ such that every order family with $n\ge n_0$, $|F|\ge\delta n^2$ and cuts bounded by $M$ has different elements $a_u\in A$, $u\in\mathbf K$, and different elements $b_v\in B$, $v\in\mathbf K$, such that all pairs $(a_u,b_v)$ are in $F$ and the following holds: if $(u,v)$ and $(u',v')$ have level $l$, then the order of $(a_u,b_v)$ and $(a_{u'},b_{v'})$ depends only on the first $l$ coordinates of $u,v,u',v'$.
\end{lemma}
\begin{proof}
We add elements that are in no pair, so that $|A|=|B|=n$. ``Random'' means uniformly distributed; different random elements are independent. We use Jensen's inequality in this form: if an event for a random element $y$ and other random elements $\bar y$ has probability $\eta$, then for $k$ independent copies of $y$ and one $\bar y$ the event holds for all copies with probability at least $\eta^k$.

\emph{One estimate.} Let $F$ be cut into pieces for a number $d$ with $dn\ge1$. Let $a,a'$ be random elements of $A$, independent or equal, and $b,b'$ random elements of $B$, independent or equal, but not both equal. Then
\begin{equation}\label{eq:same}
P\bigl((a,b)\text{ and }(a',b')\text{ are in one piece}\bigr)\le d+\tfrac1n .
\end{equation}
Indeed, if $a=a'$, the probability for a given $a$ is $\sum_c(\deg_c(a)/n)^2\le\max_c\deg_c(a)/n\le d+\frac1n$, where $\deg_c(a)$ is the number of pairs of $a$ in the piece $c$. The case $b=b'$ is the same. If both are independent, the probability is $\sum_c(|F_c|/n^2)^2\le\max_c|F_c|/n^2\le d+\frac1n$, where $F_c$ is the piece $c$.

\emph{Step 1.} Take random $a_1,\dots,a_{k_1}$ and $b_1,\dots,b_{k_1}$. By Jensen's inequality, used twice, all $k_1^2$ pairs $(a_i,b_j)$ are in $F$ with probability at least $\delta^{k_1^2}$. Choose $d_1$ with $k_1^4d_1\le\frac14\delta^{k_1^2}$ and cut $F$ for $d_1$. By \eqref{eq:same}, if $n$ is large, then with probability at least $\frac12\delta^{k_1^2}$ all $k_1^2$ pairs are in $F$ and lie in $k_1^2$ different pieces. There are at most $M(d_1)^{k_1^2}$ lists of pieces. So for one list $(c_{ij})$ of different pieces, with a probability $\eta_1>0$ that is bounded from below in terms of $\delta,k_1,M$, the pair $(a_i,b_j)$ lies in $c_{ij}$ for all $i,j$.

Now take $k_2$ independent copies $a_{i,p}$, $b_{j,q}$, $p,q\in[k_2]$, of each $a_i$, $b_j$. By Jensen's inequality, once for each of the $2k_1$ elements, with probability at least $\eta_1'=\eta_1^{k_2^{2k_1}}$ the pair $(a_{i,p},b_{j,q})$ lies in $c_{ij}$ for all $i,j,p,q$.

\emph{Step 2.} Choose $d_2$ with $(k_1k_2)^4d_2\le\frac14\eta_1'$ and cut $F$ also for $d_2$. As in Step 1, if $n$ is large, then with probability at least $\frac12\eta_1'$ in addition all $(k_1k_2)^2$ pairs lie in different pieces of this second cut. Again one list of pieces of the second cut occurs with a probability bounded from below. Take $k_3$ independent copies $a_{i,p,r}$, $b_{j,q,s}$ of each element. With a probability $\eta_2'>0$ that is bounded from below in terms of $\delta,k_1,k_2,k_3,M$, the piece of $(a_{i,p,r},b_{j,q,s})$ in the first cut is a function of $(i,j)$, its piece in the second cut is a function of $(i,j,p,q)$, and both functions take different values at different places.

\emph{Step 3.} The probability that two of the $a_{i,p,r}$, or two of the $b_{j,q,s}$, are equal is at most $(k_1k_2k_3)^2/n$, which is less than $\eta_2'$ for large $n$. So some outcome has different elements $a_u$ and different elements $b_v$.

\emph{Order.} Pieces are sets of consecutive elements, so the order of two elements in different pieces is the order of the pieces. If the level is $1$, the two pairs lie in different pieces of the first cut, and these are determined by $(u_1,v_1)$ and $(u_1',v_1')$. If the level is $2$, use the second cut in the same way. If it is $3$, there is nothing to prove.
\end{proof}

\subsection{Orders on a product}
\begin{lemma}\label{lem:lex}
For every $m\ge3$ there is $R(m)$ such that for every strict linear order on $[k]\times[k]$, $k\ge R(m)$, there are $I,J\subset[k]$ with $m$ elements each such that the order on $I\times J$ is lexicographic: one of the two indices decides first, then the other, and each index counts upwards or downwards.
\end{lemma}
This is not new: the eight orders are the canonical orders of the edges of a complete bipartite graph in \cite[Section~2]{GMNPTV}. We include a short proof.
\begin{proof}
Give each pair $(\{i<i'\},\{j<j'\})$ as its colour the order of the four elements of $\{i,i'\}\times\{j,j'\}$; there are $24$ colours. By Ramsey's theorem for products there are $I$, $J$ with $m$ elements in which all pairs have one colour. The comparison of $(i,j)$ with $(i',j)$, $i<i'$, then has the same result for the lower and for the upper of two values of $j$. As $m\ge3$, a middle value of $j$ is both, so the result is the same for all $i<i'$ in $I$ and all $j\in J$. In the same way the comparison of $(i,j)$ with $(i,j')$, $j<j'$, always has the same result. Reverse $I$ or $J$ if necessary, so that in both cases the smaller index comes first. What is left is the comparison of $(i,j')$ with $(i',j)$ for $i<i'$ and $j<j'$, and it always has the same result too. If $(i,j')$ comes first, then $(i,\cdot)$ comes before $(i',\cdot)$ whatever the second indices are, so $i$ decides first. If $(i',j)$ comes first, then $j$ decides first.
\end{proof}

We also use: if the points of $[k]\times[k]$ have at most $C$ colours and $k$ is large in terms of $C$ and $m$, there are $I,J\subset[k]$ with $m$ elements such that $I\times J$ has one colour.

\begin{proof}[Proof of Theorem~\ref{thm:order}]
We choose $k_1$ large, then $k_2$ large in terms of $k_1$, then $k_3$ large in terms of $k_1$ and $k_2$; ``large'' is what the following steps need, and does not depend on anything else. Take $a_u$, $b_v$ from Lemma~\ref{lem:levels}.

\emph{Level 3.} For each of the $(k_1k_2)^2$ prefixes $(u_1,v_1,u_2,v_2)$ we have an order on $[k_3]\times[k_3]\ni(u_3,v_3)$. Go through the prefixes one after another and apply Lemma~\ref{lem:lex} each time to the sets that are left; a lexicographic order stays lexicographic on subsets. So there are $I_3,J_3$ with at least three elements on which all these orders are lexicographic. Let $\tau_3(u_1,v_1,u_2,v_2)$ be the type, one of eight.

\emph{Level 2.} For each of the $k_1^2$ prefixes $(u_1,v_1)$ we have, by Lemma~\ref{lem:levels}, an order on $[k_2]\times[k_2]\ni(u_2,v_2)$. In the same way there are $I_2,J_2$ with at least three elements on which, for every prefix, this order is lexicographic, of a type $\tau_2(u_1,v_1)$, and on which $\tau_3(u_1,v_1,u_2,v_2)$ does not depend on $(u_2,v_2)$.

\emph{Level 1.} There are $I_1,J_1$ with at least three elements on which $(\tau_2,\tau_3)$ does not depend on $(u_1,v_1)$ and the order of level 1 is lexicographic, of a type $\tau_1$.

\emph{End.} In each of the three types $\tau_1,\tau_2,\tau_3$ one of the two indices decides first. So in two of them, on levels $l<l'$, it is the same one. If it is the index $v$, exchange $A$ and $B$; so let it be $u$. Choose two elements of each of $I_l,J_l,I_{l'},J_{l'}$ and call them $0$ and $1$ in the direction in which the type counts. Fix all coordinates on the remaining level, the one that is neither $l$ nor $l'$. For $i=(i_1,i_2)$ and $j=(j_1,j_2)$ with binary digits let $a_i$ be the element $a_u$ with $u_l=i_1$ and $u_{l'}=i_2$, and $b_j$ the element $b_v$ with $v_l=j_1$, $v_{l'}=j_2$. These are four different $a$'s and four different $b$'s, and all sixteen pairs are in $F$. Two of the pairs are compared first by $(i_1,j_1)$ and then by $(i_2,j_2)$, each time in the order $00,01,10,11$. This is \eqref{eq:Zorder}.
\end{proof}

\section{Three groups: only \texorpdfstring{$o(n^2)$}{o(n\^{}2)} members}\label{sec:UP}

\begin{theorem}\label{thm:UP}
\UP{} holds: there is a function $f(n)=o(n^2)$ such that in setting S with at most $n$ vectors in each group every family has at most $f(n)$ members if there is an uphill direction.
\end{theorem}
\begin{proof}
Let $f(n)$ be the largest number of members of such a family. It is at most $n^2$, as a pair $(a,b)$ is in at most one member. Suppose that $f(n)\ge2\delta n^2$ for some $\delta>0$ and infinitely many $n$. For each of these $n$ take a family with at least $2\delta n^2$ members and keep the members of one half, at least $\delta n^2$ of them. Let $F$ be the set of the pairs $(a,b)$ of these members. A pair determines its member, and different members of one half have different times (Section~\ref{sub:time}); so $F$ is ordered by time and is an order family with $|F|\ge\delta n^2$. By Theorem~\ref{thm:cut}(b) it has cuts bounded by $M(d)=\lceil C/d^2\rceil$, where $C$ is an absolute constant. By Theorem~\ref{thm:order}, for large $n$ it contains $Z$, possibly after $A$ and $B$ are exchanged. This contradicts Theorem~\ref{thm:Z}.
\end{proof}

\begin{corollary}\label{cor:S}
In setting S, with or without an uphill direction, families have only $o(n^2)$ members.
\end{corollary}
\begin{proof}
Theorems~\ref{thm:26} and~\ref{thm:UP}. The proof of Theorem~\ref{thm:UP} does not use Theorem~\ref{thm:26}.
\end{proof}

Neither of the two ingredients is enough alone. There are dense orders with bounded cuts, for example the nested orders in which every block of pairs is divided into four quarters again and again, and there are dense orders without $Z$. In $\R^6$ the statement is false (Remark~\ref{rem:dim}); there the members have no order in time.

\section{All simplicial \texorpdfstring{$4$}{4}-polytopes}\label{sec:main}

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item[(a)] A simplicial $4$-polytope with $n$ vertices has only $o(n^2)$ triangular faces of which no two have a common edge: $L(n)=L^*(n)=o(n^2)$. So \LOW{} and \textup{(2C)} hold.
\item[(b)] $c^*=\frac18$. More exactly, let $\Delta(V)$ be the largest $|d|$ over all vertex maps of simplicial $4$-polytopes with $V$ vertices. Then
\[
\lim_{V\to\infty}\frac{\Delta(V)}{V^2}=\frac18 .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $g(n)=o(n^2)$ be the largest number of members of a family in setting S with at most $n$ vectors in each group (Corollary~\ref{cor:S}). Let $Y$ be a configuration of at most $n$ vectors and $\mathcal T$ an edge-disjoint family in $Y$. As in the proof of Theorem~\ref{thm:twoc} let $f$ be a linear form that is positive on $Y$, divide each vector by its value of $f$, and let $z$ be a linear form, independent of $f$, for which the values $t=z(y)$ are different.

Cut $Y$ by $t$ into $K$ blocks of at most $n/K+1$ consecutive vectors. A pair of vectors lies in at most one member of $\mathcal T$, so at most $\frac12K(n/K+1)^2$ members have two corners in one block. Every other member has its corners in three different blocks $G<G'<G''$. There are at most $K^3$ such triples of blocks. Fix one, and delete all other vectors. Choose numbers $m_1<m_2$ such that $t<m_1$ on $G$, $m_1<t<m_2$ on $G'$ and $t>m_2$ on $G''$. Take new coordinates of $\R^5$ with
\[
z_1=m_2f-z,\qquad z_2=z-m_1f
\]
as the first two. Then $z_1>0>z_2$ on $G$, $z_1,z_2>0$ on $G'$ and $z_1<0<z_2$ on $G''$. Divide the vectors of $G$ by $z_1$ and those of $G''$ by $z_2$. They get the form $a=(1,a_2,p)$ and $b=(b_1,1,q)$; the vectors of $G'$ are $x=(c_1,c_2,w)$. Before these divisions the determinant of the $(z_1,z_2)$-parts of two vectors with the values $t$ and $t'$ is
\[
(m_2-t)(t'-m_1)-(t-m_1)(m_2-t')=(m_2-m_1)(t'-t).
\]
So the three numbers in \eqref{eq:S} are positive multiples of $t_b-t_a$, $t_x-t_a$ and $t_b-t_x$, and all are positive. This is setting S with $A=G$, $X=G'$, $B=G''$. By (F1) and (F2) the members of $\mathcal T$ with one corner in each of the three blocks are members in the sense of Section~\ref{sub:three}, and they form a family. So there are at most $g(n)$ of them. Together
\[
L^*(n)\le\tfrac12K\Bigl(\frac nK+1\Bigr)^2+K^3g(n).
\]
Let first $n\to\infty$ and then $K\to\infty$. This gives \LOW{}; use Lemma~\ref{lem:LL} for $L$, and $\lambda_O\le L^*$ for (2C).

(b) By (a) and Theorem~\ref{thm:cond}, $c^*=\frac18$; so the upper limit of $\Delta(V)/V^2$ is $\frac18$. The cyclic polytopes give $\Delta(V)\ge\binom{\lfloor(V-1)/2\rfloor}2$ for every $V\ge5$ (Table~\ref{tab:known}), so the lower limit is at least $\frac18$.
\end{proof}

\begin{corollary}[Bihan's question for $n=4$, asymptotically]\label{cor:bihan}
Consider systems $F$ of four real polynomials in four variables with $N$ monomials in total, for which all maximal minors of the exponent matrix (with a row of ones) and of the coefficient matrix are nonzero. The largest $|\deg F|$ is $\bigl(\frac18+o(1)\bigr)N^2$.
\end{corollary}
\begin{proof}
Under this condition the degree of $F$ is the degree of the vertex map of the Newton polytope that sends each vertex to its column of coefficients \cite[Theorem~A and Lemma~3.1]{D}, \cite{B}. The polytope then has dimension $4$, is simplicial and has $V\le N$ vertices. For the upper bound use Theorem~\ref{thm:main}(b) if $V$ is large, and Bihan's bound $|d|\le V^2/4$ (Table~\ref{tab:known}) for the finitely many small $V$. The lower bound is the example on cyclic polytopes in \cite{P1}; a small movement makes all the minors nonzero and does not change the degree.
\end{proof}

\subsection*{What is not proved}
\begin{itemize}
\item There is no rate. The proofs use Ramsey's theorem, the triangle removal lemma and a limit argument, so they give no useful bound for $L(n)/n^2$ or for $\Delta(V)/V^2-\frac18$. Between the known order $n^{3/2}$ from below and $o(n^2)$ from above the growth of $L(n)$ is open.
\item For finite $V$ the exact value of $\Delta(V)$ is not determined. For cyclic polytopes the bound $V^2/8$ holds for every $V$ \cite{P2}; whether $\Delta(V)\le V^2/8$ holds for every $V$ and all simplicial $4$-polytopes is not decided here.
\item Nothing is said about $n\ge5$ variables. For $n=5$ the analogue of part (a) is false by Remark~\ref{rem:dim}. For $n\ge6$ it is false because in a cyclic $n$-polytope every three vertices are the vertices of a face, and among $V$ points there are order $V^2$ triples of which no two have a common pair.
\end{itemize}

\section{Facets that are not simplices}\label{sec:eri}

In this section $4$-polytopes need not be simplicial. Erickson \cite[Section~8]{Eri} conjectured that no $4$-polytopes with $n$ vertices have order $n^2$ facets that are not simplices; see Section~\ref{sub:history}. This follows from $L(n)=o(n^2)$. \emph{Status: that $N(n)=o(n^2)$ is checked in Lean, by another proof; the inequality of Theorem~\ref{thm:eri} is not. The proof printed here has had two readers} (Tables~\ref{tab:lean} and \ref{tab:status}).

\begin{theorem}\label{thm:eri}
Let $N(n)$ be the largest number of facets that are not simplices, over all $4$-polytopes with $n\ge5$ vertices. For all integers $D\ge3$ and $M\ge5$
\[
N(n)\ \le\ M\Bigl((3D-5)\,L(n)+\frac{36\,n^2}D\Bigr)+\frac{n^2}{2(M-2)} .
\]
So $N(n)=o(n^2)$ by Theorem~\ref{thm:main}.
\end{theorem}

The idea: pull the vertices of the polytope in a random order. This makes the polytope simplicial. With a probability that is not too small, every facet that is not a simplex leaves behind a triangular face of its own, and few of these triangles can have a common edge.

\subsection*{Pulling}
Let $P$ be a $4$-polytope and $w$ a vertex. \emph{Pulling} $w$ means to replace $w$ by a point beyond all facets that contain $w$, beneath all others, and close to $w$. We keep the name $w$ for the new point and describe faces by their sets of vertices. The new polytope has the same vertices. Its facets are the facets of $P$ without $w$, and the pyramids $\{w\}\cup G$, where $G$ is a $2$-face without $w$ of a facet $Q\ni w$ of $P$ \cite{EGK}, \cite[Section~5.2]{Gru}. We use three simple consequences.

(P1) \emph{If all vertices are pulled one after the other, a simplicial $4$-polytope results.} After $v$ is pulled, every facet that contains $v$ is a pyramid with apex $v$. Later steps keep this. Indeed a new facet that contains $v$ is $\{w\}\cup G$ with $v\in G$, and $G$ is a $2$-face of a pyramid with apex $v$; so $G$ is a triangle, and $\{w\}\cup G$ is a tetrahedron. At the end every facet is a pyramid over each of its vertices, hence a simplex.

(P2) \emph{An edge or a triangular face stays a face.} Let $\sigma$ be such a face and let $w$ be pulled. If $w\notin\sigma$, then some facet that contains $\sigma$ does not contain $w$, because $\sigma$ is the intersection of the facets that contain it. This facet stays. If $w\in\sigma$, let $Q$ be a facet that contains $\sigma$. The face $\sigma\setminus\{w\}$ of $Q$ is a vertex or an edge, so it is the intersection of the $2$-faces of $Q$ that contain it; one of these, $G$, does not contain $w$. The new facet $\{w\}\cup G$ is a pyramid over $G$, and $\sigma$ is a face of it.

(P3) \emph{Let $Q$ be a facet, $v$ a vertex of $Q$ and $xy$ an edge of $Q$ with $v\ne x,y$. If $v$ is pulled before all other vertices of $Q$, then $\{v,x,y\}$ is a face of the final polytope.} As long as only vertices outside $Q$ are pulled, $Q$ stays a facet. The two $2$-faces of $Q$ at $xy$ have only $x,y$ in common, so one of them, $G$, does not contain $v$. After $v$ is pulled, $\{v\}\cup G$ is a facet and $\{v,x,y\}$ is a triangular face of it. Then use (P2).

\subsection*{A triangle for every facet}
\begin{lemma}\label{lem:tau}
Let $Q$ be a $3$-polytope with $m\ge5$ vertices and $H$ a set of edges of $Q$. There are an edge $xy$ of $Q$ and a vertex $v\ne x,y$ such that the number of the pairs $xy$, $vx$, $vy$ that are in $H$ is not $1$.
\end{lemma}
\begin{proof}
Suppose that it is $1$ for all $xy$ and $v$. If two edges $xy$, $xv$ in $H$ had a common vertex, the edge $xy$ and the vertex $v$ would give a number $\ge2$. So every vertex is in at most one edge of $H$. If some edge $xy$ of $Q$ is not in $H$, then each of the $m-2\ge3$ other vertices is joined to $x$ or to $y$ by an edge of $H$; but there are at most two such edges. So all edges of $Q$ are in $H$, and a vertex of $Q$ is in at least three of them, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eri}]
Let $P$ be a $4$-polytope with $n$ vertices. For a facet $Q$ let $m_Q$ be its number of vertices. Let $P'$ be a simplicial polytope that results from pulling all vertices of $P$ in some order. It has $n$ vertices and at most $n(n-3)/2\le n^2/2$ facets.

\emph{Sizes.} The facets of $P'$ whose vertices lie in $Q$ form a triangulation of $Q$ with all $m_Q$ vertices (draw the facets of each stage with the old positions of the vertices: they subdivide the boundary of $P$, and a step only subdivides each cell $R\ni w$ into the pyramids $\{w\}\cup G$; so every facet of $P'$ lies in exactly one $Q$). Such a triangulation has at least $m_Q-3$ tetrahedra: start with one and add tetrahedra along common triangles, each brings at most one new vertex. So
\begin{equation}\label{eq:sizes}
\sum_Q(m_Q-3)\le\tfrac12n^2 .
\end{equation}
In particular at most $n^2/(2(M-2))$ facets have more than $M$ vertices. A facet has at most $3m_Q-6\le6(m_Q-3)$ edges. So the numbers of facets at the edges of $P$ have at most the sum $3n^2$.

\emph{High edges.} Let $H$ be the set of the edges of $P$ that lie in at least $D$ facets of $P$. Then $|H|\le3n^2/D$. For every facet $Q$ of $P$ that is not a simplex choose by Lemma~\ref{lem:tau}, for the set of the edges of $Q$ in $H$, a triple $\tau_Q=\{v_Q,x_Q,y_Q\}$; it does not depend on an order. Any two vertices of $Q$ that are joined by an edge of $P$ are joined by an edge of $Q$. So the number of the pairs in $\tau_Q$ that are in $H$ is not $1$.

\emph{Order.} Let $N_M$ be the number of facets that are not simplices and have at most $M$ vertices. Pull the vertices in a random order. By (P3), $\tau_Q$ is a face of $P'$ with probability at least $1/m_Q$, the probability that $v_Q$ is the first vertex of $Q$. So there is an order for which $\tau_Q$ is a face of $P'$ for a set $\mathcal Q$ of at least $N_M/M$ of these facets. Fix it.

\emph{Triangles with two or three pairs in $H$.} By (P2) the edges in $H$ are edges of $P'$. Let $h_v$ be the number of those at $v$. If $vx$ and $vy$ are in $H$ and $\{v,x,y\}$ is a face of $P'$, then $xy$ is an edge of the link of $v$ in the boundary of $P'$, a planar graph, between two of $h_v$ vertices; there are at most $3h_v$ such edges. So $P'$ has at most $\sum_v3h_v=6|H|$ triangles with at least two pairs in $H$. The three points of a triple $\tau_Q$ are not on a line, and two facets of $P$ meet in at most a $2$-face, which lies in no third facet; so a triple is $\tau_Q$ for at most two facets $Q$. Hence at most $12|H|\le36n^2/D$ facets in $\mathcal Q$ have a $\tau_Q$ of this kind.

\emph{Triangles with no pair in $H$.} Let $\mathcal Q_0$ be the set of the other facets in $\mathcal Q$. A pair in $\tau_Q$, $Q\in\mathcal Q_0$, lies in fewer than $D$ facets of $P$: if it is an edge of $P$, because it is not in $H$; if not, because the smallest face that contains it is a facet or a $2$-face, so that it lies in at most two facets, and $D\ge3$. So for each $Q\in\mathcal Q_0$ there are at most $3(D-2)$ other $Q'\in\mathcal Q_0$ for which $\tau_{Q'}$ and $\tau_Q$ have a common pair. Choose facets of $\mathcal Q_0$ one after the other and each time delete these. This gives at least $|\mathcal Q_0|/(3D-5)$ triangular faces of $P'$ of which no two have a common edge. So $|\mathcal Q_0|\le(3D-5)L(n)$.

Together $N_M/M\le|\mathcal Q|\le(3D-5)L(n)+36n^2/D$, and the facets with more than $M$ vertices are at most $n^2/(2(M-2))$.

For the last statement let $\eps>0$. Choose $M$ with $1/(2(M-2))<\eps/3$, then $D$ with $36M/D<\eps/3$; for large $n$ the term with $L(n)$ is below $\eps n^2/3$ by Theorem~\ref{thm:main}(a).
\end{proof}

\begin{remark}
(a) The proof uses convexity in $\R^4$ only through the bound for $L(n)$, which needs that $P'$ is again a convex polytope. So it does not contradict the $3$-spheres of \cite{NSW} with order $n^2$ facets that are bipyramids; for spheres the analogue of $L(n)=o(n^2)$ is false \cite{SS}.
(b) From below $N(n)\ge cn^{3/2}$ is known \cite[Corollary~4.8]{NSW}. Like the main theorem, Theorem~\ref{thm:eri} has no rate.
(c) For facets that are bipyramids over a triangle there is a shorter way. Move the vertices $x$ to $x+\eps w(x)$ or to $x-\eps w(x)$ with general $w$ and small $\eps>0$. For one of the two signs at least half of these facets are cut into three tetrahedra round a new edge of degree $3$, and Corollary~\ref{cor:quad} applies.
(d) Some steps were also tested by a program on $27$ explicit polytopes with whole coordinates (the $24$-cell, the cube and $25$ hulls of random points of $\{0,1,2\}^4$): the pulled complexes, the inequality \eqref{eq:sizes} and (P3) for the chosen triples, without failure. This is no proof.
\end{remark}

\begin{corollary}\label{cor:quad}
A simplicial $4$-polytope with $n$ vertices has only $o(n^2)$ edges that do not lie in exactly four facets. Dually, a simple $4$-polytope with $n$ facets has only $o(n^2)$ two-dimensional faces that are not quadrilaterals.
\end{corollary}
\begin{proof}
By \cite[Lemma~12.1]{P3} the number of these edges is, for every integer $D\ge4$, at most $27(3D-5)L(n)+990F/D$, where $F\le n^2/2$ is the number of facets. Use Theorem~\ref{thm:main}(a). An edge that lies in $k$ facets corresponds to a $2$-face with $k$ sides of the dual polytope.
\end{proof}
A simple $4$-polytope with $n$ facets can have order $n^{3/2}$ triangular $2$-faces \cite[Theorem~1.4]{NSW}; this answered a question of Ziegler, whether all but $O(n)$ of its $2$-faces are quadrilaterals. The corollary bounds the exceptions from above.

\section{What has been checked, and by whom}\label{sec:status}

\subsection{Lean}
The main theorem has been checked in Lean~4 (version 4.37.1) with Mathlib v4.37.1. The final statement is
\begin{verbatim}
theorem Shapes.UPMain.final : LOWstar /\ TwoC /\ cstar = 1 / 8
\end{verbatim}
It uses no axioms besides the three standard ones (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), and there is no open assumption. The $180$ files behind it were also run through \texttt{leanchecker}, which is the kernel of Lean run a second time, not a different program. Theorem~\ref{thm:eri} and Corollary~\ref{cor:quad} were checked later, in nine more files, with the same three axioms and the same second run. Table~\ref{tab:lean} lists the main steps.

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.33\textwidth}p{0.27\textwidth}p{0.32\textwidth}}\toprule
statement here & name in Lean & difference\\\midrule
Theorem~\ref{thm:cond} & \texttt{degree\_le}, \texttt{cstar\_eq\_of\_twoC} & see \cite[Section~13]{P3}\\
Theorem~\ref{thm:twoc} & \texttt{L\_le\_blocks}, \texttt{twoC\_iff\_lowstar} & neighbourhoods in place of balls\\
Theorem~\ref{thm:26} & \texttt{theorem26} & a member is not asked to have independent corners\\
Theorems~\ref{thm:runs}, \ref{thm:cut} & \texttt{theorem1U}, \texttt{cut\_lemmaU} & plane picture of Section~\ref{sub:plane}; other constants; part (a) of Theorem~\ref{thm:cut} not stated separately\\
Theorem~\ref{thm:Z} & \texttt{no\_ZTable} & stated in the plane picture of Section~\ref{sub:plane}\\
Theorem~\ref{thm:order} & \texttt{theorem\_A} & equal times are allowed\\
Theorem~\ref{thm:UP} & \texttt{theoremB}, \texttt{upBoth\_small} & as for Theorem~\ref{thm:26}\\
Corollary~\ref{cor:S} & \texttt{settingS} & as for Theorem~\ref{thm:26}\\
Theorem~\ref{thm:main} & \texttt{lowstar}, \texttt{twoC}, \texttt{cstar\_eq} & part (a) for $L^*$, not for $L$; $c^*$ as an upper limit; the limit was proved in Lean in a separate test file of a reader\\
Theorem~\ref{thm:eri}, $N(n)=o(n^2)$ & \texttt{erickson\_sets}, \texttt{erickson} & another proof; the inequality only with other constants (\texttt{erickson\_explicit})\\
Corollary~\ref{cor:quad}, first part & \texttt{edges\_not\_four} & for configurations, that is, vertices in general position\\\bottomrule
\end{tabular}
\medskip
\caption{The main steps in Lean.}
\label{tab:lean}
\end{table}

\emph{What Lean does not cover.}
\begin{itemize}
\item \emph{Whether the definitions say what is meant.} In Lean a simplicial $4$-polytope with $n$ vertices is a set of $n$ vectors of $\R^5$ in general position in an open half-space, each of which is a corner of some facet. The degree of a vertex map is the signed count of the facets whose image cone contains a general point, and \texttt{cstar} is the upper limit of the largest absolute value of this count, divided by $n^2$. The definitions are printed in Appendix~\ref{app:lean}. A human has to read them; none has done so yet.
\item \emph{Two textbook facts:} the signed count is the topological degree; and vertices and maps in special position can be moved a little into general position without changing the boundary complex and the degree. Proofs are in Appendix~\ref{app:lean}.
\item \emph{Bihan's passage} from systems of equations to vertex maps \cite{D,B}. It is needed for Corollary~\ref{cor:bihan}, not for Theorem~\ref{thm:main}.
\end{itemize}
\emph{Facets that are not simplices.} The final statement \texttt{erickson\_sets} speaks of convex hulls of finite sets in $\R^4$ with an inner point, simplicial or not; it is printed in Appendix~\ref{app:lean}. Its proof in Lean has the same plan as Section~\ref{sec:eri}, but other steps, and gives $N(n)\le144M^4L^*(n)+12n^2/M$ for every whole $M\ge1$. From Section~\ref{sec:eri} the following is \emph{not} in Lean: the inequality of Theorem~\ref{thm:eri} with its constants; (P1), (P2) and the inequality \eqref{eq:sizes}; the remarks; Corollary~\ref{cor:quad} for vertices in special position, and its dual form.

Also not in Lean: Lemma~\ref{lem:LL} (Lean speaks of configurations), Remark~\ref{rem:dim}, the controls and real tables of Section~\ref{sub:rerun}, and Lemma~\ref{lem:lex}, which the Lean proof does not need.

\subsection{Readers}
``Reader'' means a separate AI session, not the one that found the proof, that worked through it and derived it again. The numbers B\dots{} are the names of the readers in our records. \textbf{No human has checked any line of Tables~\ref{tab:lean} and \ref{tab:status}.}

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.40\textwidth}p{0.52\textwidth}}\toprule
part & read by\\\midrule
Theorem~\ref{thm:cond} (from \cite{P3}) & 1 reader and an audit; B185 read the definitions in Lean\\
Lemma~\ref{lem:LL} & B638, B640\\
Theorem~\ref{thm:twoc} with Lemmas~\ref{lem:r1} to \ref{lem:r3} & B150, B638\\
Theorem~\ref{thm:26}, Step 1 & B583, B586, B638; the Lean statement: B376\\
Theorem~\ref{thm:26}, Step 2 & B585, B586, B638; the Lean statement: B377\\
Theorem~\ref{thm:26}, Step 3 & B599, B600, B638; the Lean statement: B378\\
Section~\ref{sec:cut} & B609, B635, B636, B638\\
Theorem~\ref{thm:Z} & B616, B633, B634, B635, B636, B638, each with a program of its own\\
Theorem~\ref{thm:order} & B635, B636, B640\\
Theorems~\ref{thm:UP}, \ref{thm:main} & B635, B636, B640\\
Theorem~\ref{thm:eri} & B641, B642; the Lean statement: B642\\
Corollary~\ref{cor:quad} & \textbf{one reader only}: B641; the Lean statement: B642\\
Corollary~\ref{cor:bihan} & \textbf{one reader only}: B640\\
Lemmas~\ref{lem:factA}, \ref{lem:factB} & \textbf{one reader only}: B641\\
the printed code of Appendix~\ref{app:lean} against the Lean files & B639, B641\\
Remark~\ref{rem:dim} & B635, B638\\
Remark~\ref{rem:twelve} & B634; run again by B638; in Lean\\
the Lean files of Sections~\ref{sec:cut} to \ref{sec:main} & B637\\\bottomrule
\end{tabular}
\medskip
\caption{Who has read what.}
\label{tab:status}
\end{table}

\emph{Quoted, not proved here:} the theorems of \cite{P3} and \cite{P2} behind Theorem~\ref{thm:cond}; the triangle removal lemma \cite{RS}; Ramsey's theorem; standard facts on ultraproducts and Loeb measures \cite{Loeb}; the correctness of the program that writes the formula and of drat-trim, for a reader who does not use the Lean proof; and, for Corollary~\ref{cor:bihan}, the results of \cite{D,B}.

\appendix

\section{Proof of Theorem~\ref{thm:26}}\label{app:26}

Throughout this appendix \UP{} is assumed, with a function $f(n)=o(n^2)$. We work with admissible sets (Section~\ref{sub:three}), with at most $n$ vectors in each group. \UP{} holds for them too, because linear maps and positive scalings change neither members nor the existence of an uphill direction. For every linear form $v$ and every family,
\begin{equation}\label{eq:cut0}
\begin{gathered}
\text{at most $f(n)$ members have $v(a),v(b)>0>v(x)$,}\\
\text{and at most $f(n)$ members have $v(a),v(b)<0<v(x)$.}
\end{gathered}
\end{equation}
For the first, delete all $a,b$ with $v\le0$ and all $x$ with $v\ge0$; the members in question stay members, and $v$ is an uphill direction. For the second use $-v$. The number $n$ in $f(n)$ is always the original one.

We use the \emph{triangle removal lemma} \cite{RS}: for every $c>0$ there is $r(c)>0$ such that a tripartite graph with at most $n$ vertices in each part that contains $cn^2$ edge-disjoint triangles contains at least $r(c)n^3$ triangles.

A \emph{picture} is a linear map $g\in GL_5(\R)$. Given a picture, all vectors are replaced by their images and scaled to length $1$; lengths, angles and distances are meant after that.

\subsection{Step 1: corners apart force nearness to one subspace}\label{app:s1}

\begin{proposition}\label{prop:s1}
For every $c\in(0,1)$ there is $\delta(c)>0$, and for all $s_0,r_0\in(0,1)$ there is $n_0=n_0(c,s_0,r_0,f)$, such that the following holds for $n\ge n_0$. Let an admissible set, a picture and a family $\mathcal F$ with at least $cn^2$ members be given such that for every member the three angles between its corners lie in $[s_0,\pi-s_0]$. Then there is a $3$-dimensional linear subspace $\Pi$ of $\R^5$ such that at least $\delta(c)n^2$ members of $\mathcal F$ have all three corners within distance $r_0$ of $\Pi$.
\end{proposition}
The point is that $\delta(c)$ does not depend on $s_0$ and $r_0$.

\begin{lemma}\label{lem:21}
For $s_0,r_1\in(0,1)$ there is a finite set $\cV$ of linear forms on $\R^5$, which depends only on $s_0$ and $r_1$, such that: if $a,b,x$ are unit vectors, the angle between $a$ and $b$ is at most $\pi-s_0$, and $\dist(x,\cone(a,b))>r_1$, then some $v\in\cV$ has $v(a),v(b)>0>v(x)$.
\end{lemma}
\begin{proof}
Let $y$ be the point of $\cone(a,b)$ nearest to $x$, $d=|x-y|\in(r_1,1]$ and $\nu=(y-x)/d$. As the cone is closed and convex, $\nu\cdot z\ge0$ for $z$ in the cone, and $\nu\cdot y=0$; so $\nu\cdot x=-d$. Let $u$ be the unit bisector of $a$ and $b$. Then $u\cdot a=u\cdot b\ge\sin(s_0/2)=:\sigma$. The vector $v_0=\nu+\frac d2u$ has $v_0\cdot a,\,v_0\cdot b\ge d\sigma/2$, $v_0\cdot x\le-d/2$ and $|v_0|\le\frac32$. So with $\kappa=r_1\sigma/2$ its values are at least $\kappa$ at $a,b$ and at most $-\kappa$ at $x$. Let $\cV$ be a finite $\kappa/2$-net of the ball of radius $\frac32$. The element of $\cV$ nearest to $v_0$ changes the values by at most $\kappa/2$.
\end{proof}

\begin{lemma}[fan at one hub]\label{lem:23}
Let $\eta,\alpha_0\in(0,1)$ and $\rho\le\alpha_0\eta/15$. Let $x$ be a unit vector and $(a_i,b_i,x)$, $i\in I$, members of one family, $a_i$ unit vectors, $x=\alpha_ia_i+\beta_ib_i+e_i$ with $\alpha_i\ge\alpha_0$, $\beta_i\ge0$, $|e_i|\le\rho$. Then there is a $3$-dimensional linear subspace $\Pi$ that contains $x$ and has all $a_i$ within distance $\eta$.
\end{lemma}
\begin{proof}
Let $y_i$ be a form of the $i$-th member; $y_i\ge0$ on all vectors. As $y_j(x)=0$, for all $i,j$
\[
0\le\alpha_iy_j(a_i)\le\alpha_iy_j(a_i)+\beta_iy_j(b_i)=-y_j(e_i).
\]
Let $e_i'=-e_i/\alpha_i$, so $|e_i'|\le\rho':=\rho/\alpha_0\le\eta/15$. Let $p_i$, $e_i''$ be the orthogonal projections of $a_i$, $e_i'$ to the $4$-space $x^\perp$; $y_j$ has the same values at them. So
\begin{equation}\label{eq:fan}
0\le y_j(p_i)\le y_j(e_i'')\le\rho'|y_j|,\qquad y_i(p_i)=y_i(e_i'')=0,
\end{equation}
where $|y_j|\ne0$ is the norm on $x^\perp$. Call $p_1,p_2,p_3$ \emph{thick} if they are linearly independent and every linear form on their span $G$ that has absolute value at most $m$ at all three has norm at most $15m/(2\eta)$.

\emph{(a) No three members have thick $p_1,p_2,p_3$.} Suppose they do. Let $N$ be a unit vector of $x^\perp$ orthogonal to $G$. By \eqref{eq:fan} the part of $y_i$ along $G$ has norm at most $\frac{15}{2\eta}\rho'|y_i|\le\frac12|y_i|$. So $y_i(N)\ne0$. Scale to $|y_i(N)|=1$; the relations $0\le y_j(p_i)\le y_j(e_i'')$ and $y_i(p_i)=y_i(e_i'')=0$ remain.

If two signs differ, say $y_1(N)=1$, $y_2(N)=-1$, let $l=y_1+y_2$. It is $0$ at $N$; let $g$ be its norm on $G$. Then $0\le l(p_i)\le l(e_i'')\le\rho'g$ for $i=1,2,3$, so $g\le g/2$, $g=0$ and $l=0$ on $x^\perp$. So $y_2(p_1)=-y_1(p_1)=0$, that is $y_2(a_1)=0$. But $a_1\ne a_2$, since two members of a family with the same hub have different corners in $A$, and $a_1$ is not $b_2$ or $x$; so $y_2(a_1)>0$. Contradiction.

If all signs are equal, let $l_{ij}=y_j-y_i$. It is $0$ at $N$; let $g_{ij}=g_{ji}$ be its norm. We have $0\le l_{ij}(p_i)=y_j(p_i)\le y_j(e_i'')=l_{ij}(e_i'')\le\rho'g_{ij}$, and $|l_{ij}(p_j)|=|l_{ji}(p_j)|\le\rho'g_{ij}$. Let $\Gamma$ be the largest $g_{ij}$. At the third point $l_{ij}(p_k)=l_{ik}(p_k)-l_{jk}(p_k)$, and both terms lie in $[-\rho'\Gamma,0]$; so $|l_{ij}(p_k)|\le\rho'\Gamma$. Hence $\Gamma\le\frac{15}{2\eta}\rho'\Gamma\le\Gamma/2$, $\Gamma=0$, $y_1=y_2$ on $x^\perp$ and $y_2(a_1)=y_1(a_1)=0$, a contradiction as before.

\emph{(b) End.} Let $p_1$ be the longest of the $p_i$, and $p_2$ one with the largest distance $d_2$ from the line $\R p_1$. If $|p_1|<\eta$ or $d_2<\eta$, every $2$-dimensional subspace $L$ of $x^\perp$ that contains $p_1$ has all $p_i$ within $\eta$. Otherwise let $L=\spn(p_1,p_2)$, and suppose that $d_3=\dist(p_3,L)\ge\eta$ for some $p_3$. In the orthonormal basis made from $p_1,p_2,p_3$ in this order, $p_1=(P,0,0)$, $p_2=(c_2,d_2,0)$, $p_3=(c_3,c',d_3)$ with $|c_2|,|c_3|\le P\le1$ and $(c'^2+d_3^2)^{1/2}\le d_2$. The three are independent, as $P,d_2,d_3>0$. The vectors of the dual basis have the lengths $1/\dist(p_i,\text{span of the other two})$. For $p_3$ this is $1/d_3$. For $p_2$ the distance is $Pd_2d_3/|p_1\times p_3|$ with $|p_1\times p_3|=P(c'^2+d_3^2)^{1/2}\le Pd_2$, so the length is at most $1/d_3$. For $p_1$ use $|p_2\times p_3|^2=(c_2c'-d_2c_3)^2+(c_2d_3)^2+(d_2d_3)^2\le(4+1+1)P^2d_2^2$, since $d_3\le d_2$ and $d_3\le|p_3|\le P$; so the length is at most $\sqrt6/d_3$. A form with values at most $m$ at the three points has norm at most $m(2+\sqrt6)/\eta\le15m/(2\eta)$. So the three points are thick, against (a). So all $p_i$ are within $\eta$ of $L$, and all $a_i$ within $\eta$ of $\Pi=L+\R x$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:s1}]
Let $\alpha_0=\frac12\sin(s_0/2)$, let $\eta$ and then $r_1$ be small, chosen at the end, with $r_1\le\min(\frac12,s_0/4,\alpha_0\eta/15)$.

(i) For each $v\in\cV(s_0,r_1)$ at most $f(n)$ members have $v(a),v(b)>0>v(x)$, by \eqref{eq:cut0}. The set $\cV$ does not depend on $n$. So for large $n$ a subfamily $\mathcal F_1$ with at least $\frac c2n^2$ members has $\dist(x,\cone(a,b))\le r_1$ for all its members, by Lemma~\ref{lem:21}.

(ii) For a member of $\mathcal F_1$ let $y=\alpha a+\beta b$, $\alpha,\beta\ge0$, be the point of the cone nearest to $x$ and $e=x-y$, $|e|\le r_1$. Then $\frac12\le|y|\le1$, and the angle between $y$ and $x$ is at most $2r_1\le s_0/2$. So the angle between $y$ and $b$ is at least $s_0/2$, and at most the angle between $a$ and $b$, so at most $\pi-s_0$. The part of $y$ orthogonal to $b$ has length $\alpha\sin\angle(a,b)=|y|\sin\angle(y,b)\ge\frac12\sin(s_0/2)$. So $\alpha_0\le\alpha\le1/\sin s_0$, and the same for $\beta$.

(iii) Lemma~\ref{lem:23} with $\rho=r_1$ gives for each hub $x_0$ used by $\mathcal F_1$ a $3$-dimensional subspace $\Pi_{x_0}\ni x_0$ with $\dist(a',\Pi_{x_0})\le\eta$ for all members $(a',b',x_0)$ of $\mathcal F_1$. Then $b'=(x_0-e-\alpha a')/\beta$ gives $\dist(b',\Pi_{x_0})\le(r_1+\eta/\sin s_0)/\alpha_0=:\eta_1$.

(iv) Let $G$ be the tripartite graph whose edges are the pairs of corners of members of $\mathcal F_1$. By the removal lemma it has at least $r(c/2)n^3$ triangles. So some hub $x_0$ lies in at least $\delta n^2$ of them, $\delta=\delta(c)=r(c/2)$. Let $\Pi=\Pi_{x_0}$ and let $(a,b,x_0)$ be such a triangle. The edges $ax_0$ and $bx_0$ belong to members of $\mathcal F_1$ at $x_0$, so $a$ and $b$ are within $\max(\eta,\eta_1)$ of $\Pi$. The edge $ab$ belongs to exactly one member $(a,b,x)$ of $\mathcal F_1$, and $x=\alpha a+\beta b+e$ gives $\dist(x,\Pi)\le\frac2{\sin s_0}\max(\eta,\eta_1)+r_1$. Different triangles at $x_0$ have different edges $ab$ and so give different members. Choose $\eta$ and then $r_1$ so small that all these bounds are at most $r_0$.
\end{proof}

\subsection{Step 2: large families have no picture with corners apart}\label{app:s2}

\begin{proposition}\label{prop:s2}
For $c,s_0\in(0,1)$ there is $n_0=n_0(c,s_0,f)$ such that for $n\ge n_0$ no family with at least $cn^2$ members in an admissible set has a picture in which for every member the three angles between its corners lie in $[s_0,\pi-s_0]$.
\end{proposition}

\subsubsection*{Language}
Suppose that the proposition is false for some $c,s_0$: there are infinitely many $n$ with such families $\mathcal F_n$. Take an ultraproduct. Let $\K$ be the ultrapower of $\R$; $A,B,X,\mathcal F$ are internal, and \emph{form} means internal linear form. We write $y\ll z$ if $y/z$ is infinitesimal, $y\sim z$ (\emph{same size}) if $y/z$ is finite and not infinitesimal, and $\st$ for the standard part. Let $\mu_A,\mu_B,\mu_X$ be the Loeb measures \cite{Loeb} of the counting measures divided by $n$. $\mathcal F$ is a set of positive measure in $A\times B$, in $A\times X$ and in $B\times X$, and the three measures agree, because any two corners fix the member. \emph{Dense} means of positive measure. For a dense measurable set $M$ of members let $\nu_M$ be the probability measure on $M$ proportional to the measure of $A\times B$, with marginals $\nu^a,\nu^b,\nu^x$.

By \eqref{eq:cut0}, for each form $v$, almost no member has $v(a),v(b)>0>v(x)$ or $v(a),v(b)<0<v(x)$. We call this \Cut{}. We use it for countably many forms, or for forms that depend on finitely many random members (then by Fubini).

\emph{Real pictures.} Let $g_1,\dots,g_k$ be forms that, after each vector is multiplied by a positive number, are finite on the vectors of a dense set of members and not all infinitesimal at any of them; $\st g=(\st g_1,\dots,\st g_k)\in\R^k$. If $\st g(a)$ and $\st g(b)$ are not parallel, then by \Cut{} for all rational combinations of the $g_i$
\begin{equation}\label{eq:real}
\st g(x)\ \text{lies in the closed cone of}\ \st g(a),\ \st g(b).
\end{equation}

\subsubsection*{The base}
\begin{lemma}\label{lem:base}
There are $d\in\{2,3\}$, forms $u=(u_1,\dots,u_d)$ and a dense set $M$ of members, all vectors scaled so that $|u(y)|=1$, such that with $\ub=\st u$:
\begin{enumerate}
\item[(B1)] $\ub(a),\ub(b),\ub(x)$ are pairwise neither equal nor opposite, and $\ub(x)=\lambda\ub(a)+\mu\ub(b)$ with $\lambda,\mu>0$;
\item[(B2)] no dense subset of $M$ has all $\ub(a),\ub(b),\ub(x)$ in one $(d-1)$-dimensional subspace;
\item[(B3)] for every form $p$, every $D>0$ in $\K$ and every dense $M'\subset M$ on whose vectors $p/D$ is finite, some $d$-dimensional subspace of $\R^{d+1}$ contains the vectors $\st(u,p/D)$ of all three corners for a dense set of members of $M'$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the picture $g$ of the family the vectors $\st g(y)\in\R^5$ of the corners of a member are pairwise neither equal nor opposite. By Proposition~\ref{prop:s1} with $r_0=1/m$, $m\to\infty$, where $\delta(c)$ stays fixed, and by compactness of the set of $3$-dimensional subspaces, a dense set of members has its three vectors in one real $3$-dimensional subspace $\Pi$.

\emph{Case 1:} there is a dense set of members with vectors in $\Pi$ no dense subset of which has its vectors in one $2$-dimensional subspace. Let $u$ be three real combinations of $g_1,\dots,g_5$ that are coordinates on $\Pi$; $d=3$. (B1) follows from \eqref{eq:real}, and (B2) holds. For (B3) apply Proposition~\ref{prop:s1} to dense internal parts of $M'$ and the picture $(u,p/D,\tau q)$, where $q$ is a form that completes the others to a basis and $\tau>0$ is so small that $\tau q$ is infinitesimal. The angles are bounded away from $0$ and $\pi$ on a dense part, because the $\ub$ are not parallel. So there is a real subspace of dimension $3$ of $\R^5$ as before; intersect it with $\{\text{last coordinate}=0\}$, and enlarge it if it becomes smaller than $3$-dimensional. If $p$ is a combination of the $u_i$, there is no such picture; but then by (B2) the coefficients of $p/D$ are finite, $\st(p/D)$ is a real linear form of $\ub$, and (B3) is trivial.

\emph{Case 2:} otherwise a dense set of members has its vectors in one $2$-dimensional real subspace. Let $u$ be two coordinates on it. (B1) holds, and (B2) holds for $d=2$ since $\ub(a),\ub(b)$ are not parallel. If (B3) holds, we are done with $d=2$. If not, there are $p$, $D$ and a dense $M'$ with $p/D$ finite such that no dense set of members of $M'$ has the vectors $\st(u,p/D)$ in a $2$-dimensional subspace of $\R^3$. Then the forms $(u,p/D)$, after scaling, are a base with $d=3$ as in Case 1.
\end{proof}

(B1), (B2), (B3) stay true for dense subsets of $M$. From now on $\gf$ is one generic form, scaled so that it is infinitesimal on all vectors of $M$. \emph{Generic} means: for $d$ vectors $y_1,\dots,y_d$ with independent $u(y_i)$ and any other vector $y\notin W:=\spn(y_1,\dots,y_d)$ we have $\gf(y)\ne\sum c_i\gf(y_i)$ where $u(y)=\sum c_iu(y_i)$. This is possible, as $y-\sum c_iy_i\ne0$. So if $l$ is the combination of the $u_i$ with $l(y_i)=\gf(y_i)$, then $\gf-l$ is $0$ exactly at the vectors in $W$. $W$ contains the corners of at most one member: if it contains those of one, $d=3$ and $W$ is their span, and the form of this member is $0$ on $W$ but positive at all other vectors. So $\gf-l\ne0$ at some corner of almost every member. This is all that is used of ``generic''.

\subsubsection*{Sizes}
A \emph{base form} is a combination of $u_1,\dots,u_d$ with coefficients in $\K$. Let $h=\gf-l$ with a finite base form $l$.

\begin{lemma}\label{lem:sizes}
For almost all members of $M$ the two largest of $|h(a)|,|h(b)|,|h(x)|$ have the same size. There are countably many $D_1,D_2,\dots$ (depending on $h$) such that for almost all members with $h\ne0$ at some corner the largest is $\sim D_i$ for some $i$.
\end{lemma}
\begin{proof}
Suppose that for a dense set $M_1$ of members one corner $y$, always of the same group, has $|h(y)|\gg|h(z)|,|h(z')|$ for the two others; on a dense part $|h(z)|\ge|h(z')|$ with $z$ always of the same group. For given $y$ let $Z_y$ be the set of the $z$ of the members of $M_1$ at $y$. For almost every $y$ the set $Z_y$ is null, or for almost all $z\in Z_y$ the set $\{z''\in Z_y:|h(z'')|\ge|h(z)|\}$ is not null. So for almost all members of $M_1$ some element of a sequence $z_1,z_2,\dots$ of independent random vectors of that group lies in this set. Then $D'=\max(|h(z_k)|,\tau)$, with $\tau>0$ infinitely small compared with all $|h(y)|\ne0$, satisfies $|h(z)|,|h(z')|\le D'\ll|h(y)|$. So we may fix $k$ and $D'$ for a dense part. Say $h(y)>0$ (otherwise take $-h$).
If $y=x$, let $q$ be a rational combination of the $u_i$ that is positive at $\ub(a)$ and $\ub(b)$, so also at $\ub(x)$. For a large rational $r$ the form $h-rD'q$ is negative at $a,b$ and positive at $x$, against \Cut{}.
If $y=a$, let $q$ be a rational combination with $q(\ub(b))<0<q(\ub(x))$, and $v=h-rD'q$ with $r$ large. Then $v(b)>0$, $v(x)<0$, and $v(a)>0$ since $D'\ll h(a)$, against \Cut{}. The case $y=b$ is the same. There are only countably many $r$, $q$ and groups.

For the second statement let $y,z$ be the two corners with the largest sizes. For fixed $y$ the set of the $z$ with $|h(z)|\sim|h(y)|$ must be non-null, up to a null set of members. So $|h(z)|$ lies in one of the countably many size classes that are not null for the group of $z$.
\end{proof}
So, if $l_1$ is a base form, $D>0$ and $h_1=\gf-l_1$, then for almost all members:
\begin{equation}\label{eq:two}
\text{if $h_1\ll D$ at two corners, then $h_1\ll D$ at the third.}
\end{equation}

\subsubsection*{Flats}
A \emph{flat} is a set $N=\{y:|\gf(y)-l(y)|\ll D\}$ of vectors, $l$ a finite base form, $D>0$ in $\K$. Let $A_N,B_N,X_N$ be its vectors in the three groups. The set of all vectors of $M$ is a flat ($l=0$, $D=1$), since $\gf$ is infinitesimal there. A member is \emph{in $N$} if its three corners are; by \eqref{eq:two} two corners are enough, almost always. For a dense set $M_1$ of members let $\nu(N)$ be the share of the members of $M_1$ that are in $N$.

\begin{lemma}\label{lem:flat1}
If the set of members in both of two flats $N_1,N_2$ is not null, one of the two (the one with the smaller $D$, up to finite factors) is contained in the other.
\end{lemma}
\begin{proof}
By (B2) the common vectors contain $d$ vectors with independent $\ub$ (for $d=2$ the corners $a,b$ of one member). At them $l_1-l_2\ll\max(D_1,D_2)$, so all coefficients of $l_1-l_2$ are $\ll\max(D_1,D_2)$.
\end{proof}

\begin{lemma}\label{lem:flat2}
Let $h=\gf-l$ and $D>0$. The members with $|h|=O(D)$ at all corners are covered, up to a null set, by countably many flats $N(D,r)=\{y:|h(y)-D\,r(u(y))|\ll D\}$, $r$ real linear forms on $\R^d$, each of them not null. For different $r$ these flats have no common members, up to null sets. A member whose largest $|h(y)|$ is $\sim D$ is not in $N(D,0)$.
\end{lemma}
\begin{proof}
On a dense set of such members (B3) gives a $d$-dimensional subspace of $\R^{d+1}$. It is the graph of a real linear form $r$ on $\R^d$, since otherwise all $\ub(y)$ would lie in one $(d-1)$-dimensional subspace, against (B2). Exhaust. For the second statement use Lemma~\ref{lem:flat1}: same $D$, and the base forms differ by $D(r-r')$.
\end{proof}

\begin{lemma}[small flats]\label{lem:small}
Let $M_1\subset M$ be dense and $\nu=\nu_{M_1}$. For every real $\eps>0$ almost all members of $M_1$ lie in a flat $N$ with $0<\nu(N)\le\eps$.
\end{lemma}
\begin{proof}
Let $m$ be the essential infimum, over all non-null flats $N$, of the functions that are $\nu(N)$ on the members in $N$ and $\infty$ elsewhere; $m\le1$, as all of $M$ is a flat. A countable family $\Sigma$ of flats attains it, and $m\le\nu(N)$ almost everywhere on each flat $N$. Suppose that $\{m\ge\eps'\}$ is not null for some $\eps'>0$. By Lemma~\ref{lem:flat1} the flats of $\Sigma$ of mass at least $\eps'$ form a tree in which antichains have at most $1/\eps'$ elements; so it has at most $1/\eps'$ branches. Hence there are one branch $\mathcal C$ and a non-null set $E'\subset\{m\ge\eps'\}$ such that for $g\in E'$ the flats of $\Sigma$ that contain $g$ are an upper section of $\mathcal C$. Let $Y_g$ be their intersection, $\nu(Y_g)=m(g)$.

\emph{Sample.} One random member $g_1$ of $E'$ (if $d=2$) or two, $g_1,g_2$ (if $d=3$), contain almost surely $d$ corners $y_1,\dots,y_d$ with independent $\ub$; for $d=3$ take $a,b$ of $g_1$ and, by (B2), a corner of $g_2$ outside their span. Let $l$ be the base form with $l(y_i)=\gf(y_i)$; it is finite. Put $h=\gf-l$; it is $0$ at all corners of at most one member.

\emph{Case 1: $m=m_0$ on a non-null part $Y_0$ of $E'$.} Then $Y_g=Y$ up to null sets for $g\in Y_0$. A flat $N$ that meets $Y_0$ in positive mass has $\nu(N)\ge m_0$, is comparable with each element of the chain, and so contains almost all of $Y_0$: if it contains an element of the chain, it contains $Y$; otherwise it lies in $Y$ and has the same mass. Take the sample in $Y_0$. By Lemma~\ref{lem:sizes} for some $D$ a non-null part of $Y_0$ has largest $|h|\sim D$; by Lemma~\ref{lem:flat2} some $N'=N(D,r)$, $r\ne0$, meets $Y_0$ in positive mass, so it contains almost all of $Y_0$. Take a second, independent sample in $Y_0$ and its $N''=N(D'',r'')$ for the second form $h''$. Almost surely the first sample lies in $N''$ and the second in $N'$. (By (B2), $D$ up to finite factors and then $N(D,r)$ are determined by the sample; so they can be chosen in a measurable way, for example with $D$ a median of the largest $|h|$ on $Y_0$.) By symmetry $D''=O(D)$ has probability at least $\frac12$. Then $N''\subset N'$ by Lemma~\ref{lem:flat1}, so the first sample lies in $N'$. As $h(y_i)=0$, we get $r(\ub(y_i))=0$ for $i=1,\dots,d$, so $r=0$. Contradiction.

\emph{Case 2: the law of $m$ on $E'$ has no atoms.} Take the sample and one more random member $g$ of $E'$. With positive probability $m(g)$ is larger than $m$ at the members of the sample. Then some $N\in\mathcal C$ contains the sample and not $g$: take one for the member of the sample with the larger $m$; by the chain it contains the other one. All flats of $\Sigma$ that contain $g$ contain $N$. Let $N=\{|\gf-l_N|\ll D_N\}$. As $l_N-l\ll D_N$ at $y_1,\dots,y_d$, also $N=\{|h|\ll D_N\}$. As $g$ is not in $N$, by Lemma~\ref{lem:sizes} its largest $|h|$ is $\sim D$ for one of countably many $D$, and $D$ is not $\ll D_N$. By Lemma~\ref{lem:flat2} $g$ lies almost surely in a non-null $N'=N(D,r)$, $r\ne0$; so $m(g)\le\nu(N')$. $N'$ and $N(D,0)\supset N$ have no common members, up to null sets. $N'$ has, almost surely, a non-null set of members in common with every flat of $\Sigma$ that contains $g$, and contains none of them, as they contain $N$. So it lies in all of them, so in $Y_g$, and $\nu(N')\le\nu(Y_g)-\nu(N)<m(g)$. Contradiction.
\end{proof}
So for every flat $N$, every finite list of flats in $N$ without common members and every $\eps>0$, the list can be completed by finitely many flats in $N$, again without common members, to a list that has share at least $1-\eps$ of $N$. (Take finitely many flats in $N$ that together hold share at least $1-\eps$ and have mass smaller than all the given ones. One that has common members with a given flat lies in it, by Lemma~\ref{lem:flat1}; leave it out. Of the others keep the maximal ones.)

\subsubsection*{The groups in the base}
Shrink $M$, keeping it dense, such that each group $Y\in\{A,B,X\}$ has one of the following types for the law of $\ub(y)$ under the marginal $\nu^y$. If $d=2$: \emph{free} (no atoms) or \emph{constant}. If $d=3$: \emph{free} (no $2$-dimensional subspace has positive mass), or \emph{linear} ($\ub(y)$ lies in a fixed $2$-dimensional subspace $L_Y$, no atoms), or \emph{constant}. The types stay the same on dense subsets.

\begin{lemma}\label{lem:types}
\begin{enumerate}
\item[(i)] Let $d=3$. Two linear groups have $L_Y\ne L_Z$. If $Y$ is constant with value $\alpha$ and $Z$ is linear, then $\alpha\notin L_Z$. At most one group is constant.
\item[(ii)] Let $d=2$. The constants of different groups are not parallel.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By (B1) the three $\ub$ of a member span a $2$-dimensional subspace, and any two of them already do. If $L_Y=L_Z$, or $\alpha\in L_Z$, or two groups are constant, then almost all members have their $\ub$ in one fixed $2$-dimensional subspace, against (B2). (ii) is (B1).
\end{proof}

\begin{lemma}[boxes are disjoint]\label{lem:boxes}
Let $N_1,N_2$ be non-null flats without common members, up to null sets. For any two groups, say $A,B$, the set $(A_{N_1}\cap A_{N_2})\times(B_{N_1}\cap B_{N_2})$ is null for $\nu^a\times\nu^b$.
\end{lemma}
\begin{proof}
Let $D=\max(D_1,D_2)$ and $E$ the largest coefficient of $l_1-l_2$ in absolute value. If $E\ll D$, one flat would contain the other. So $E$ is not $\ll D$, and $r=\st((l_1-l_2)/E)$ is a real form, $r\ne0$, with $r(\ub(y))=0$ for all $y\in N_1\cap N_2$. If neither $A_{N_1}\cap A_{N_2}$ nor $B_{N_1}\cap B_{N_2}$ is null, then $A$ and $B$ are not free. If $d=2$, the constants of $A$ and $B$ lie on one line through $0$, against Lemma~\ref{lem:types}. If $d=3$, $\ker r$ contains $L_A$ or the constant of $A$, and $L_B$ or the constant of $B$. So $L_A=L_B$, or the constant of one lies in the $L$ of the other, or both are constant, against Lemma~\ref{lem:types}.
\end{proof}

\subsubsection*{Relative entropy}
For a non-null set $N$ of members let $\nu_N$ have the marginals $\nu_N^a,\nu_N^b,\nu_N^x$, and $I_N(a,b)=\KL(\nu_N^{ab}\,\|\,\nu_N^a\times\nu_N^b)$, in the same way $I_N(a,x)$ and $I_N(b,x)$. They are finite, since $\nu_N$ has a bounded density with respect to $\mu_A\times\mu_B$, $\mu_A\times\mu_X$ and $\mu_B\times\mu_X$. ($\nu_N^a\times\nu_N^b$ is the measure with density $\rho_a(a)\rho_b(b)$ with respect to the Loeb measure of $A\times B$.) Let $J(N)$ be their sum.

\begin{lemma}\label{lem:gain}
Let $N$ be a flat, or all of $M$, and $N_1,\dots,N_k$ non-null flats in $N$ without common members. Write $\nu_j=\nu_N(N_j)$, $a_j=\nu_N^a(A_{N_j})$, and $b_j$, $x_j$ in the same way. Then
\[
I_N(a,b)-\sum_j\nu_jI_{N_j}(a,b)\ \ge\ \KL\bigl((\nu_1,\dots,\nu_k,\text{rest})\,\|\,(a_1b_1,\dots,a_kb_k,\text{rest})\bigr)+R\ \ge\ 0,
\]
where $R=\sum_j\nu_j\bigl(\KL(\nu_{N_j}^a\|\,\nu_N^a|_{A_{N_j}})+\KL(\nu_{N_j}^b\|\,\nu_N^b|_{B_{N_j}})\bigr)$ with normalised restrictions. The same holds for the pairs $(a,x)$ and $(b,x)$.
\end{lemma}
\begin{proof}
The boxes $R_j=A_{N_j}\times B_{N_j}$ are disjoint for $\nu_N^a\times\nu_N^b$ by Lemma~\ref{lem:boxes}, and $\nu_N(R_j)=\nu_j$ by \eqref{eq:two}. Use the chain rule for the partition of $A\times B$ into the $R_j$ and the rest, and $\KL(\nu_{N_j}\|P\times Q)=I_{N_j}+\KL(\nu_{N_j}^a\|P)+\KL(\nu_{N_j}^b\|Q)$; leave out the term of the rest, which is $\ge0$.
\end{proof}

\begin{corollary}\label{cor:indep}
For every $\kappa>0$ there is a non-null flat $N$, or $N=M$, such that for every finite list $N_1,\dots,N_k$ of non-null flats in $N$ without common members
\begin{equation}\label{eq:star}
\sum_j|\nu_j-a_jb_j|\le\kappa,\qquad\sum_j|\nu_j-a_jx_j|\le\kappa,\qquad\sum_j|\nu_j-b_jx_j|\le\kappa .
\end{equation}
\end{corollary}
\begin{proof}
For a flat $N$ let $g(N)$ be the supremum, over all finite lists in $N$, of the lower bounds of Lemma~\ref{lem:gain} summed over the three pairs. This lower bound does not decrease when a list is completed. Start with the list $\{M\}$. In step $t+1$ choose for each flat $N$ of the list a finite list in $N$ with share at least $1-2^{-t-10}$ for which the gain $J(N)-\sum\nu_jJ(N_j)$ is at least $\frac12\min(g(N),1)$. The weighted sum of the $J$ is $\ge0$ and finite at the start. So the total gain is finite, and at some step the weighted mean of $\min(g(N),1)$ is as small as we like, while the flats of the list hold at least $0.9$ of $M$. So some $N$ has $g(N)\le\kappa^2/2$. Use Pinsker's inequality.
\end{proof}

\subsubsection*{Two sizes only}
\begin{lemma}\label{lem:quarter}
For every $\eps>0$ there is $\kappa>0$ such that, if $N$ satisfies \eqref{eq:star}, every flat $N'\subset N$ has $\nu_N(N')\le\frac14+\eps$ or $\nu_N(N')\ge1-\eps$.
\end{lemma}
\begin{proof}
Let $y=\nu_N(N')$ and let $a',b',x'$ be the shares of the members with $a$, $b$, $x$ in $N'$. Almost no member has exactly two corners in $N'$. So the share of the members with no corner in $N'$ is $1-(a'+b'+x'-2y)\ge0$. If $y\ge\frac1{16}$, then $a',b',x'\ge\frac1{16}$, and by \eqref{eq:star} $|a'-b'|,|a'-x'|,|b'-x'|\le32\kappa$. So all three are $s+O(\kappa^{1/2})$ with $s=y^{1/2}$, and $(1-s)(1-2s)=1-3s+2s^2\ge-O(\kappa^{1/2})$. So $s\le\frac12+$ small or $s\ge1-$ small.
\end{proof}

Fix a small absolute $\eps$, for example $\eps=10^{-6}$, then $\kappa\le\eps$ as in Lemma~\ref{lem:quarter}, and $N$ with \eqref{eq:star}.

\begin{lemma}[one real scale]\label{lem:onescale}
There are a base form $l$, $h=\gf-l$, some $D>0$ in $\K$ and finitely many real linear forms $r$ such that the flats $N_r=N(D,r)\cap N$ have $\nu_N(N_r)\le\frac14+\eps$ and together $\nu_N$-mass at least $1-3\eps$.
\end{lemma}
\begin{proof}
Let $M_0$ be the infimum of the masses of the flats in $N$ of mass at least $1-\eps$; $N$ itself is one. They are pairwise nested by Lemma~\ref{lem:flat1}. Take countably many with masses tending to $M_0$, and let $N^*$ be their intersection, of mass $M_0\ge1-\eps$. Every flat in $N$ of mass at least $1-\eps$ contains almost all of $N^*$. Take the sample of Lemma~\ref{lem:small} in $N^*$, and its $h$.

\emph{Claim: almost surely no $N(D,r)$ with $r\ne0$ has mass at least $1-\eps$.} Otherwise this happens with positive probability; such an $N'=N(D,r)$ contains almost all of $N^*$. A second independent sample in this event gives $N''$, and the argument of Case 1 of Lemma~\ref{lem:small} gives $r=0$, a contradiction.

By Lemma~\ref{lem:sizes} almost all members of $N^*$ have largest $|h|\sim D_i$ for one of countably many $D_i$. If $N(D_i,0)$ has mass at least $1-\eps$, it contains almost all of $N^*$, so almost no member of $N^*$ has largest $|h|\sim D_i$. So almost all members of $N^*$ have a $D_i$ with $\nu_N(N(D_i,0))\le\frac14+\eps$, by Lemma~\ref{lem:quarter}. Finitely many such $D_i$ hold mass at least $1-2\eps$; let $D$ be the largest of them. The members with all $|h|=O(D)$ are covered by the $N(D,r)$, by Lemma~\ref{lem:flat2}, and all of these have mass at most $\frac14+\eps$, by the claim and Lemma~\ref{lem:quarter} for $r\ne0$. Finitely many of them hold at least $1-3\eps$. (Each $N(D,r)$ lies in $N$, or has no common members with $N$, or contains $N$; the last is impossible for flats of mass at most $\frac14+\eps$, and in the claim it would give $\nu_N$-mass $1$, which the claim covers.)
\end{proof}

\subsubsection*{The contradiction}
Write $a_r,b_r,x_r,\nu_r$ for the shares of $N_r$. For $y\in N_r$ we have $\st(h(y)/D)=r(\ub(y))$. So
\begin{equation}\label{eq:rr}
\text{if $y$ is in $N_r$ and in $N_{r'}$, then $(r-r')(\ub(y))=0$.}
\end{equation}

\emph{No group is free.} If $A$ is free, $A_{N_r}\cap A_{N_{r'}}$ is null for $r\ne r'$ by \eqref{eq:rr}, so $\sum a_r\le1$. Also $\sum a_rb_r\ge1-3\eps-\kappa$ and $\sum a_rx_r\ge1-3\eps-\kappa$. So $\sum a_r\bigl((1-b_r)+(1-x_r)\bigr)\le8\eps$ and $\sum a_r\ge1-4\eps$. Hence some $r$ has $b_r,x_r\ge1-20\eps$, and $\nu_r\ge b_rx_r-\kappa>\frac12$. Contradiction. The same for $B$ and $X$.

\emph{Labels.} For a group $Y$ let $V_Y$ be $L_Y$ if $Y$ is linear, or the line spanned by its constant. By \eqref{eq:rr}, and since a linear group has no atoms, the restriction $r|_{V_Y}$ is the same for all $r$ with $y\in N_r$, for almost all $y$. So $F_Y(y):=r|_{V_Y}$ is a function of $y$, with an extra value $*$ if $y$ is in no $N_r$. Under $\nu_N$ a member has one $r$ (with probability at least $1-3\eps$), and its three labels $F_A(a),F_B(b),F_X(x)$ are the restrictions of this $r$.

\emph{Independence.} For sets $U,W$ of labels without $*$, $\nu_N(F_A\in U,F_B\in W)$ is, up to $3\eps$, the sum of $\nu_r$ over the $r$ with labels in $U$ and $W$; up to $\kappa$ this is the sum of $a_rb_r$ over these $r$; and up to $3\eps+\kappa$ this is the product measure of $\{F_A\in U\}\times\{F_B\in W\}$, because the boxes of the $N_r$ are disjoint, hold at least $1-3\eps-\kappa$ of $\nu_N^a\times\nu_N^b$, and on the box of $r$ the labels are those of $r$. So
\begin{equation}\label{eq:ind}
\bigl|\nu_N(F_A\in U,F_B\in W)-\nu_N(F_A\in U)\,\nu_N(F_B\in W)\bigr|\le10\eps,
\end{equation}
and the same for $(A,X)$ and $(B,X)$. Consequently
\begin{equation}\label{eq:const}
\parbox{0.8\textwidth}{a function of $r$ that is a function of $F_A$ and also a function of $F_B$ takes one value with probability at least $1-100\eps$, and the same for the other pairs of groups,}
\end{equation}
because every set of values has a probability $P$ with $P(1-P)\le20\eps$.

\emph{$d=3$, all three groups linear.} The restriction of $r$ to each of the lines $V_A\cap V_B$, $V_A\cap V_X$, $V_B\cap V_X$ is constant with probability at least $1-100\eps$, by \eqref{eq:const}. If the three lines span $\R^3$, one $r$ has probability at least $1-400\eps$, against $\nu_r\le\frac14+\eps$. If not, the three different planes $L_A,L_B,L_X$ meet in one common line; let $o$ span it.

\emph{$d=3$, one group constant,} say $Y$ with value $\alpha$. The two others, $Z$ and $Z'$, are linear. Let $o$ span $L_Z\cap L_{Z'}$. Then $r(o)$ is constant with probability at least $1-100\eps$, and $\alpha\notin L_Z\cup L_{Z'}$, so $\alpha$ is not parallel to $o$.

\emph{Reduction to numbers.} In both cases with $d=3$ let $c_0$ be the value of $r(o)$ of probability at least $1-100\eps$, $r_1$ a real form with $r_1(o)=c_0$, and $r'=r-r_1$. For these $r$, $r'$ is a form on $\R^3/\R o\cong\R^2$. The image of $\ub(a)$ there lies on the line that is the image of $V_A$, and is not $0$. Shrink $M$ at the beginning such that it always lies on the same side of $0$, on a ray $\R_{>0}e_a$; the same for $e_b$, $e_x$. The vectors $e_a,e_b$ are independent, and by (B1) $e_x$ is a positive combination of them. Scale: $e_x=e_a'+e_b'$ with $e_a'\in\R_{>0}e_a$, $e_b'\in\R_{>0}e_b$. If $d=2$, all groups are constant; let $o=0$, $r'=r$, $e_a=\ub(a)$ and so on. In all cases put
\[
\mathrm{II}=r'(e_a'),\qquad\mathrm{JJ}=r'(e_b'),\qquad\mathrm{SS}=r'(e_x)=\mathrm{II}+\mathrm{JJ}.
\]
$\mathrm{II}$ is a function of $F_A$, $\mathrm{JJ}$ of $F_B$, $\mathrm{SS}$ of $F_X$, and $r'$, so $r$, is determined by $(\mathrm{II},\mathrm{JJ})$. By \eqref{eq:ind} $\mathrm{II},\mathrm{JJ},\mathrm{SS}$ are pairwise independent up to $20\eps$, if they get a dummy value where they are not defined; $\mathrm{SS}=\mathrm{II}+\mathrm{JJ}$ fails with probability at most $110\eps$. ``Small'' below means $O(\eps)$.

\emph{No large atom.} Suppose $P(\mathrm{II}=i)\ge0.9$. For a set $U$ of numbers let $P=P(\mathrm{JJ}\in U)$. Then
\[
P-0.1-\text{small}\ \le\ P(\mathrm{JJ}\in U,\ \mathrm{SS}\in U+i)\ \le\ P\,(P+0.1)+\text{small}.
\]
So $P^2-0.9P+0.1\ge-$small, and $P\le0.14$ or $P\ge0.75$. So $\mathrm{JJ}$ has an atom of mass at least $0.75$, since otherwise all atoms have mass at most $0.14$ and some union of atoms has mass between $0.14$ and $0.75$. So $(\mathrm{II},\mathrm{JJ})$ has an atom of mass at least $0.6$: one $r$ with $\nu_r\ge0.6-$small. Contradiction. The same for $\mathrm{JJ}$.

\emph{End.} So there are real $t_1,t_2$ with $p:=P(\mathrm{II}>t_1)$ and $q:=P(\mathrm{JJ}>t_2)$ in $[0.05,0.95]$. Let $R=P(\mathrm{SS}>t_1+t_2)$. If $\mathrm{II}>t_1$ and $\mathrm{JJ}>t_2$, then $\mathrm{SS}>t_1+t_2$; if $\mathrm{II}\le t_1$ and $\mathrm{JJ}\le t_2$, then $\mathrm{SS}\le t_1+t_2$. So, up to small errors, $pR=P(\mathrm{II}>t_1,\mathrm{SS}>t_1+t_2)\ge P(\mathrm{II}>t_1,\mathrm{JJ}>t_2)=pq$, so $R\ge q$, and in the same way $R\ge p$. And $(1-p)(1-R)\ge(1-p)(1-q)$ gives $R\le q$, and in the same way $R\le p$. So $p=q=R$ up to small errors. But
\[
R=P(\mathrm{II}>t_1,\mathrm{SS}>t_1+t_2)+P(\mathrm{JJ}>t_2,\mathrm{SS}>t_1+t_2)-P(\mathrm{II}>t_1,\mathrm{JJ}>t_2)=pR+qR-pq,
\]
so $p=p^2$ up to small errors, against $0.05\le p\le0.95$. This proves Proposition~\ref{prop:s2}. \qed

\subsection{Step 3: scales infinitely far apart}\label{app:s3}

\subsubsection*{General position and language}
Suppose that Theorem~\ref{thm:26} is false. Members survive small movements of the vectors. So we may move $p,q,w$ ($a_2,b_1,c_1,c_2$ stay, so we stay in setting S) and assume that no non-trivial polynomial relation of bounded degree, with coefficients made from the $a_2,b_1,c_1,c_2$, holds between the coordinates of boundedly many of the $p$'s, $q$'s and $w$'s. For example, any three $b$'s and one $a$ are independent.

Take an ultraproduct as in Section~\ref{app:s2}, over infinitely many $n$ with families of at least $cn^2$ members. We write $y\approx z$ if $y/z$ is infinitely near $1$. Let $N_x$ be the set of members at $x$, also seen as a set of $a$'s or of $b$'s; $N_a$, $N_b$ in the same way. \emph{Samples} are countably many independent random points of $A$, $B$, $X$, or of given parts of positive measure. Let $\La$ be the countable field generated by $\mathbb Q$, the values of the given forms and of $z_1,z_2$ at the samples, and finitely many constants fixed before. New samples may be taken after constants are fixed. Statements ``for given $x$'' and the like are by Fubini. We use:

\Cut{}\quad For a form $v$ with coefficients in $\La$, for almost all members: $v(a),v(b)>0$ implies $v(x)\ge0$, and $v(a),v(b)<0$ implies $v(x)\le0$.

\Seg{}\quad Let $\varphi\colon Y\to\K_{>0}$, and let $Y_0$ be the set of the $y$ whose own size class $\{y'':\varphi(y'')\sim\varphi(y)\}$ is null. Then for given $R$ almost every $y\in Y_0$ with $\varphi(y)\gg R$ has a sample $y''$ with $R\ll\varphi(y'')\ll\varphi(y)$, and almost every $y\in Y_0$ with $\varphi(y)\ll R$ has one with $\varphi(y)\ll\varphi(y'')\ll R$.\\
{}[Let $S$ be the set of the $y\in Y_0$ with $\varphi(y)\gg R$ for which $\{y'':R\ll\varphi(y'')\ll\varphi(y)\}$ is null. Of two independent random points of $S$ almost surely one, say $y''$, has $\varphi(y'')\ll\varphi(y)$, so it lies in the null set of the other. So $S$ is null. The second half is the same.]

\emph{Trees.} Let $\varphi\colon Y\to\K$ be internal and injective, $Y=A$ or $B$. Let $\mathrm{Bl}(y,y')$ be the ball $\{|\varphi-\varphi(y)|=O(|\varphi(y)-\varphi(y')|)\}$ around the two points, of \emph{size} $|\varphi(y)-\varphi(y')|$. Its \emph{branches} are the classes of points whose values differ by $\ll$ the size. A ball is \emph{essential} if it is not null and still not null after any one branch is removed.

\begin{lemma}\label{lem:trees}
\begin{enumerate}
\item[(a)] There are only countably many essential balls.
\item[(b)] Almost all pairs $y,y'$ with an essential ball are \emph{wide}: the size of the ball is $\sim$ one of countably many $D\in\La$, and for every real $\theta>0$ there are samples within $\theta|\varphi(y)-\varphi(y')|$ of $\varphi(y)$ on both sides, and the same for $y'$.
\item[(c)] For almost all other pairs exactly one of the two points, the \emph{outer} one, say $y$, lies outside the only non-null branch $C$ of the ball. The rest of the ball is null, and the \emph{inner} one $y'$ lies in $C$. We call $y$ \emph{hanging}; its ball and $C=C(y)$ do not depend on $y'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\eps_0>0$ be real and consider the balls that have mass at least $\eps_0$ outside their largest branch. Two of them are nested or disjoint. If one lies strictly inside another, it lies in one branch of that one, which has mass at least $\eps_0$ outside this branch. So there are at most $2/\eps_0$ of them, by induction.
(b) Fix one essential ball of size $D$ and a real $\theta$, and cut $\{|\varphi-c|\le mD\}$ into finitely many intervals of length $\theta D/2$. The points of an interval that have only a null set of points of this interval to their right (or left) form a null set.
(c) For fixed $y$ the $y'$ with null $\mathrm{Bl}(y,y')$ form a null set: of two random points of this set one lies in the null ball of the other. So the ball is not null; if it is not essential, it has exactly one branch $C$ with null complement in the ball, and $C$ is not null. The points $y,y'$ are in different branches, so at least one is outside $C$. If $y$ is outside $C$, then a ball around $y$ that is strictly smaller lies in the branch of $y$ and is null; a strictly larger ball that is not essential has the first ball inside its main branch, which then contains $y$. So for a given $y$ this ball is unique. If both points were outside $C$, then $y'$ would lie in a null set that depends only on $y$.
\end{proof}
We say ``$0\in C(y)$'' if $|\varphi(y'')|\ll$ the size of the ball for one, so for every, $y''\in C(y)$. Then $|\varphi(y)|\sim$ the size, and the size class $\{|\varphi|\sim|\varphi(y)|\}$ is null.

\subsubsection*{Normal form}
\begin{lemma}\label{lem:nf}
After linear maps of the first two coordinates, multiplication of vectors by positive numbers, possibly changes of sign of $z_2$ and of the vectors of one group, exchanges of the names of the groups, and passing to parts of $A,B,X$ there is a dense set $\mathcal F$ of members with the following properties.

\textup{(N)}\quad $a=(1,a_2,p)$, $b=(b_1,1,q)$, $x=(1,t,w)$; $|a_2|\le\tau$, $|b_1|\le\epsilon$ and $\tau\ll t\ll1/\epsilon$ with $\tau,\epsilon\in\La$, so $\tau\epsilon\ll1$; all size classes $\{x:t\sim D\}$ are null; \Cut{} holds; the vectors are in general position as above; and the members are still determined by any two of their corners.
\end{lemma}
From here on only (N) and the triangle removal lemma are used.
\begin{proof}
By the proof of Lemma~\ref{lem:P}(3) all $(z_1,z_2)$-parts lie in one open half-plane, every $a$ before every $x$ and every $x$ before every $b$. After a linear map $z_1>0$ on all vectors. Scale all to $z_1=1$: $a=(1,s_a)$, $x=(1,t_x)$, $b=(1,s_b)$ in the first two coordinates, with $s_a<t_x<s_b$ for \emph{all} $a,x,b$. Replace $z_2$ by $z_2-\min_xt_x\cdot z_1$. Now $\alpha:=-s_a>0$, $t\ge0$, $s_b>0$. Let $\Delta:=t-s_a=t+\alpha$.

For a dense part of the members $\Delta=O(s_b-t)$, or for a dense part $s_b-t=O(\Delta)$. In the second case replace $z_2$ by $-z_2$ and exchange the names of $A$ and $B$ (\Cut{} and Proposition~\ref{prop:s2} are symmetric in $a$ and $b$), and move the origin of $z_2$ again. So let $\Delta=O(s_b-t)$ on a dense set.

\emph{All size classes of $\Delta$ on these members are null.} If $\Delta\sim D$ on a dense part, take the picture $(z_1,\,z_2/D,\,\text{tiny multiples of the other coordinates})$, so tiny that they become infinitesimal after scaling to length $1$. The directions are, up to infinitesimals, $(1,-\st(\alpha/D))$ for $a$, $(1,\st(t/D))$ for $x$, where $\alpha/D$ and $t/D$ are finite with a sum that is not infinitesimal, and $(1,\st(s_b/D))$ or $(0,1)$ for $b$, where $(s_b-t)/D$ is not infinitesimal. So the three angles are bounded away from $0$ and $\pi$ on a dense part, against Proposition~\ref{prop:s2}.

\emph{$s_b\gg\Delta$ for almost all these members.} We have $s_b\ge s_b-t\ge\mathrm{const}\cdot\Delta$. If $s_b\sim\Delta$ on a dense part, then $s_b\sim t$ or $s_b\sim\alpha$ on a dense part. In the first case, for a non-null set of $b$ the set $\{x:t\sim s_b\}$ is not null. As $t$ has only countably many non-null size classes, for one $D$ the members with $t\sim s_b\sim D$, so $\Delta\sim D$, are dense, a contradiction. The same for $\alpha$. In the same way $\alpha\sim t$ holds only on a null set. So a dense part has $\alpha\ll t\ll s_b$ (case X), or a dense part has $t\ll\alpha\ll s_b$ (case A).

Multiply $b$ by $b_1:=1/s_b>0$: $b=(b_1,1,q)$.
\emph{Case X:} $a=(1,a_2,p)$ with $a_2=-\alpha$ and $|a_2|\ll t\ll1/b_1$. As $\Delta\sim t$, for each $D$ the members with $t\sim D$ are null. So the hubs in the countably many non-null size classes of $t$ have null $N_x$, and we delete them.
\emph{Case A:} put $a'=(1,-t,w)$, $x'=(1,\alpha,p)$, $b'=(-b_1,1,-q)$; that is, $z_2\mapsto-z_2$ for all vectors, $b$ multiplied by $-1$, and the names of $A$ and $X$ exchanged. \Cut{} holds for $(a',b',x')$: if $v(a'),v(b')>0$ and $v(x')<0$, let $\bar v(z_1,z_2,z')=v(z_1,-z_2,z')$; then $\bar v(x)>0$, $\bar v(b)<0$, $\bar v(a)<0$, which \Cut{} forbids up to null sets. The other half is similar. Now $|a_2'|=t\ll t'=\alpha\ll1/|b_1'|$, and the size classes of $t'$ are treated as in case X.

In both cases $|a_2|\ll t\ll1/|b_1|$. By \Seg{} for $t$: for given $a$ almost all $x\in N_a$ have a sample $t_j$ with $|a_2|\le t_j\ll t$, and for given $b$ almost all $x\in N_b$ have a sample $t_i$ with $t\ll t_i\le1/|b_1|$. One pair of samples $\tau=t_j$, $\epsilon=1/t_i$ serves a dense part. Restrict $A$ to $|a_2|\le\tau$, $B$ to $|b_1|\le\epsilon$, and, using \Seg{} once more, $X$ to the $t$ between two samples $\tau'\gg\tau$ and $t''\ll1/\epsilon$.
\end{proof}
The form (N) is symmetric under $a\leftrightarrow b$, $z_1\leftrightarrow z_2$, $t\leftrightarrow1/t$, $\tau\leftrightarrow\epsilon$ ($x$ is multiplied by $1/t$). ``By symmetry'' refers to this.

\subsubsection*{The plane of cuts}
Let $e$ be a generic form: a combination of the coordinates $3$ to $5$ with coefficients independent of everything else, or a form made from samples that is moved infinitely little. For $Q=(k,l)\in\K^2$ put
\[
a[Q]=e(a)-l-ka_2,\qquad b[Q]=e(b)-k-lb_1,\qquad x[Q]=e(x)-l-kt;
\]
these are the values of the form $e-lz_1-kz_2$. Let $P(a,b)$ be the point $Q$ with $a[Q]=b[Q]=0$. In a step $(\Delta k,\Delta l)$ from $Q$ to $Q'$, $a[Q']=a[Q]-\Delta l-\Delta k\,a_2$ and $b[Q']=b[Q]-\Delta k-\Delta l\,b_1$. A \emph{point of $\La$} is one with both coordinates in $\La$. Let $\mathcal T^A_Q$, $\mathcal T^B_Q$ be the trees of $a\mapsto a[Q]$ and $b\mapsto b[Q]$; these maps are injective by general position, for the countably many $Q$ used. \Cut{} at a point $Q$ of $\La$ says: $a[Q],b[Q]>0$ implies $x[Q]\ge0$, and both $<0$ implies $x[Q]\le0$.

A point $Q$ of $\La$ is \emph{good} for two members $(a,b)$, $(a',b')$ at one hub if
(i) $a[Q],a'[Q]=O(a[Q]-a'[Q])$ and $b[Q],b'[Q]=O(b[Q]-b'[Q])$; and
(ii) if the pair $a,a'$ is not wide in $\mathcal T^A_Q$, then $0\in C(\text{outer one})$; the same for $b,b'$ in $\mathcal T^B_Q$.

\begin{lemma}\label{lem:good}
Almost all pairs of members at one hub have a good point, among countably many points of $\La$.
\end{lemma}
\begin{proof}
The law of $(a,b,b')$ has a density with respect to the product measure, since $(a,x)$ is random in $\mathcal F$ and $b'$ random in $N_x$; the same for $(a,a',b')$. Let $\kappa_a(b)$ be the $k$-coordinate of $P(a,b)$ and $\lambda_b(a)$ the $l$-coordinate. Put $S=P(a,b')$, $D=|\kappa_a(b)-\kappa_a(b')|$, $R=|\lambda_{b'}(a)-\lambda_{b'}(a')|$. For given $a,b'$ the $b''$ whose ball around $b'$ (for $\kappa_a$) of radius $|\kappa_a(b'')-\kappa_a(b')|$ is null form a null set. So there is a sample $b_j$ with $|\kappa_a(b_j)-\kappa_a(b')|\le D$, and in the same way a sample $a_i$ with $|\lambda_{b'}(a_i)-\lambda_{b'}(a)|\le R$. So $|b[S]|\approx D$, $b_j[S]=O(D)$, $b'[S]=0$, $|a'[S]|\approx R$, $a_i[S]=O(R)$, $a[S]=0$.
Let $Q_0=P(a_i,b_j)$. The step from $S$ to $Q_0$ has $\Delta k=O(D+\epsilon R)$ and $\Delta l=O(R+\tau D)$. So at $Q_0$:
\begin{gather*}
a,a'=O(R+\tau D),\qquad a-a'=\pm R(1+\text{inf.})+O(\tau D+\tau\epsilon R),\\
b,b'=O(D+\epsilon R),\qquad b-b'=\pm D(1+\text{inf.})+O(\epsilon R+\tau\epsilon D),
\end{gather*}
where ``inf.'' means an infinitesimal. Not both $\tau D\ge\mathrm{const}\cdot R$ and $\epsilon R\ge\mathrm{const}\cdot D$ hold, as $\tau\epsilon\ll1$. By symmetry let $\tau D\ll R$. Then $a,a'=O(R)$ and $|a-a'|\sim R$ at $Q_0$.
Take a sample $a_m$ whose value $v=a_m[Q_0]$ lies in $C(\text{outer one})$ if the pair $a,a'$ is not wide, and in the ball if it is wide; $v=O(R)$. Let $Q_1=Q_0+(0,v)$. The tree $\mathcal T^A_{Q_1}$ is $\mathcal T^A_{Q_0}$ moved by $v$, so (i) and (ii) hold for $a,a'$ at $Q_1$. And $b,b'=O(D+\epsilon R)$ at $Q_1$. Take in the same way a sample value $w=O(D+\epsilon R)$ for the pair $b,b'$ in $\mathcal T^B_{Q_1}$, and $Q_2=Q_1+(w,0)$. Then (i) and (ii) hold for $b,b'$ at $Q_2$. From $Q_1$ to $Q_2$ the values $a[Q]$ change by $wa_2=O(\tau D+\tau\epsilon R)\ll R$, for all $a$. So balls of size $\sim R$ and their branches are the same sets in $\mathcal T^A_{Q_1}$ and $\mathcal T^A_{Q_2}$, and (i), (ii) still hold for $a,a'$.
\end{proof}

\subsubsection*{Two members at one hub}
Fix a good point $Q$ of $\La$ (there are countably many) and move it to $0$: $\alpha(a)=a[Q]$, $\beta(b)=b[Q]$, $\xi(x)=x[Q]$. \Cut{} at a point $(k,l)$ of $\La$ concerns the signs of $\alpha-l-ka_2$, $\beta-k-lb_1$, $\xi-l-kt$.

\begin{lemma}\label{lem:nowide}
For almost all pairs of members at one hub with good point $Q$ neither $b,b'$ nor $a,a'$ is wide.
\end{lemma}
\begin{proof}
Let $b,b'$ be wide on a dense set, of size $D\in\La$, and $\beta(b)<\beta(b')$. Put $T=tD$ and $R=|\alpha(a)-\alpha(a')|$. If $a,a'$ is wide, $R\sim$ one of countably many $D'\in\La$; otherwise $R\sim|\alpha(a^*)|$ with $a^*$ the outer one, whose size class is null. In both cases, for given $x$, the pairs with $R\sim T$ are null; in the first case because $t$ is then in a null size class.

\emph{$T\gg R$.} There is $l\in\La$ with $|\alpha(a)|,|\alpha(a')|\le l\ll T$ ($l=\mathrm{const}\cdot D'$, or by \Seg{} for $|\alpha|$ at $a^*$). Take $k_1<k_2$ in $\La$ (rational multiples of $D$ away from a sample) with $\beta(b)<k_1<k_2<\beta(b')$ and all three gaps at least $cD$, $c>0$ real; $|k_i|\le CD$. Let $l_1=2l+C\tau D$; $l_1\epsilon\ll D$. Cut at $(k_1,l_1)$: $a,b$ are negative, so $\xi\le l_1+k_1t$. Cut at $(k_2,-l_1)$: $a',b'$ are positive, so $\xi\ge-l_1+k_2t$. So $cDt\le2l_1=O(l+\tau D)\ll T$. Contradiction.

\emph{$T\ll R$.} Now name the members so that $\alpha(a)>\alpha(a')$; the order of $\beta(b),\beta(b')$ plays no role. There are $s\in\La$ with $T\ll s$ and $l_0,l_3\in\La$ with $|l_0|,|l_3|\le Cs$, $\alpha(a)>l_0+cs$, $\alpha(a')<l_3-cs$, $l_0-l_3\ge cs$. In the wide case $s\sim D'$. Otherwise $s$ is a sample size with $\max(T,|\alpha(\text{inner one})|)\ll s\ll R$ (given $x$ and the inner one, by \Seg{} at $a^*$), and $(l_0,l_3)=(s/2,s/4)$ if $a^*=a$, $(-s/4,-s/2)$ if $a^*=a'$. Let $k=C(D+\epsilon s)$; $\tau k\ll s$. Cut at $(-k,l_0)$: $a,b$ are positive, so $\xi\ge l_0-kt$. Cut at $(k,l_3)$: $a',b'$ are negative, so $\xi\le l_3+kt$. So $cs\le2kt=O(T+\epsilon ts)\ll s$. Contradiction. For $a,a'$: by symmetry.
\end{proof}

\begin{lemma}\label{lem:nested}
Let $A'\subset A$ and $B'\subset B$ be such that all size classes of $|\alpha|$ on $A'$ and of $|\beta|$ on $B'$ are null ($Q$ any point of $\La$). For almost all pairs $(a,b)$, $(a',b')$ of members with $a,a'\in A'$, $b,b'\in B'$ at one hub:
\begin{enumerate}
\item[(1)] one of them, the \emph{outer} one, say $(a,b)$, has $|\alpha(a')|\ll|\alpha(a)|$ and $|\beta(b')|\ll|\beta(b)|$;
\item[(2)] $\alpha(a)$ and $\beta(b)$ have opposite signs;
\item[(3)] $\epsilon|\alpha(a')|\ll|\beta(b)|$ and $\tau|\beta(b')|\ll|\alpha(a)|$.
\end{enumerate}
So for almost every member in $A'\times B'$ the signs of $\alpha(a)$ and $\beta(b)$ are opposite. For \textup{(1)} to \textup{(3)} it is enough that the size classes at the outer points are null.
\end{lemma}
\begin{proof}
The sizes are different almost surely. The last sentence follows from (2), because almost every member is the outer one for a non-null set of others at its hub.

(1) Suppose $|\beta(b)|\gg|\beta(b')|$ and $|\alpha(a)|\ll|\alpha(a')|$. Let $T=t|\beta(b)|$ and $R=|\alpha(a')|$. For given $x$ they are independent, so $T\sim R$ is null. By symmetry let $T\gg R$. By \Seg{} there are $l\in\La$ with $R\ll l\ll T$ and then $s\in\La$ with $\max(l/t,|\beta(b')|)\ll s\ll|\beta(b)|$. Let $l_1=2l+\tau s$; $l_1\epsilon\ll s$ and $l_1\ll st$. If $\beta(b)<0$: cut at $(-s,l_1)$, where $a,b$ are negative, so $\xi\le l_1-st$; cut at $(-s/2,-l_1)$, where $a',b'$ are positive, so $\xi\ge-l_1-st/2$. So $st/2\le2l_1\ll st$, a contradiction. If $\beta(b)>0$: the same with all signs changed. (If $T\ll R$, exchange the roles of the two groups.)

(2) Suppose $\alpha(a),\beta(b)<0$ (if both are positive, change all signs). By symmetry let $t|\beta(b)|\le|\alpha(a)|=:R$. By \Seg{} for $b$ there is $s\in\La$ with $|\beta(b')|\ll s\ll|\beta(b)|$, so $st\ll R$. By \Seg{} for $a$ there is $l\in\La$ with $\max(|\alpha(a')|,st)\ll l\ll R$ ($s$ runs through a countable set, so \Seg{} may be used for each value of $s$). Cut at $(2\epsilon l,-l)$: $\alpha(a)+l-2\epsilon la_2<0$ and $\beta(b)-2\epsilon l+lb_1<0$, so $\xi\le-l+2\epsilon lt$. Cut at $(-k,-l/2)$ with $k=2s+2\epsilon l$: $\alpha(a')+l/2+ka_2'>0$, as $\tau s\ll st\ll l$, and $\beta(b')+k+\frac l2b_1'>0$, so $\xi\ge-l/2-kt$. As $kt\ll l$, this is a contradiction.

(3) Suppose $\epsilon|\alpha(a')|\ge\mathrm{const}\cdot|\beta(b)|$. As $|\alpha(a)|\gg|\alpha(a')|$, there is $l\in\La$ with $|\alpha(a')|\ll l\ll|\alpha(a)|$, and then $|\beta(b)|,|\beta(b')|\ll\epsilon l$. Say $\alpha(a)>0$. Cut at $(-2\epsilon l,l)$: $a,b$ are positive, so $\xi\ge l-2\epsilon lt$. Cut at $(2\epsilon l,l/2)$: $a',b'$ are negative, so $\xi\le l/2+2\epsilon lt$. As $\epsilon t\ll1$, this is a contradiction. The other half: by symmetry.
\end{proof}

\begin{lemma}[outer does not depend on the point]\label{lem:outer}
Let $Q_1,Q_2$ be good for two members $g,h$ at one hub. Then the outer one is the same at both points, up to a null set of pairs.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:nowide} no pair is wide. At a good point $0\in C$, so the outer one of the $a$'s has a null size class, and Lemma~\ref{lem:nested} applies. (Its proof uses null size classes only at outer points.) Let $g$ be outer at $Q_1$ and $h$ at $Q_2$. Let $A_i=|a_g-a_h|$, $B_i=|b_g-b_h|$ at $Q_i$, and $(\Delta k,\Delta l)=Q_2-Q_1$. All values of $g,h$ at $Q_i$ are $O(A_i)$ and $O(B_i)$. So $\Delta l+\Delta k\,a_2=O(A_1+A_2)$, $\Delta k+\Delta l\,b_1=O(B_1+B_2)$, $A_2\le A_1+2\tau|\Delta k|$, $B_2\le B_1+2\epsilon|\Delta l|$. With $\tau\epsilon\ll1$ this gives $|\Delta k|=O(B_1+\epsilon A_1)$ and $|\Delta l|=O(A_1+\tau B_1)$.
If $\tau|\Delta k|\ll A_1$, the ball of $a_g,a_h$ and its branches are the same sets in both trees. Its only non-null branch contains $a_h$ and not $a_g$ (from $Q_1$), but $a_g$ and not $a_h$ (from $Q_2$), a contradiction. If $\tau|\Delta k|\ge\mathrm{const}\cdot A_1$, then $\tau B_1\ge\mathrm{const}\cdot A_1$, so $\epsilon|\Delta l|=O(\epsilon A_1+\epsilon\tau B_1)\ll B_1$, and the same argument works for the $b$'s.
\end{proof}

\subsubsection*{One centre for each hub}
A point $Q$ of $\La$ is \emph{central} for $a$ if $a$ is hanging in $\mathcal T^A_Q$ with $0\in C(a)$; the same for $b$. It is central for a member $(a,b)$ if it is central for both. Being central is a property of $Q$ and of a single $a$ or $b$.

\begin{lemma}\label{lem:centre}
For almost every hub $x$ and every real $\delta>0$ there is one point $Q$ of $\La$ that is central for all but a share $\delta$ of the members in $N_x$.
\end{lemma}
\begin{proof}
($\alpha$) Let $Q$ be central for $g'=(a',b')$ at $x$. Then for almost all $g=(a,b)\in N_x$, at $Q$ either $|a|\gg|a'|$ and $|b|\gg|b'|$, and then $Q$ is central for $g$; or $\ll$ holds for both. In both cases $Q$ is good for the pair. [Equal sizes are null. If $|a|\gg|a'|$, the ball of $a,a'$ has size $\sim|a[Q]|$, and the branch of $0$, which contains $C(a')$ and $a'$, is not null; so the pair is wide, or $a$ is outer with $0\in C(a)$. If $|a|\ll|a'|$, $a'$ is the outer one and $0\in C(a')$. The same for $b,b'$. So $Q$ is good for $g,g'$; the pair is not wide by Lemma~\ref{lem:nowide}, and mixed cases are null by Lemma~\ref{lem:nested}(1).]

($\beta$) For a pair $g,g'$ at $x$ with a good point write $g'\prec g$ if $g$ is the outer one. By Lemma~\ref{lem:outer} this does not depend on the point, and by Lemmas~\ref{lem:good}, \ref{lem:nowide} and \ref{lem:nested}(1) it is defined, in exactly one direction, for almost all pairs. By ($\alpha$): if $Q$ is central for $g'$, then almost all $g$ with $g'\prec g$ have $Q$ as a central point, and almost all $g$ with $g\prec g'$ have $\ll$ at $Q$.

($\gamma$) Let $Z_Q$ be the set of the members of $N_x$ for which $Q$ is not central, and $m$ the infimum of the measure of $Z_Q$ over all $Q$ of $\La$. Suppose $m>0$. Let $Z=Z_{Q_1}$ have measure at most $m+\delta'$, $\delta'=m/100$. Take $g_1,g_2\in Z$ at random and let $Q_2$ be a good point for them (the first one in a fixed enumeration), $g_1$ the outer one. Then $Q_2$ is central for $g_1$. Let $I=\{g\in N_x:g\prec g_1\}$. Up to null sets $Z_{Q_2}\subset I$, by ($\alpha$) and ($\beta$), so $I$ has measure at least $m$. Up to null sets $I\subset Z$: let $g\in I\setminus Z$, so $Q_1$ is central for $g$; $g_1\in Z$, so by ($\alpha$) for $g$ we have $\ll$ for $g_1$ against $g$ at $Q_1$, so $g_1\prec g$; but $g\prec g_1$. So for three independent random $g_1,g_2,g_3\in Z$, with probability at least $1-2\delta'/m$ the third is $\prec$ the outer one of the first two. With positive probability this holds for all three choices of the third. If $g_1$ is the outer one of $g_1,g_2$, then $g_3\prec g_1$, and $g_2\prec g_1$; and $g_1\prec$ the outer one of $g_2,g_3$, a contradiction. So $m=0$.
\end{proof}

\subsubsection*{Triangles}
\begin{lemma}\label{lem:ratio}
Let $e_1,e_2$ be two generic forms and $Q_1,Q_2$ points of $\La$. Let $A^*$ be the set of the $a$ for which $Q_1$ is central with the form $e_1$ and $Q_2$ is central with the form $e_2$, and $B^*$ the same for the $b$. Let $E_i=e_i-l_iz_1-k_iz_2$ for $Q_i=(k_i,l_i)$, and $r=E_1/E_2$. For almost all members with $a\in A^*$, $b\in B^*$: $r(a)\approx r(b)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:nested}, $E_i(a)$ and $E_i(b)$ have opposite signs for $i=1,2$. So $r(a),r(b)$ have the same sign; let $r>0$ (otherwise take $-E_2$). Let $\mu>0$ be such that $\{r\approx\mu\}$ is null in $A^*$ and in $B^*$, and $E_\mu=E_1-\mu E_2$ (new samples are taken after $\mu$ is fixed). Off a null set $|E_\mu|\sim\max(|E_1|,|\mu E_2|)$ on $A^*$ and $B^*$, so all its size classes are null there. Lemma~\ref{lem:nested} for the form $E_\mu$ and the point $0$ says that $E_\mu(a)$ and $E_\mu(b)$ have opposite signs. So $r(a)-\mu$ and $r(b)-\mu$ have the same sign for almost all members in $A^*\times B^*$.
Suppose $r(a)<r(b)$ and not $\approx$, on a dense set (the other order is the same). For given $b$ almost all these $a$ have a non-null set $\{a''\in A^*:r(a)\le r(a'')\le r(b)\}$, so there is a sample $a''$ in it. Let $\mathcal M$ be a countable dense set of real numbers $m>0$ such that for all samples $a''$ the $\approx$-class of $mr(a'')$ is null in $A^*$ and $B^*$. Some $\mu=mr(a'')$ lies strictly between $r(a)$ and $r(b)$ and is $\approx$ to neither. Contradiction.
\end{proof}

Let $G$ be the tripartite graph on $A,B,X$ whose edges are the pairs of corners of members of $\mathcal F$. The members are edge-disjoint triangles of $G$, of order $n^2$. By the triangle removal lemma the set $\Tr$ of \emph{all} triangles $(x,a,b)$ of $G$ is not null in $A\times B\times X$. Usually the three edges of such a triangle belong to three different members.

\begin{lemma}\label{lem:oneconst}
For almost all $(x,a^*,b^*)\in\Tr$ the sets $W_B=N_x\cap N_{a^*}$ (of $b$'s) and $W_A=N_x\cap N_{b^*}$ (of $a$'s) are not null, and the following holds for all generic forms $e_1,e_2$ that are independent of $(x,a^*,b^*)$ and every real $\delta>0$. Outside an event of probability at most $\delta$ for $(x,a^*,b^*)$ there are points $Q_1,Q_2$ of $\La$, where $Q_i$ depends only on $e_i,x,\delta$, and one constant $c\in\K$ with
\[
E_2(v)\approx c\,E_1(v)
\]
for all but a share $\delta$ of the $b$'s $v\in W_B$ and all but a share $\delta$ of the $a$'s $v\in W_A$, where $E_i=e_i-l_iz_1-k_iz_2$, $Q_i=(k_i,l_i)$.
\end{lemma}
\begin{proof}
Let $Q_i$ be the point of Lemma~\ref{lem:centre} for $e_i$, $x$ and a small $\delta'$ in place of $\delta$; $\delta'$ is chosen after a lower bound for the measures of $W_A,W_B$ that holds off a small event. So $Q_i$ is central for all but a small share of the $a$'s and of the $b$'s in $N_x$, and with probability near $1$ for $a^*$ and $b^*$, since $xa^*$ and $xb^*$ are edges, that is, $a^*,b^*\in N_x$. Fix the pair $(Q_1,Q_2)$ (countably many) and $A^*,B^*$ as in Lemma~\ref{lem:ratio}. For almost all $b\in W_B$ for which $Q_1,Q_2$ are central, $(a^*,b)$ is the pair of a member (whose hub plays no role) with $a^*\in A^*$, $b\in B^*$. So by Lemma~\ref{lem:ratio} $E_1(a^*)/E_2(a^*)\approx E_1(b)/E_2(b)$. In the same way for $a\in W_A$: $E_1(a)/E_2(a)\approx E_1(b^*)/E_2(b^*)$. And for the pair $(a^*,b^*)$ itself $E_1(a^*)/E_2(a^*)\approx E_1(b^*)/E_2(b^*)$. (Lemma~\ref{lem:ratio} excludes a null set of pairs, so a null set of the $(x,a^*,b)$, $(x,a,b^*)$, $(x,a^*,b^*)$.)
\end{proof}
The forms may also be made from random points $v_1,\dots,v_N$ of $W_A$ and $W_B$: the law of $(x,a^*,b^*,v_1,\dots,v_N)$ has a density with respect to the product measure, so what holds almost surely for each fixed form holds almost surely here. The order of choice is: $x,a^*,b^*$, then $A_1,B_1$ below, $N$, $\eta$, then $\delta$ (take $\delta=\delta_j$ with a convergent sum of exceptional probabilities), then the points.

\emph{Choice of $A_1$ and $B_1$.} Fix a generic form $e_1$ and $(x,a^*,b^*)$. For $a\in W_A$, $b\in W_B$ write $a\prec b$ if the member of $a$ at $x$ is $\prec$ the member of $b$ at $x$ for $e_1$, and $b\prec a$ in the other case. One of the two holds almost surely. By symmetry let $a\prec b$ have positive probability. The order $\prec$ is transitive almost surely: for almost all three members at $x$ and every real $\delta>0$ Lemma~\ref{lem:centre} gives, with probability at least $1-3\delta$, a point $Q$ that is central for all three, and by ($\alpha$) and ($\beta$) of its proof $\prec$ is then the order of the sizes $|b[Q]|$. For a random $b_1\in W_B$ with positive probability $A_1:=\{a\in W_A:a\prec b_1\}$ and $B_1:=\{b\in W_B:b_1\prec b\}$ are both not null: of two random $b$'s for which $\{a:a\prec b\}$ is not null let $b_1$ be the inner one. Fix them. Then $a\prec b$ for almost all $a\in A_1$, $b\in B_1$.

Let $y(v):=E_1(v)$ with $E_1$ for the point $Q_1$ of Lemma~\ref{lem:oneconst}, $\delta$ small. For almost all $a\in A_1$, $b\in B_1$ for whose members at $x$ the point $Q_1$ is central, which are all but a small share, we get from $a\prec b_1\prec b$ and Lemma~\ref{lem:nested}(3), as $Q_1$ is good for the pair of members and the member of $b$ is the outer one there,
\begin{equation}\label{eq:four}
\epsilon|y(a)|\ll|y(b)|,\quad\text{and the size classes of $|y|$ on the points of $B_1$ central for $Q_1$ are null.}
\end{equation}

\subsubsection*{The end}
Let $h$ be a second generic form. For four vectors of $A\cup B$ let $D(u_1,u_2,u_3,u_4)$ be the determinant of the four rows $z_1,z_2,y,h$ at $u_1,\dots,u_4$. Here $y$ may be replaced by $e_1$, since the difference is a combination of $z_1,z_2$. $D$ is antisymmetric, and by general position it is not $0$ for three different $b$'s and one $a$ and for two different $b$'s and two different $a$'s.

For $T=(b,b',a_0)$ with $b,b'\in B_1$, $a_0\in A_1$ random, $L_T(v):=D(b,b',a_0,v)$ is a linear form in $v$: a combination of $e_1$ and $h$ with nonzero coefficients plus a combination of $z_1,z_2$. By Lemma~\ref{lem:oneconst} for this combination of $e_1$ and $h$, and for $e_1$, there are constants $K,M,c\in\K$, depending on $T$ and $x$, with
\begin{equation}\label{eq:LT}
L_T(b'')=K+Mb_1''+c\,y(b'')(1+\text{inf.}),\qquad L_T(a)=M+Ka_2+c\,y(a)(1+\text{inf.})
\end{equation}
for all but a share $\delta$ of the $b''\in B_1$ and of the $a\in A_1$. The constants are \emph{the same} for the $a$'s and the $b$'s, since $z_2(b)=1$, $z_1(b)=b_1$, $z_1(a)=1$, $z_2(a)=a_2$.

\begin{lemma}[the bend $b_1$ plays no role]\label{lem:bend}
Let $\eta>0$ be real and $\delta$ small enough $(\delta<\eta^3/100)$. The probability of the triples $T$ for which $|Mb_1''|\ll\max(|K|,|c\,y(b'')|)$ fails for more than a share $\eta$ of the $b''\in B_1$ is at most $\eta$. (The small set of $T$ for which \eqref{eq:LT} itself fails is counted with them; read $2\eta$ for $\eta$ below.)
\end{lemma}
\begin{proof}
Let $T$ be such a triple. For some $b''\in B_1$ for which \eqref{eq:four} holds with almost all $a\in A_1$ we have $|K|,|c\,y(b'')|=O(|Mb_1''|)=O(\epsilon|M|)$, and $M\ne0$, since otherwise $K=c\,y(b'')=0$ and $L_T(b'')=0$, which general position excludes. So $|Ka_2|=O(\epsilon\tau|M|)\ll|M|$, and by \eqref{eq:four} $|c\,y(a)|\ll|c\,y(b'')|/\epsilon=O(|M|)$ for almost all $a\in A_1$. So for all but a share $\delta$ of the $a\in A_1$
\[
D(b,b',a_0,a)\approx M(b,b',a_0),
\]
which does not depend on $a$. If these $T$ had probability larger than $\eta$, then for independent random $b,b'\in B_1$ and $a^1,a^2,a^3\in A_1$ with probability at least $\eta^3$ all three $(b,b',a^i)$ would be such triples, by Jensen's inequality. As $\eta^3>6\delta$, with positive probability also $D(b,b',a^i,a^j)\approx M_i$ for all $i\ne j$, $M_i=M(b,b',a^i)$. As $D$ is antisymmetric, $M_1\approx-M_2$, $M_2\approx-M_3$, $M_1\approx-M_3$. So $M_1\approx-M_1$ and $M_1=0$. Contradiction.
\end{proof}
So for all but a share $\eta$ of the $T$, and then all but a share $\eta+\delta$ of the $b''\in B_1$,
\begin{equation}\label{eq:six}
L_T(b'')\approx K_T\quad\text{or}\quad L_T(b'')\approx c_T\,y(b''),
\end{equation}
whichever is larger; $|K|\sim|c\,y(b'')|$ only for a null set of $b''$.

Fix one $a_0\in A_1$ and take $N$ random points $b_1,\dots,b_N$ of $B_1$, where $N$ is the Ramsey number for triples, $8$ colours and $4$ points. (From here on $b_1,\dots,b_N$ are vectors; the first coordinate of $b_j$ is written $\beta_j$.) Choose $\eta,\delta$ so small that with positive probability \eqref{eq:four} holds for $a_0$ and all $b_i$, \eqref{eq:six} holds for all $T=(b_i,b_j,a_0)$ and all other $b_k$, and the sizes of $y_i:=y(b_i)$ are different; number the points so that $|y_1|\ll|y_2|\ll\dots\ll|y_N|$. Put $D_{ijk}=D(b_i,b_j,b_k,a_0)$ for $i<j<k$. By \eqref{eq:six} and antisymmetry, as a function of each one of its three indices, with the two others fixed, $D_{ijk}$ is $\approx\mathrm{const}$ or $\approx\mathrm{const}\cdot y$, where the constants depend on the two other indices.

\emph{Relations.} For four of the $b$'s, call them $1,2,3,4$, and $a_0$, Cramer's rule for the five vectors in the four rows gives for $\varphi=z_1,z_2,y$
\[
\sum_{j=1}^4(-1)^j\varphi(b_j)\,D(\text{without }j)=s\,\varphi(a_0)\,D(b_1,b_2,b_3,b_4),
\]
where $D(\text{without }j)$ is $D$ of the three other $b$'s and $a_0$, and $s=\pm1$ is the same for all $\varphi$. With $\varphi=z_1$, $s\,D(b_1,b_2,b_3,b_4)=\sum_j(-1)^j\beta_jD(\text{without }j)$. Insert this in the relations for $z_2$ and $y$:
\[
\sum_j(-1)^j\bigl(1-a_2\beta_j\bigr)D(\text{without }j)=0,\qquad\sum_j(-1)^j\bigl(y_j-y(a_0)\beta_j\bigr)D(\text{without }j)=0,
\]
with $a_2$ that of $a_0$. Now $|a_2\beta_j|\le\tau\epsilon\ll1$, and $|y(a_0)\beta_j|\le\epsilon|y(a_0)|\ll|y_j|$ by \eqref{eq:four}. So, with factors $\approx1$ written as $\doteq$,
\begin{align}
D_{234}-D_{134}+D_{124}-D_{123}&\doteq0,\tag{r1}\label{r1}\\
y_1D_{234}-y_2D_{134}+y_3D_{124}-y_4D_{123}&\doteq0,\tag{r2}\label{r2}
\end{align}
where $\doteq0$ means that the sum is $0$ after each term is multiplied by a factor $\approx1$.

\emph{Contradiction.} Colour $i<j<k$ by $(\eps_1,\eps_2,\eps_3)\in\{0,1\}^3$: $\eps_3=1$ if $D_{ijk}$ is $\approx\mathrm{const}\cdot y_k$ in its last index and $\eps_3=0$ if it is $\approx\mathrm{const}$, and so on for the two other places. Take four points of one colour and call them $1,2,3,4$. Then $D_{ijk}/(y_i^{\eps_1}y_j^{\eps_2}y_k^{\eps_3})$ is unchanged up to $\approx$ when one index is replaced by another in the same place. So it is $\approx\kappa\ne0$ for $123$, $124$, $134$, $234$.
\begin{itemize}
\item $\eps_1=1$: in \eqref{r1} $D_{234}\approx\kappa y_2y_3^{\eps_2}y_4^{\eps_3}$ is infinitely larger than the three other terms.
\item $\eps_1=0$, $\eps_3=0$: in \eqref{r2} $y_4D_{123}\approx\kappa y_4y_2^{\eps_2}$ is infinitely larger than the others, which are $\approx\kappa y_3y_2^{\eps_2}$, $\kappa y_2y_3^{\eps_2}$, $\kappa y_1y_3^{\eps_2}$ up to sign.
\item $\eps_1=0$, $\eps_2=0$, $\eps_3=1$: in \eqref{r1} $D_{234}\approx D_{134}\approx D_{124}\approx\kappa y_4$ and $D_{123}\approx\kappa y_3\ll\kappa y_4$. So the sum is $\approx\kappa y_4$, not $0$.
\item $\eps_1=0$, $\eps_2=1$, $\eps_3=1$: in \eqref{r2} $y_2D_{134}\approx y_3D_{124}\approx y_4D_{123}\approx\kappa y_2y_3y_4$ with the signs $-,+,-$, and $y_1D_{234}$ is infinitely smaller. So the sum is $\approx-\kappa y_2y_3y_4$, not $0$.
\end{itemize}
All cases are impossible. This proves Theorem~\ref{thm:26}, up to the last statement on $n_0$: the ultraproduct may be taken over configurations that depend on $n$ in any way, so $n_0$ depends only on $\eps$ and $f$. \qed

\section{The main theorem as it is stated in Lean}\label{app:lean}

Lean checks that a statement follows from definitions. This appendix prints the definitions behind the final statement and proves that the formal statement about the degree means $c^*=\frac18$ in Theorem~\ref{thm:main}(b). The guide on which it is based was compared with the Lean files by reader B639, who found by a program that \texttt{cstar} depends on $23$ definitions of our own and on nothing else outside Lean's library Mathlib.

\subsection{The formal statement in words}
Let $X$ be a set of $n\ge5$ vectors of $\R^5$ of which any five are independent and on all of which some linear form is positive. A \emph{facet} of $X$ is a set of four vectors of $X$ on which some linear form is $0$ while it is positive on the rest of $X$. Let every vector of $X$ lie in some facet. Let $w$ be the sum of the vectors of $X$. Let $C\colon\R^5\to\R^4$ be any map (only its values on $X$ are used) and $z\in\R^4$ such that for every facet $\{a,b,c,d\}$ the vectors $C(a),C(b),C(c),C(d)$ are independent and $z$ lies in no space spanned by three of them. Put
\begin{equation}\label{eq:lean}
d(X,C,z)=\sum_{\{a,b,c,d\}}\operatorname{sign}\det(a,b,c,d,w)\cdot\operatorname{sign}\det\bigl(C(a),C(b),C(c),C(d)\bigr),
\end{equation}
where the sum is over all facets for which $z$ is a combination of $C(a),\dots,C(d)$ with four positive coefficients. A change of the order of $a,b,c,d$ changes both signs or none. Let $\Delta_{\rm L}(n)$ be the largest $|d(X,C,z)|$ over all such $X$ with $n$ vectors, all $C$ and all $z$.

\begin{theorem}[in Lean]\label{thm:lean}
$\limsup_{n\to\infty}\Delta_{\rm L}(n)/n^2=\frac18$. Moreover $L^*(n)=o(n^2)$, and \textup{(2C)} holds with neighbourhoods of $e_1$ and $e_2$ in place of balls.
\end{theorem}

\subsection{The code}
This is copied from the Lean files. Comments, declarations of variables and the proofs inside definitions (marked \texttt{...}) are left out. \texttt{Fin 5 → ℝ} is $\R^5$, \texttt{Finset V5} a finite set of vectors, \texttt{V5 →ₗ[ℝ] ℝ} a linear form, \texttt{sSup} the supremum, \texttt{natAbs} the absolute value of an integer.
{\footnotesize
\begin{verbatim}
abbrev V5 := Fin 5 → ℝ
abbrev V4 := Fin 4 → ℝ
structure Config (X : Finset V5) : Prop where
  indep : ∀ S ⊆ X, S.card ≤ 5 → LinearIndepOn ℝ id (S : Set V5)
  half : ∃ f : V5 →ₗ[ℝ] ℝ, ∀ x ∈ X, 0 < f x
\end{verbatim}
\emph{Edge-disjoint families; the function \texttt{L} is our $L^*$.}
\begin{verbatim}
def IsFace (X t : Finset V5) : Prop :=
  t ⊆ X ∧ t.card = 3 ∧ ∃ y : V5 →ₗ[ℝ] ℝ, (∀ x ∈ t, y x = 0) ∧ ∀ x ∈ X, x ∉ t → 0 < y x
structure LinFam (X : Finset V5) (T : Finset (Finset V5)) : Prop where
  face : ∀ t ∈ T, IsFace X t
  lin : ∀ t ∈ T, ∀ t' ∈ T, t ≠ t' → (t ∩ t').card ≤ 1
def famSizes (n : ℕ) : Set ℕ :=
  {k | ∃ X T, Config X ∧ X.card ≤ n ∧ LinFam X T ∧ T.card = k}
noncomputable def L (n : ℕ) : ℕ := sSup (famSizes n)
def LOWstar : Prop := (fun n : ℕ => (L n : ℝ)) =o[atTop] fun n : ℕ => (n : ℝ) ^ 2
def TwoOne (A B t : Finset V5) : Prop := ∃ a ∈ A, ∃ a' ∈ A, ∃ b ∈ B, t = {a, a', b}
def famSizes2 (O₁ O₂ : Set V5) (n : ℕ) : Set ℕ :=
  {k | ∃ A B T, Config (A ∪ B) ∧ (A ∪ B).card ≤ n ∧ (A : Set V5) ⊆ O₁ ∧ (B : Set V5) ⊆ O₂ ∧
    LinFam (A ∪ B) T ∧ (∀ t ∈ T, TwoOne A B t) ∧ T.card = k}
noncomputable def lam2 (O₁ O₂ : Set V5) (n : ℕ) : ℕ := sSup (famSizes2 O₁ O₂ n)
def e1 : V5 := ![1, 0, 0, 0, 0]
def e2 : V5 := ![0, 1, 0, 0, 0]
def TwoC : Prop := ∃ O₁ ∈ 𝓝 e1, ∃ O₂ ∈ 𝓝 e2,
  (fun n : ℕ => (lam2 O₁ O₂ n : ℝ)) =o[atTop] fun n : ℕ => (n : ℝ) ^ 2
\end{verbatim}
\emph{Facets and the boundary.} \texttt{verts} is the union of all facets; \texttt{surf} contains a proof that every triple in a facet lies in exactly two facets.
\begin{verbatim}
def IsFacet (X t : Finset V5) : Prop :=
  t ⊆ X ∧ t.card = 4 ∧ ∃ y : V5 →ₗ[ℝ] ℝ, (∀ x ∈ t, y x = 0) ∧ ∀ x ∈ X, x ∉ t → 0 < y x
structure Surface (α : Type*) [DecidableEq α] where
  facets : Finset (Finset α)
  card4 : ∀ t ∈ facets, t.card = 4
  two : ∀ t ∈ facets, ∀ s ⊆ t, s.card = 3 → (facets.filter fun u => s ⊆ u).card = 2
def verts : Finset α := K.facets.biUnion id
noncomputable def surf (X : Finset V5) (hX : Config X) (h5 : 5 ≤ X.card) : Surface V5 where
  facets := (X.powersetCard 4).filter fun t => IsFacet X t
  ...
\end{verbatim}
\emph{Orientation.} The structure \texttt{Orient} asks for signs that change when two neighbours are exchanged and that are opposite for two tetrahedra at a common triangle.
\begin{verbatim}
noncomputable def D5 : V5 [⋀^Fin 5]→ₗ[ℝ] ℝ := Matrix.detRowAlternating
noncomputable def orient (X : Finset V5) (hX : Config X) (h5 : 5 ≤ X.card) :
    (surf X hX h5).Orient where
  sgn a b c d := (SignType.sign (D5 ![a, b, c, d, ∑ x ∈ X, x]) : ℤ)
  ...
\end{verbatim}
\emph{The signed count.} \texttt{D a b c d} is the determinant with rows $a,b,c,d$.
\begin{verbatim}
def Covers (a b c d z : V4) : Prop :=
  ∃ α β γ δ : ℝ, 0 < α ∧ 0 < β ∧ 0 < γ ∧ 0 < δ ∧ z = α • a + β • b + γ • c + δ • d
noncomputable def cov (a b c d z : V4) : ℤ :=
  if Covers a b c d z then (SignType.sign (D a b c d) : ℤ) else 0
structure Reg (a b c d z : V4) : Prop where
  h0 : D a b c d ≠ 0
  h1 : D z b c d ≠ 0
  h2 : D a z c d ≠ 0
  h3 : D a b z d ≠ 0
  h4 : D a b c z ≠ 0
def cs (f : Fin 4 → α) : Finset α := {f 0, f 1, f 2, f 3}
noncomputable def Q (f : Fin 4 → α) : ℤ :=
  o.sgn (f 0) (f 1) (f 2) (f 3) * cov (C (f 0)) (C (f 1)) (C (f 2)) (C (f 3)) z
noncomputable def Qset (t : Finset α) : ℤ :=
  if h : ∃ v : Fin 4 → α, Function.Injective v ∧ cs v = t then Q o C z h.choose else 0
noncomputable def degree : ℤ := ∑ t ∈ K.facets, Qset o C z t
def General (X : Finset V5) (C : V5 → V4) (z : V4) : Prop :=
  ∀ a b c d, IsFacet X {a, b, c, d} → Reg (C a) (C b) (C c) (C d) z
noncomputable def shapeDegree (X : Finset V5) (hX : Config X) (h5 : 5 ≤ X.card)
    (C : V5 → V4) (z : V4) : ℤ :=
  Surface.degree (orient X hX h5) C z
\end{verbatim}
\emph{The constant.}
\begin{verbatim}
def degSizes (n : ℕ) : Set ℕ :=
  {k | ∃ (X : Finset V5) (hX : Config X) (h5 : 5 ≤ X.card) (C : V5 → V4) (z : V4),
  X.card = n ∧ (surf X hX h5).verts = X ∧ General X C z ∧ k = (shapeDegree X hX h5 C z).natAbs}
noncomputable def maxDeg (n : ℕ) : ℕ := sSup (degSizes n)
noncomputable def cstar : ℝ := limsup (fun n : ℕ => (maxDeg n : ℝ) / (n : ℝ) ^ 2) atTop
\end{verbatim}
}
Lean gives a supremum or an upper limit a default value where it does not exist. This does not happen here. For $n\ge5$ the set \texttt{degSizes n} is not empty (\texttt{cyc\_config}, \texttt{cyc\_verts}, \texttt{cyc\_general}) and bounded (\texttt{bddAbove\_degSizes}), and the quotients lie between $0$ and $\frac12$ (\texttt{ratio\_le}). The same holds for \texttt{L}, since $L^*(n)\le n(n-1)/6$.

\subsection{Why it means the same}
\begin{lemma}\label{lem:factA}
Let $X$, $C$, $z$ be as in \eqref{eq:lean} and $f$ a linear form that is positive on $X$. Then $P=\conv\{x/f(x):x\in X\}$ is a simplicial $4$-polytope in the affine space $f=1$, with the $n$ vertices $x/f(x)$ and with the facets $\conv\{x/f(x):x\in t\}$, $t$ a facet of $X$. Up to a sign that is the same for all $C$ and $z$, the number $d(X,C,z)$ is the degree of the vertex map $x/f(x)\mapsto C(x)$ of $P$.
\end{lemma}
\begin{proof}
Any five vectors of $X$ are independent. So the points $x/f(x)$ span the $4$-space $f=1$, and no five of them lie in a hyperplane of it. Hence $P$ is simplicial of dimension $4$. A linear form $y$ that is $0$ on $t$ and positive on the rest of $X$ is the same as a hyperplane that supports $P$ exactly in the four points of $t$. Every $x\in X$ lies in a facet, so all $x/f(x)$ are vertices.

The four images at a facet are independent, so the image of a facet does not contain $0$, and the vertex map gives a map $g$ from the boundary of $P$ to the sphere $S^3$. On each facet $g$ is injective, and the image is the set of the directions in the closed cone over the four images. As $z$ lies in no space spanned by three images of a facet, $z/|z|$ has no preimage on a triangle of the boundary, and exactly one preimage in the interior of each facet over which the sum in \eqref{eq:lean} runs. Near these points $g$ is a homeomorphism onto an open set, and the degree of $g$ is the sum of the local signs.

The local sign compares two orientations. On the boundary of $P$: $w/f(w)$ is a convex combination of all vertices with positive coefficients, so it is an interior point of $P$ and lies on the inner side of every facet. So the sign of $\det(a,b,c,d,w)$ says whether the order $a,b,c,d$ agrees with one fixed orientation of the boundary, the same for all facets. On $S^3$: the sign of $\det(C(a),\dots,C(d))$ says whether the order of the four images agrees with the standard orientation. So the local sign is the product of the two signs, up to one common sign.
\end{proof}

\begin{lemma}\label{lem:factB}
Let $P$ be a simplicial $4$-polytope with $n$ vertices and $C$ a vertex map of $P$ of degree $d$. There are $X$ with $n$ vectors, $C'$ and $z$ as in \eqref{eq:lean} with $|d(X,C',z)|=|d|$.
\end{lemma}
\begin{proof}
\emph{Vertices.} Move the vertices of $P$ a little, so that afterwards no five lie in one hyperplane; almost every small movement does this. Let $P'$ be the convex hull of the moved points; it is simplicial. If $t$ is the set of the four vertices of a facet of $P$, then after a small movement the points of $t$ are still affinely independent and all other points still lie strictly on one side of their hyperplane. So $t$ is a facet of $P'$. In both boundaries every triangle lies in exactly two tetrahedra. Hence, if a tetrahedron of $P$ and a tetrahedron of $P'$ have a common triangle, the latter is one of the two tetrahedra of $P$ at this triangle. Any two tetrahedra of $P'$ are joined by a chain in which neighbours have a common triangle. So both boundaries have the same tetrahedra, and all $n$ points are vertices of $P'$. The simplicial isomorphism of the two boundaries carries $C$ to a vertex map of $P'$ with the same image, so it also misses $0$, and the degree is the same up to a sign.

\emph{Map.} The image of the boundary under $C$ is compact and does not contain $0$. If the vectors $C(p)$ are moved by less than its distance from $0$, the straight homotopy between the old and the new map avoids $0$, and the degree stays the same. A suitable small movement makes the four images at every facet independent; then $z$ can be any point outside finitely many hyperplanes. Now let $X$ be the set of the vectors $(p,1)$, $p$ a vertex of $P'$, $C'(p,1)=C(p)$, and use Lemma~\ref{lem:factA} with the last coordinate as $f$.
\end{proof}

By the two lemmas $\Delta_{\rm L}(n)=\Delta(n)$ for every $n\ge5$, where $\Delta$ is as in Theorem~\ref{thm:main}(b). So the first statement of Theorem~\ref{thm:lean} is $c^*=\frac18$. In a separate test file of reader B637 (\texttt{Checks/Limit.lean}) Lean also proves that $\Delta_{\rm L}(n)/n^2$ tends to $\frac18$ (theorem \texttt{lim}). Part (a) of Theorem~\ref{thm:main} is the second statement of Theorem~\ref{thm:lean} together with Lemma~\ref{lem:LL}.

\subsection{Facets that are not simplices}\label{sub:leaneri}
The statement behind Theorem~\ref{thm:eri} needs only two definitions besides Mathlib. \texttt{IsExposed ℝ P F} says that $F$ is empty or the set of points of $P$ at which some linear form is largest.
{\footnotesize
\begin{verbatim}
def Facets (P : Set (Fin 4 → ℝ)) : Set (Set (Fin 4 → ℝ)) :=
  {F | IsExposed ℝ P F ∧ finrank ℝ (vectorSpan ℝ F) = 3}
def IsSimplex (F : Set (Fin 4 → ℝ)) : Prop :=
  ∃ T : Finset (Fin 4 → ℝ), AffineIndependent ℝ ((↑) : T → (Fin 4 → ℝ)) ∧
    F = convexHull ℝ (T : Set (Fin 4 → ℝ))
def EricksonSets : Prop := ∀ ε : ℝ, 0 < ε → ∃ n0 : ℕ, ∀ P : Set (Fin 4 → ℝ),
  (∃ S : Finset (Fin 4 → ℝ), P = convexHull ℝ (S : Set (Fin 4 → ℝ))) → (interior P).Nonempty →
  n0 ≤ (P.extremePoints ℝ).ncard →
  {F ∈ Facets P | ¬ IsSimplex F}.Finite ∧ ({F ∈ Facets P | ¬ IsSimplex F}.ncard : ℝ)
    ≤ ε * ((P.extremePoints ℝ).ncard : ℝ) ^ 2
theorem erickson_sets : EricksonSets
\end{verbatim}
}
In words: for every $\eps>0$ there is $n_0$ such that every $4$-polytope $P\subset\R^4$ with $n\ge n_0$ vertices has at most $\eps n^2$ facets that are not simplices. The bound $L^*(n)=o(n^2)$ is not an assumption here; it is the theorem \texttt{lowstar}. A separate test file of reader B642 (\texttt{Checks/Facets.lean}) proves in Lean that for every $n\ge6$ there is such a $P$ with exactly $n$ vertices and a facet that is not a simplex, so the statement is not empty.

\section{Provenance, checks and literature}\label{app:prov}

\subsection*{How the work was done}
All statements and proofs were found and written by AI (Claude, Anthropic); the author directed the work and decided what to publish. ``Reader'' means a separate AI session, not the one that found the statement, that worked through the proof and derived it again. \textbf{No human has checked the proofs, and no human has checked the definitions of the Lean files.} Table~\ref{tab:status} lists who read what.

\emph{Where to find things.} The programs and the Lean files of this paper are in the folder \texttt{n4-one-eighth} of the public repository \cite{Work}. It has three parts: \texttt{lean}, a complete Lean project; \texttt{ztable}, the computation of Section~\ref{sub:rerun}; and \texttt{tests}, the tests described below. The definitions printed in Appendix~\ref{app:lean} stand in \texttt{LeanShapes/Defs.lean}, \texttt{Complex.lean}, \texttt{Geom.lean}, \texttt{Grid.lean} and \texttt{Final.lean}, in \texttt{TwoPolygons/Final.lean} and in \texttt{Bend/EriDef.lean}. Table~\ref{tab:files} names the Lean file for each part of the paper.

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.50\textwidth}p{0.42\textwidth}}\toprule
part & file in the folder \texttt{lean}\\\midrule
Theorem~\ref{thm:cond} & \texttt{LeanShapes/Final.lean}, \texttt{LeanShapes/Lower.lean}\\
Section~\ref{sec:red} & \texttt{LeanShapes/Reduction.lean}\\
Section~\ref{app:s1} & \texttt{Bend/Final66.lean}\\
Section~\ref{app:s2} & \texttt{Bend/Main21.lean}\\
Section~\ref{app:s3} and Theorem~\ref{thm:26} & \texttt{Bend/MainM.lean}\\
Section~\ref{sec:cut} & \texttt{Bend/UPCut.lean}\\
Theorem~\ref{thm:Z}; the list of clauses and its refutation & \texttt{Bend/UPMain.lean}, \texttt{Bend/UPTabG.lean}; \texttt{Bend/UPTabC.lean}\\
Theorem~\ref{thm:order} & \texttt{Bend/UPMain.lean}\\
Theorem~\ref{thm:UP} & \texttt{Bend/UPUp.lean}\\
Corollary~\ref{cor:S}, Theorem~\ref{thm:main} & \texttt{Bend/UPFin.lean}\\
the final statement & \texttt{Bend/UPMain.lean}\\
Theorem~\ref{thm:eri}, Corollary~\ref{cor:quad} & \texttt{Bend/EriMain.lean}, \texttt{Bend/EriCor.lean}\\
the two test files of readers & \texttt{Checks/Limit.lean}, \texttt{Checks/Facets.lean}\\\bottomrule
\end{tabular}
\medskip
\caption{Where the Lean proofs are.}
\label{tab:files}
\end{table}

\emph{Lean takes another way.} For Theorem~\ref{thm:26} and Proposition~\ref{prop:s2} the Lean files contain shorter proofs that do not follow the text of Appendix~\ref{app:26}. In Theorem~\ref{thm:order} an ultrafilter takes the place of Ramsey's theorem, and in Section~\ref{sec:cut} the transversal triangle is found by a continuity argument. For Theorem~\ref{thm:eri} all vertices are pulled at once by one explicit formula, and the count is a different one. So Lean confirms the statements, not each step printed here; the steps have been read as listed in Table~\ref{tab:status}. In Lean a member is not asked to have independent corners. With an uphill direction the corners are always independent (Lemma~\ref{lem:P}(2)), so the hypothesis \UP{} is the same.

\subsection*{Repairs}
An early way to split a shared hub, $x+\eps a_i$ in place of $x+\eps(a_i+b_j)$, was wrong when two members share $x$ and $a_i$, and was replaced by reader B633. In Section~\ref{app:s3} the transitivity of $\prec$ was supplied by reader B599. An earlier version of an argument that Section~\ref{app:s3} builds on had two errors, found by a reader (B587) and repaired; two further readers read the new version.

\subsection*{Tests}
All tests used whole numbers and fractions unless said otherwise; they are evidence for correct bookkeeping, not a proof. The facts \eqref{F1}, \eqref{F2} and Lemmas~\ref{lem:A} to \ref{lem:C} were tested on $2{,}469$ random configurations by the program of the session that wrote the proof and on $21{,}836$ by a reader's own program, without failure; controls without \SEP{} fail as they must. The rules (R1) to (R4) of Section~\ref{sec:Z} and the meaning of (R5) were tested by reader B635 on $15$ random configurations (in floating point), without failure. Theorem~\ref{thm:order} was tried on orders with $8$ to $64$ elements on each side, and one kind also with $128$: nested orders of several kinds, also with halves that change from block to block, and random orders. All tested orders of these kinds with $64$ elements contain $Z$, except that after half of the pairs were left out one reader found $Z$ in only $2$ of $5$ (in $5$ of $5$ with $128$ elements). The order ``one $a$ after the other'' never contains it. These programs and those for Section~\ref{sec:eri} are in the subfolder \texttt{tests}; the test of (R1) to (R5) is part of \texttt{ztable/plane.cpp}. No program tests the asymptotic statements.

\subsection*{Literature}
Searched in December 2026: arXiv and alphaXiv, OpenAlex, zbMATH Open, Consensus and the general web, by titles and abstracts, for upper bounds on edge-disjoint or almost disjoint triangles, for faces of $4$-polytopes, for moving triangulations, for ordered versions of the theorem of Ruzsa and Szemer\'edi, for orders of the edges of bipartite graphs, and for the degree question; again for the main theorem and for Erickson's question on December 27, 2026, with a look at what has appeared since Pak's preprint. Hexagon was reached only through OpenAlex and by the numbers of single papers. Not searched: MathSciNet, Google Scholar and X (posts there could not be read). One search by meaning in OpenAlex was cut off by a limit.
Pak's paper \cite{Pak} was read in full; of \cite{NSW} the introduction and Section~4.2; of \cite{GMNPTV} the statements of Section~2, through a reading tool; of \cite{Eri} the definitions and Section~8, through a reading tool; of \cite{KS,SW,Rub,FJKMV} abstracts, introductions or summaries only. For Erickson's question the papers that cite \cite{NSW} (all $29$ in OpenAlex) and \cite{Eri} (all $73$) were looked through by title; none claims an answer for $4$-polytopes.

The search of December 27 used new-paper searches in alphaXiv, OpenAlex (also all $96$ records since December 10 that mention $4$-polytopes, simplicial or cyclic polytopes, polyhedral surfaces, $3$-spheres, fewnomials or the topological degree, by title), Consensus, zbMATH Open and the general web, and the lists of papers that cite \cite{D,B,KS,Pak} (none cites \cite{Pak} there yet). It found no bound on $c^*$ besides those in Table~\ref{tab:known}, no bound $o(n^2)$ for $L(n)$ and no answer to Erickson's question. One new record is close to the subject: Mart\'in Salvador \cite{MS} builds from Pak's triangles polyhedral surfaces in $\R^3$ with $n$ vertices and genus of order $n^2$. By its abstract, the only part we could read, it is not about faces of convex $4$-polytopes. An index can be some days behind, so papers of the last days may be missing.

\subsection*{The readers of the printed text}
A fresh reader (B638) read Sections~\ref{sec:setting} to \ref{sec:Z} and the appendices of an earlier draft, was told to expect errors, and derived again Sections~\ref{sec:setting}, \ref{sec:red}, \ref{sec:cut}, \ref{sec:Z} and all of Appendix~\ref{app:26}. It found no false theorem and no false step that a line or two did not repair. Its repairs are worked in; the main ones are in Lemma~\ref{lem:23} (thick points must be independent), in \Seg{} (stated for single points), in Lemma~\ref{lem:small} (all of $M$ is a flat) and in Lemma~\ref{lem:bend} ($M\ne0$). It wrote its own program for the rules (R1) to (R5) and got the same set of $6{,}894{,}552$ different clauses; it put the exact signs of the four real tables into the clauses for their own orders, and none was violated; it ran all commands of Section~\ref{sub:rerun}. It did not check: the proof of Theorem~\ref{thm:cond} in \cite{P3}, the other quoted papers, the search of the literature, and the Lean files, which it compared with the text only as far as it had them (Theorem~\ref{thm:twoc} in full, Theorem~\ref{thm:26} without two files of definitions).

A second fresh reader (B640) read the full draft with Sections~\ref{sec:order} to \ref{sec:main} filled in. It derived again Sections~\ref{sec:setting}, \ref{sec:red}, \ref{sec:cut} and \ref{sec:order} to \ref{sec:main}, the reduction, the rules and the counts of Section~\ref{sec:Z}, all of Section~\ref{app:s1}, and parts of Sections~\ref{app:s2} and \ref{app:s3}. It only read Sections~\ref{sec:nodir} and \ref{sub:second} and the rest of Appendix~\ref{app:26}. It found no false step; its repairs, one-line gaps and wording, are worked in. It did not check the proof of Theorem~\ref{thm:cond} in \cite{P3}, Bihan's papers, two of the programs and the search of the literature, and it did not compile the Lean files.

A third fresh reader (B641) read Section~\ref{sec:eri} and Appendix~\ref{app:lean}, and derived again Theorem~\ref{thm:eri}, Corollary~\ref{cor:quad} with \cite[Lemma~12.1]{P3}, and Lemmas~\ref{lem:factA} and \ref{lem:factB}. It found no false step; its small repairs are worked in and were not read again. It compared the printed code with the Lean files by a program and found no difference; it did not compile them. Its own exact program tested the pulled complexes, (P2), (P3), Lemma~\ref{lem:tau} and the inequalities on $129$ polytopes with $652$ random orders, without failure. It compared the abstract, the introduction, Section~\ref{sec:status} and the repairs of B640 with each other. It did not check the proof of Theorem~\ref{thm:main} again.

A fourth fresh reader (B642) read the Lean files for Theorem~\ref{thm:eri} and Corollary~\ref{cor:quad} and was told to break them. It found no error in the statements, compiled the nine new files again, and ran the kernel a second time over all files of ours on which they rest. It also derived the steps of Section~\ref{sec:eri} again and found no false step. The passages on Lean in Section~\ref{sec:eri}, Section~\ref{sec:status} and Appendix~\ref{sub:leaneri} were written after that and have not been read again.

\subsection*{Acknowledgement}
The results were found with the help of AI systems (Claude, by Anthropic), and every review and check mentioned in this paper was made by AI agents. The author thanks F.~Bihan for posing the question.

\subsection*{Files}
The programs and the Lean files are in the folder \texttt{n4-one-eighth} of the public repository \cite{Work}, with a README file in each part. The folder does not need the rest of the repository.


\begin{thebibliography}{99}
\bibitem{Cad} A.~Biere, T.~Faller, K.~Fazekas, M.~Fleury, N.~Froleyks and F.~Pollitt, \emph{CaDiCaL 2.0}, in: Computer Aided Verification (CAV 2024), Part I, Lecture Notes in Comput.\ Sci.\ \textbf{14681}, Springer, 2024, 133--152, doi:10.1007/978-3-031-65627-9\_7.
\bibitem{D} F.~Bihan, \emph{Topological degree of sparse polynomial maps}, arXiv:2610.29808v2 (2026).
\bibitem{B} F.~Bihan, \emph{Descartes' rule of signs for the topological degree}, arXiv:2611.34336v1 (2026).
\bibitem{CS} K.~L.~Clarkson and P.~W.~Shor, \emph{Applications of random sampling in computational geometry, II}, Discrete Comput.\ Geom.\ \textbf{4} (1989), 387--421, doi:10.1007/BF02187740.
\bibitem{EGK} H.~G.~Eggleston, B.~Gr\"unbaum and V.~Klee, \emph{Some semicontinuity theorems for convex polytopes and cell-complexes}, Comment.\ Math.\ Helv.\ \textbf{39} (1964), 165--188, doi:10.1007/BF02566949.
\bibitem{Eri} J.~Erickson, \emph{New lower bounds for convex hull problems in odd dimensions}, SIAM J.\ Comput.\ \textbf{28} (1999), 1198--1214, doi:10.1137/S0097539797315410.
\bibitem{FJKMV} Z.~F\"uredi, T.~Jiang, A.~Kostochka, D.~Mubayi and J.~Verstra\"ete, \emph{Partitioning ordered hypergraphs}, J.\ Combin.\ Theory Ser.\ A (2020), doi:10.1016/j.jcta.2020.105300; arXiv:1906.03342.
\bibitem{GMNPTV} D.~Gerbner, A.~Methuku, D.~T.~Nagy, D.~P\'alv\"olgyi, G.~Tardos and M.~Vizer, \emph{Tur\'an problems for edge-ordered graphs}, arXiv:2001.00849; numbers of statements from this version.
\bibitem{Gru} B.~Gr\"unbaum, \emph{Convex Polytopes}, 2nd ed., Grad.\ Texts in Math.\ \textbf{221}, Springer, 2003, doi:10.1007/978-1-4613-0019-9.
\bibitem{HM} A.~Hattori and M.~Masuda, \emph{Theory of multi-fans}, Osaka J.\ Math.\ \textbf{40} (2003), 1--68; arXiv:math/0106229.
\bibitem{KS} G.~K\'arolyi and J.~Solymosi, \emph{Almost disjoint triangles in $3$-space}, Discrete Comput.\ Geom.\ \textbf{28} (2002), 577--583, doi:10.1007/s00454-002-2888-z.
\bibitem{P1} Laughing Bear, \emph{The maximal topological degree of fewnomial maps in three and four variables}, hexagon:2612.00393v2 (2026), \url{https://hexagonmath.org/2612.00393v2}.
\bibitem{P2} Laughing Bear, \emph{The linking number of a geodesic polygon with the antipode of another, and the maximal topological degree on cyclic $4$-polytopes}, hexagon:2612.06868v1 (2026), \url{https://hexagonmath.org/2612.06868v1}.
\bibitem{P3} Laughing Bear, \emph{Degree bounds for vertex maps of simplicial $4$-polytopes in terms of edge degrees}, hexagon:2612.08608v1 (2026), \url{https://hexagonmath.org/2612.08608v1}.
\bibitem{SS} Laughing Bear, \emph{Geodesic $3$-spheres with quadratically many edge-disjoint triangles, and many geodesic $3$-spheres}, hexagon:2612.08607v1 (2026), \url{https://hexagonmath.org/2612.08607v1}.
\bibitem{Work} Laughing Bear, \emph{topological-degree-n3k3}, public repository, folder \texttt{n4-one-eighth}, commit \texttt{2c51f78} (December 27, 2026), \url{https://github.com/laughingbear/topological-degree-n3k3/tree/2c51f78/n4-one-eighth}.
\bibitem{P5} Laughing Bear, \emph{Bounds for the topological degree of fewnomial maps in every number of variables, and the case of five variables}, hexagon:2612.08610v1 (2026), \url{https://hexagonmath.org/2612.08610v1}.
\bibitem{Lev} S.~Levinstein, \emph{A sharp spherical Gauss--Bonnet bound on the topological degree of three-dimensional fewnomial maps}, preprint, Zenodo (2026), doi:10.5281/zenodo.24567882.
\bibitem{Loeb} P.~A.~Loeb, \emph{Conversion from nonstandard to standard measure spaces and applications in probability theory}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{211} (1975), 113--122, doi:10.1090/S0002-9947-1975-0390154-8.
\bibitem{MS} M.~Mart\'in Salvador, \emph{Polyhedral surfaces with $n$ vertices can have genus of order $n^2$: a proof checked in Lean}, Zenodo (December 24, 2026), doi:10.5281/zenodo.25605824.
\bibitem{NSW} E.~Nevo, F.~Santos and S.~Wilson, \emph{Many triangulated odd-dimensional spheres}, Math.\ Ann.\ \textbf{364} (2016), 737--762, doi:10.1007/s00208-015-1232-x; numbers of statements from arXiv:1408.3501v1.
\bibitem{Pak} I.~Pak, \emph{Quadratically many almost disjoint triangles in three dimensions}, hexagon:2612.06757v2 (2026), \url{https://hexagonmath.org/2612.06757v2}.
\bibitem{Rub} N.~Rubin, \emph{On kinetic Delaunay triangulations: a near-quadratic bound for unit speed motions}, J.\ ACM \textbf{62} (2015), doi:10.1145/2746228.
\bibitem{RS} I.~Z.~Ruzsa and E.~Szemer\'edi, \emph{Triple systems with no six points carrying three triangles}, in: Combinatorics (Keszthely, 1976), Vol.\ II, Colloq.\ Math.\ Soc.\ J\'anos Bolyai \textbf{18}, North-Holland, 1978, 939--945.
\bibitem{SW} J.~Solymosi and C.~Wong, \emph{Intersecting hexagons in $3$-space}, Studia Sci.\ Math.\ Hungar.\ (2022), doi:10.1556/012.2022.01514; arXiv:1705.01272.
\bibitem{Drat} N.~Wetzler, M.~J.~H.~Heule and W.~A.~Hunt, \emph{DRAT-trim: efficient checking and trimming using expressive clausal proofs}, in: Theory and Applications of Satisfiability Testing (SAT 2014), Lecture Notes in Comput.\ Sci.\ \textbf{8561}, Springer, 2014, 422--429, doi:10.1007/978-3-319-09284-3\_31.
\end{thebibliography}
\end{document}